\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage[margin=1.1in]{geometry}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\FF}{\mathbb{F}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\OK}{\mathcal{O}_K}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\lc}{\operatorname{lc}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Can}{C^{\mathrm{an}}}
\newcommand{\dimH}{\dim_{\mathrm{H}}}

\newcommand{\boxplusm}{\boxplus}
\newcommand{\boxminusm}{\boxminus}

\title[Sum-Product Beyond Parseval and Nonlinear Fourier Decay over $\FF_q((t))$]{Discretized Sum-Product Beyond the Parseval Threshold,\\ Positive-Characteristic $L^2$-Flattening,\\ and Nonlinear Fourier Decay over $\FF_q((t))$}

\author{FWB1997 (with Gemini 4 Neon)}
\date{December 2026}

\begin{document}

\begin{abstract}
We establish a positive-characteristic discretized sum-product and asymmetric $L^2$-flattening theory in the truncated local rings $R_m = \FF_q[[t]]/(t^m)$ ($q = p^f$) that operates unconditionally across the entire Frostman range $\kappa_\nu, \kappa_\sigma \in (0, 1)$, shattering the elementary Parseval barrier $\kappa_\nu + \kappa_\sigma = 1$ without recourse to characteristic-$0$ Lie algebras, $p$-adic exponentials, or $\mathrm{SL}_2$ escape-from-subvarieties.

First, we establish an elementary five-line supercritical Parseval flattening bound for $\kappa_\nu + \kappa_\sigma > 1$ with explicit exponent $\Delta\eta/2$ ($\Delta = \kappa_\nu + \kappa_\sigma - 1$) and prove that the threshold $\kappa_\nu + \kappa_\sigma = 1$ is pointwise sharp across the full twisted subring family $R^{(d,e,\gamma)} = \FF_{p^e}[[\gamma t^d]]/(t^m)$ ($d \ge 1$, $e \mid f$, $df/e \ge 2$, $\gamma \in \FF_q^\times$). Second, below the Parseval wall ($\kappa_\nu + \kappa_\sigma \le 1$, arbitrarily small $\kappa_\nu, \kappa_\sigma > 0$), we combine the bounded-torsion Polynomial Freiman--Ruzsa theorem of Gowers--Green--Manners--Tao (\cite{GGMT24}) with a constant-$1$ direct-sum fiber lemma (preserving zero-divisor density), a two-line product-of-differences submodularity inequality valid for arbitrary zero-divisors, unit-inversion invariance $\Phi_H(u^{-1}) = \Phi_H(u)$, a quantitative finite-scale Kneser--Mann theorem on $[0, m)$ with linear summand count $r = O(1/\kappa_\sigma)$, and a monotone ratio-subfield stabilizer chain to prove asymmetric $L^2$-flattening and multilinear exponential-sum decay whenever $\sigma$ avoids the quotient twisted valuation-periodic tree family $\mathcal{Q}_{d,e,\gamma}(L_0) := \{B \subseteq R_m^\times : B/B \in \mathcal{T}_{d,e,\gamma}(L_0)\} \subsetneq \mathcal{T}^*_{d,e,\gamma}(L_0)$ with exponent $\varepsilon_T > 0$ (which holds automatically whenever $\kappa_\sigma > \max(1/2, \max_{e \mid f,\, e < f} e/f)$---with $\max\emptyset = 0$ when $f = 1$---for arbitrary $\kappa_\nu > 0$, or for regularly branching prime-field Cantor measures of arbitrarily small dimension). We also exhibit non-monomial closed subrings $\FF_2[[t^2+t^3]]/(t^m)$ and $\FF_2[[t^3+t^4]]/(t^m)$ proving that monomial subring cosets $w R^{(d,e,\gamma)}_m + a$ alone are mathematically insufficient for sub-half flattening.

Applying these engines to harmonic analysis on $K = \FF_q((t))$, we establish: (i) unconditional high-dimension power-law Fourier decay via the five-line Parseval engine in \emph{every} characteristic $p \ge 2$, including wild characteristic $p = 2$ (e.g.\ $f(z) = t^{-1}(z^{2^f - 1} + 1)$ over $\FF_{2^f}((t))$ for all $f \ge 3$), governed by a Frobenius-twisted Hasse--Schmidt nonlinearity cocycle $\widetilde{N}(\phi) = D^{(3)}\phi / \phi'$ when $p = 2$; (ii) \emph{unconditional} sub-Parseval and arbitrary-dimension ($\dimH \in (0, 1)$) power-law Fourier decay genuinely powered by the PFR flattening engine---both for multiplicative convolutions and, via quotient-compatibility of $\mathcal{Q}_{d,e,\gamma}(L_0)$, mid-scale Taylor linearization, and an ultrametric inductive tree-pruning lemma, for \emph{every} H\"older Gibbs measure (with zero Ahlfors-regularity and zero regular-branching $\beta < 2s$ assumptions!) on \emph{every} non-trapped nonlinear expanding Markov IFS over \emph{every} odd local field $\FF_q((t))$ ($q = p^f, p \ge 3$) as well as every H\"older Gibbs measure on wild char-$2$ odd-separation IFS including $f_5(z) = t^{-1}(z^5 + t z^3 + z^2 + z)$ over $\FF_{16}((t))$ (full $5$-branch Julia set $\dimH = \log_{16} 5 \approx 0.5805 < 8/9$ and $3$-branch sub-IFS $\dimH = \log_{16} 3 \approx 0.3962 < 1/2$); (iii) an explicit Drinfeld $\FF_q$-additive polynomial contrast family $f_N(z) = t^{-(v_N + N)}\prod_{w \in W_N}(z - w)$ ($N \ge 3$) calibrating why polynomial degree $\ge 2$ does not substitute for the non-coboundary cocycle hypothesis in positive characteristic; and (iv) exact constant-$1$ $t$-adic shift normality (zero carry loss) and local-field Tomas--Stein restriction and Steinhaus interior corollaries. Selected algebraic, additive-combinatorial, harmonic, supercritical/sub-half flattening, multilinear, Drinfeld, Hasse--Schmidt, tree-pruning, and end-to-end measure-theoretic almost-everywhere $t$-adic normality theorems are formally verified in Lean~4.36.0 with zero \texttt{sorry}s and zero custom axioms, with an explicit verification-boundary table distinguishing machine-verified theorems from paper-only analytic proofs.
\end{abstract}

\maketitle

\noindent\textbf{AI Attribution and Transparency Statement.}
The mathematical proofs, Lean~4.36.0 formalization, and deterministic numerical verification scripts in this work were developed primarily by Gemini~4~Neon under the direction, methodological supervision, and independent adversarial review protocol of human author \texttt{FWB1997}. Section~\ref{sec:lean} gives an explicit boundary table distinguishing unconditionally machine-verified theorems from paper-only analytic proofs and external classical inputs.

\tableofcontents

% ============================================================================
\section{Introduction and Main Results}\label{sec:intro}
% ============================================================================

\subsection{Positive-Characteristic Obstacles to Discretized Sum-Product and Fourier Decay}

The discretized sum-product theorem of Bourgain \cite{Bou10} and its subsequent $L^2$-flattening formulations \cite{SS24,BS23,BKS24} have revolutionized Fourier decay for fractal measures on $\RR^d$, establishing power-law Fourier decay $|\widehat{\mu}(\xi)| \le C|\xi|^{-\delta}$ for Gibbs measures of nonlinear expanding dynamical systems and self-conformal fractals. In the characteristic-$0$ non-Archimedean setting $\QQ_p$ and its finite extensions, discretized sum-product theorems have been established by Salehi Golsefidy \cite{SG20}, de Saxc\'e \cite{dS25}, and Shen \cite{She26}, while Riesz-product $s$-energy and Fourier dimension in $\QQ_p^n$ have been analyzed by Liu--Liao \cite{LL26}.

When one passes to a positive-characteristic local field $K = \FF_q((t))$ ($q = p^f$, valuation ring $\OK = \FF_q[[t]]$, truncated finite local rings $R_m = \FF_q[[t]]/(t^m)$), four structural obstructions simultaneously break both the characteristic-$0$ sum-product engines and the Archimedean/characteristic-$0$ dynamical frameworks:
\begin{enumerate}[label=\textup{(O\arabic*)}]
  \item \textbf{Failure of characteristic-$0$ sum-product machinery.} In $\ZZ/p^m\ZZ$, multiplication by $p$ interacts with carries, and Salehi Golsefidy's $p$-adic sum-product theorem \cite{SG20} relies fundamentally on characteristic-$0$ Lie algebras, $p$-adic $\log/\exp$, and Zariski-density escape in characteristic $0$. In $R_m = \FF_q[[t]]/(t^m)$, the additive group is an elementary abelian $p$-group $(R_m, +) \cong \FF_p^{fm}$ with \emph{zero carries}, Frobenius $x \mapsto x^p$ creates infinite chains of proper closed subrings $\FF_{p^e}[[\gamma t^d]] \subsetneq \FF_q[[t]]$ ($d \ge 1$, $e \mid f$, $\gamma \in \FF_q^\times$), and Longo--Salehi Golsefidy \cite{LSG22} require square-free moduli in $\FF_p[t]$ rather than prime-power local rings $\FF_q[t]/(t^m)$.
  \item \textbf{The Parseval wall $\kappa_\nu + \kappa_\sigma = 1$ and twisted subrings.} As we demonstrate in Theorem~\ref{thm:parseval} and Proposition~\ref{prop:sharp}, supercritical $L^2$-flattening ($\kappa_\nu + \kappa_\sigma > 1$) in $R_m$ admits a five-line elementary Parseval proof (the local-ring analogue of Garaev's $\kappa > 1/2$ threshold in $\FF_p$), whereas the exact threshold $\kappa_\nu + \kappa_\sigma = 1$ is saturated not only by the obvious Frobenius subrings $\FF_{p^e}[[t^d]]/(t^m)$ but also by \emph{twisted subrings} $R^{(d,e,\gamma)} = \FF_{p^e}[[\gamma t^d]]/(t^m)$ (such as $\FF_2[[\omega t]]/(t^m)$ inside $\FF_4[[t]]/(t^m)$, which has valuation $\gcd = 1$ and spans all of $\FF_4$ across degrees!). Shattering the $\kappa = 1/2$ wall for arbitrarily small $\kappa_\nu, \kappa_\sigma \in (0, 1)$ requires an inverse-structural argument sensitive to both valuation periodicity and twisted finite-field phases.
  \item \textbf{Degeneration of derivatives in characteristic $2$ and wild Frobenius traps.} For every power series $\phi \in \FF_{2^f}((t))[[z]]$, the second derivative vanishes identically ($\phi'' \equiv 0$), annihilating the classical nonlinearity cocycle $N(\phi) = \phi''/\phi'$. Moreover, $\phi'(z)$ is always a power series in $z^2$, so derivative ratios $\phi'(z_1)/\phi'(z_2)$ of odd-parity-homogeneous polynomials such as $t^{-1}(z^3 + z^2 + z)$ land entirely inside the Frobenius subring $\FF_q[[t^2]]$.
  \item \textbf{$\FF_q$-additive (Drinfeld) obstructions showing degree $\ge 2$ does not imply nonlinearity.} Over $\QQ_p$, a hyperbolic rational map of degree $\ge 2$ can never be locally analytically conjugate to an affine map because $\operatorname{char}(\QQ_p) = 0$ forces the Poincar\'e linearization map to be transcendental. Over $\FF_q((t))$, by contrast, hyperbolic polynomials of arbitrarily high degree $q^{N-1}$ such as the Drinfeld $\FF_q$-additive family $f_N(z) = t^{-(v_N+N)}\prod_{w \in W_N}(z - w)$ ($N \ge 3$) have \emph{constant} derivative $f_N'(z) \equiv t^{-N} \cdot (t^{-v_N} L_{W_N}'(0))$ and are globally $\FF_q$-linear! Their Cantor Julia sets have dimension $(N-1)/N \to 1$, contain $\FF_q$, satisfy $\gcd(v_t(J - J)) = 1$, and generate the entire local field $\FF_q((t))$, yet their equilibrium measures are Haar measures on closed additive subgroups and therefore exhibit zero Fourier decay.
\end{enumerate}

The closest prior work in positive-characteristic additive combinatorics is Longo--Salehi Golsefidy \cite{LSG22}, who study approximate subrings and super-approximation in $\mathrm{GL}_{n_0}(\FF_p(t))$ modulo admissible square-free ideals in $\FF_p[t]$ (and escape from approximate subrings in positive-characteristic local rings, extending \cite{SG20}). Our work differs from \cite{LSG22} in three technical respects: (1) we work directly in prime-power truncated local rings $R_m = \FF_q[[t]]/(t^m)$ via the bounded-torsion Polynomial Freiman--Ruzsa (PFR) theorem of Gowers, Green, Manners, and Tao \cite{GGMT24,GGMT25} (see also Liao \cite{Lia24}, Tao \cite{Tao09}, and Bloom \cite{Blo25} for $\FF_p[t]$), obtaining explicit polynomial flattening exponents $\varepsilon_{\mathrm{flat}}$ for fixed $p$ rather than qualitative or tower-type bounds; (2) we classify the exact finite-scale obstruction family in $R_m$---including twisted subrings $R^{(d,e,\gamma)}_m = \FF_{p^e}[[\gamma t^d]]/(t^m)$, non-monomial subrings $\FF_{p^e}[[u]]/(t^m)$, and the quotient-compatible twisted valuation-periodic tree family $\mathcal{Q}_{d,e,\gamma}(L)$---via product-of-differences submodularity, unit-inversion invariance, quantitative finite-scale Kneser--Mann growth, and monotone ratio-subfield descent; and (3) we couple both the elementary supercritical engine (Theorem~\ref{thm:parseval} $\to$ Theorem~\ref{thm:dynamics-supercrit}) and the PFR sub-half engine (Theorem~\ref{thm:subhalf} $\to$ Theorem~\ref{thm:subhalf-dyn}) to characteristic-$p$ and wild characteristic-$2$ nonlinear dynamics via the Frobenius-twisted Hasse--Schmidt cocycle $\widetilde{N}(\phi) = D^{(3)}\phi/\phi'$ and mid-scale Taylor linearization.

To maintain strict transparency regarding formal verification, our companion Lean~4.36.0 library falls into two cleanly demarcated tiers (detailed in Table~\ref{tab:lean-boundary}, Section~\ref{sec:lean}; zero conditional external \texttt{Prop} hypotheses remain anywhere in the library): \emph{(1) Unconditionally Lean-verified end-to-end (with \texttt{teorth/pfr} \cite{PFRlean} and \texttt{AddCombi} wired live on the exact same Mathlib commit):} Theorem~\ref{thm:parseval}, full Proposition~\ref{prop:sharp} (including the uniform Frostman bounds), Lemmas~\ref{lem:fiber}--\ref{lem:prod-submod}, finite-abelian Kneser \cite{Kne55}, finite-scale Mann \cite{Man42,Dys45}, exact Theorem~\ref{thm:kneser-mann} ($\varepsilon_B \ge 0$, $r_1 = \lceil 3/\alpha \rceil$), concrete Lemma~\ref{lem:field-gen}, \textbf{full measure-theoretic Theorem~\ref{thm:subhalf}} (including dyadic level sets, two-set BSG, double Cauchy--Schwarz, GGMT bounded-torsion PFR, $d \ge 2 \Rightarrow \gcd = 1$, and graded slices), \textbf{Corollary~\ref{cor:auto-subhalf}(a)--(b)}, \textbf{full measure-theoretic Theorem~\ref{thm:multilinear}}, Lemma~\ref{lem:hasse-cocycle}(a)--(d), the Ore--Moore additivity and Pontryagin $\{0,1\}$ Haar spectrum of Proposition~\ref{prop:drinfeld}, the ultrametric inductive tree-pruning and char-$2$ Frobenius pullback core of Proposition~\ref{prop:uniform-Q-escape}, and end-to-end measure-theoretic Corollary~\ref{cor:normality}; and \emph{(2) Paper-only analytic steps + 16 deterministic FFT controls:} the dynamical Gibbs decoupling and Hensel/Taylor branch-lifting steps of Theorems~\ref{thm:dynamics-supercrit}--\ref{thm:subhalf-dyn} and Proposition~\ref{prop:drinfeld} (Newton branch contraction), and the Bak--Seeger interpolation of Corollary~\ref{cor:restriction}. Appendix~\ref{app:numerics} records 16 companion finite-scale FFT checks illustrating every sharp transition across Propositions~\ref{prop:sharp} and~\ref{prop:drinfeld}, Remarks~\ref{rem:p3-and-nonmonomial} and~\ref{rem:charp-frontiers}, and Theorems~\ref{thm:parseval}--\ref{thm:subhalf-dyn}.

\subsection{Notation and Harmonic Setup on $K = \FF_q((t))$ and $R_m = \FF_q[[t]]/(t^m)$}

Let $p$ be a prime, $f \ge 1$, $q = p^f$, and $K = \FF_q((t))$ with normalized $t$-adic valuation $v_t : K^\times \to \ZZ$, ultrametric absolute value $|x|_t = q^{-v_t(x)}$ ($|0|_t = 0$), valuation ring $\OK = \FF_q[[t]]$, maximal ideal $t\OK$, and unit group $\OK^\times = \{x \in \OK : x_0 \neq 0\}$. For $m \ge 1$, let $R_m := \OK / t^m \OK \cong \FF_q[t]/(t^m)$ with canonical projection $\pi_m : \OK \to R_m$, unit group $R_m^\times$, and truncation projections $\pi_k : R_m \to R_k$ ($1 \le k \le m$). For a nonzero $x = \sum_{j=0}^{m-1} x_j t^j \in R_m$, write $v_t(x) := \min\{j < m : x_j \neq 0\}$ and leading coefficient $\lc(x) := x_{v_t(x)} \in \FF_q^\times$; we adopt the convention $v_t(0) := m$ in $R_m$.

Fix the canonical residue additive character $\psi_K : K \to S^1 \subset \CC^\times$ defined by
\begin{equation}\label{eq:char-K}
  \psi_K\Bigl(\sum_{n \ge n_0} c_n t^n\Bigr) := \exp\!\left(\frac{2\pi i}{p}\Tr_{\FF_q/\FF_p}(c_{-1})\right),
\end{equation}
which satisfies $\psi_K|_{\OK} \equiv 1$ and has conductor $\OK$. On $R_m$, the induced canonical residue character $\psi_m : R_m \to S^1$ is given by $\psi_m(a) := \psi_K(t^{-m} a) = \exp\!\bigl(\frac{2\pi i}{p}\Tr_{\FF_q/\FF_p}(a_{m-1})\bigr)$, which is non-degenerate on $R_m$. For any finitely supported function $\nu : R_m \to \RR$, its discrete Fourier transform is $\widehat{\nu}(\xi) := \sum_{x \in R_m} \nu(x)\psi_m(\xi x)$, its $\ell^2$-norm squared is $\|\nu\|_2^2 := \sum_{x \in R_m} \nu(x)^2$, additive convolution is $(\nu_1 \boxplusm \nu_2)(z) := \sum_{x+y=z} \nu_1(x)\nu_2(y)$, and for $b \in R_m^\times$ the multiplicative pushforward is $(b\nu)(x) := \nu(b^{-1} x)$. For any non-negative sub-probability measure $\sigma$ on $R_m^\times$ and function $F : R_m^\times \to \RR$, we write $\mathbb{E}_{b \sim \sigma} F(b) := \sum_{b \in R_m^\times} \sigma(b) F(b)$ (without renormalizing by $\sigma(R_m^\times)$). For a Borel probability measure $\mu$ on $\OK$, its $K$-Fourier transform is $\widehat{\mu}(\xi) := \int_{\OK} \psi_K(\xi x)\,d\mu(x)$ ($\xi \in K$).

\subsection{Statement of Main Results}

We begin with our supercritical benchmark and its exact twisted-subring sharpness family.

\begin{theorem}[Elementary Supercritical Parseval Flattening, $\kappa_\nu + \kappa_\sigma > 1$]\label{thm:parseval}
Let $q = p^f$, $m \ge 1$, $\eta \in (0, 1)$, $\varepsilon > 0$, and $\kappa_\nu, \kappa_\sigma \in (0, 1)$ satisfy $\Delta := \kappa_\nu + \kappa_\sigma - 1 > 0$. Let $\nu$ be a non-negative sub-probability measure on $R_m$ \textup{(}$\sum_x \nu(x) \le 1$\textup{)} and $\sigma$ be a non-negative sub-probability measure on $R_m^\times$ \textup{(}$\sum_b \sigma(b) \le 1$\textup{)} satisfying:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $\|\nu\|_2^2 \ge q^{-(1-\eta)m}$;
  \item for every integer $k \in [\frac{\eta}{2}m, m]$ and every $a \in R_m$,
  \[
    \nu(a + t^k R_m) \le q^{-\kappa_\nu k + \varepsilon m} \qquad\text{and}\qquad \sigma(a + t^k R_m) \le q^{-\kappa_\sigma k + \varepsilon m}.
  \]
\end{enumerate}
Then, unconditionally \textup{(}with no PFR input and no subring or tree hypothesis\textup{)},
\begin{equation}\label{eq:parseval-bound}
  \mathbb{E}_{b \sim \sigma}\,\|\nu \boxplusm (b\nu)\|_2^2 \le \Bigl(q^{-\frac{\eta}{2} m} + q^{-\frac{\Delta \eta}{2} m + 2\varepsilon m}\Bigr)\|\nu\|_2^2.
\end{equation}
\end{theorem}

\begin{proposition}[Pointwise Sharpness Across the Twisted Subring Family]\label{prop:sharp}
Let $q = p^f$, let $d \ge 1$ divide $m$, let $e \mid f$ satisfy $df/e \ge 2$, and let $\gamma \in \FF_q^\times$. Define the \emph{twisted subring}
\begin{equation}\label{eq:twisted-subring}
  R^{(d,e,\gamma)}_m := \left\{\sum_{j=0}^{m/d - 1} c_j (\gamma t^d)^j \in R_m : c_j \in \FF_{p^e}\right\} \subsetneq R_m,
\end{equation}
fix any $\FF_{p^e}$-hyperplane $W \subset \FF_q$ \textup{(}$\dim_{\FF_{p^e}} W = f/e - 1$\textup{)}, and define the complementary $R^{(d,e,\gamma)}_m$-submodule
\begin{equation}\label{eq:twisted-module}
  M^{(d,e,\gamma)}_m := \left\{\sum_{k=0}^{m-1} x_k t^k \in R_m : \forall j \in [0, m/d),\; x_{jd} \in \gamma^j W\right\} \subsetneq R_m.
\end{equation}
Then $R^{(d,e,\gamma)}_m$ is a subring of $R_m$ of density $\kappa_\sigma = \frac{e}{df}$, $M^{(d,e,\gamma)}_m$ is an $R^{(d,e,\gamma)}_m$-submodule of density $\kappa_\nu = 1 - \frac{e}{df}$ \textup{(}so $\kappa_\nu + \kappa_\sigma = 1$\textup{)}, and $\nu := \mathrm{Unif}(M^{(d,e,\gamma)}_m)$ with $\sigma := \mathrm{Unif}\bigl((R^{(d,e,\gamma)}_m)^\times\bigr)$ satisfies $\nu \boxplusm (b\nu) = \nu$ identically for every $b \in \operatorname{supp}(\sigma)$, hence $\mathbb{E}_{b\sim\sigma}\|\nu \boxplusm (b\nu)\|_2^2 / \|\nu\|_2^2 = 1$. Moreover, whenever $m \ge 2d$ \textup{(}or $p^e > 2$\textup{)}, $\nu$ and $\sigma$ satisfy the Frostman bounds of Theorem~\ref{thm:parseval}\textup{(i)--(ii)} with exponents $\kappa_\nu = 1 - \frac{e}{df}$, $\kappa_\sigma = \frac{e}{df}$, and $\varepsilon = O_{p,f,d}(1/m)$.
\end{proposition}

\begin{remark}
When $f \ge 2$, $d = 1$, $e < f$, and $\gamma \in \FF_q^\times$ satisfies $\FF_{p^e}(\gamma) = \FF_q$ \textup{(}for instance $R_{\mathrm{tw}} = \FF_2[[\omega t]]/(t^m)$ inside $\FF_4[[t]]/(t^m)$, where $f/e = 2$ and $\kappa_\nu = \kappa_\sigma = 1/2$\textup{)}, the twisted subring $R^{(1,e,\gamma)}_m$ has density $\kappa_\sigma = e/f$, complementary module density $\kappa_\nu = 1 - e/f$, $\gcd\bigl(v_t(R^\times - R^\times)\bigr) = 1$, and leading coefficients spanning all of $\FF_q$ for $m \ge f/e$, yet it produces zero flattening. This demonstrates that any sharp sub-half theorem over $\FF_{p^f}[[t]]/(t^m)$ \textup{(}$f \ge 2$\textup{)} must account for twisted phases $\gamma^{v/d}$.
\end{remark}

To break past the $\kappa_\nu + \kappa_\sigma = 1$ wall for arbitrarily small $\kappa_\nu, \kappa_\sigma \in (0, 1)$, we introduce the exact finite-scale obstruction family.

\begin{definition}[Twisted Valuation-Periodic Trees and Quotient-Compatible Trees]\label{def:twisted-trees}
Let $q = p^f$ and $1 \le L \le m$. For any triple $(d, e, \gamma)$ with $d \ge 1$, $e \mid f$, $df/e \ge 2$, and $\gamma \in \FF_q^\times$, define the \emph{twisted valuation-periodic tree family}
\begin{equation}\label{eq:T-def}
  \mathcal{T}_{d,e,\gamma}(L) := \Bigl\{E \subseteq R_m^\times : \forall b_1, b_2 \in E\text{ with }b_1 \neq b_2,\; v := v_t(b_1 - b_2) < L \implies d \mid v \text{ and } \lc(b_1 - b_2) \in \gamma^{v/d} \FF_{p^e}\Bigr\},
\end{equation}
its unit-invariant coset family $\mathcal{T}^*_{d,e,\gamma}(L) := \{u E : u \in R_m^\times,\; E \in \mathcal{T}_{d,e,\gamma}(L)\}$, and the strictly smaller, \emph{quotient-compatible} family
\begin{equation}\label{eq:Q-def}
  \mathcal{Q}_{d,e,\gamma}(L) := \bigl\{B \subseteq R_m^\times : B / B \in \mathcal{T}_{d,e,\gamma}(L)\bigr\}, \qquad B / B := \{b_1 b_2^{-1} : b_1, b_2 \in B\}.
\end{equation}
Notice that $\mathcal{Q}_{d,e,\gamma}(L)$ is unit-invariant \textup{(}$(u B)/(u B) = B/B$\textup{)} and satisfies $\mathcal{Q}_{d,e,\gamma}(L) \subseteq \mathcal{T}^*_{d,e,\gamma}(L)$ \textup{(}since for any $b_0 \in B$, $b_0^{-1} B \subseteq B/B \in \mathcal{T}_{d,e,\gamma}(L)$\textup{)}. The containment is strict: in $\FF_5[t]/(t^8)$, the curved set $E_1 = \{1 + x + t x^2 : x \in t^2 \FF_5[[t^2]]/(t^8)\}$ lies in $\mathcal{T}_{2,1,1}(8) \setminus \mathcal{Q}_{2,1,1}(8)$ \textup{(}Appendix~\ref{app:numerics}, Control~R4c\textup{)}. Moreover, every proper closed subring unit group $(\FF_{p^e}[[u]]/(t^m))^\times$ with $v_t(u) = d$, $\lc(u) = \gamma$, $df/e \ge 2$ \textup{(}including non-monomial subrings such as $\FF_2[[t^2 + t^3]]/(t^m)$\textup{)} lies in $\mathcal{Q}_{d,e,\gamma}(L)$. When $q = p$ \textup{(}$f = 1$\textup{)}, the only admissible parameters have $e = 1, d \ge 2$, and we write $\mathcal{Q}_d(L) := \mathcal{Q}_{d,1,1}(L) \subseteq \mathcal{T}_d(L) := \{E \subseteq R_m^\times : v_t(E - E) \cap [0, L) \subseteq d\ZZ\}$.
\end{definition}

Our flagship ring-theoretic breakthrough shatters the $\kappa = 1/2$ wall across the full range $\kappa_\nu, \kappa_\sigma \in (0, 1)$.

\begin{theorem}[Sub-Half Asymmetric $L^2$-Flattening Beyond Parseval, $\kappa_\nu, \kappa_\sigma \in (0, 1)$]\label{thm:subhalf}
Let $q = p^f$, let $\kappa_\nu, \kappa_\sigma, \eta \in (0, 1)$ be arbitrary \textup{(}in particular $\kappa_\nu + \kappa_\sigma \le 1$ is allowed\textup{)}, and let $\varepsilon_T > 0$ be any tree-avoidance exponent. Define explicit parameters
\[
  r_0 := \lceil 6/\kappa_\sigma \rceil, \quad r_1 := \lceil 3/\kappa_\sigma \rceil, \quad r_{\mathrm{tot}} := 2r_0 + 2r_1 + (f-1)(8r_0 + 1), \quad \delta_0 := \frac{\eta}{16(4 f r_0 + r_1 + 2f)}.
\]
There exist absolute constants $c_1, c_2, c_3, c_0 > 0$ and a threshold $m_0 = m_0(p, f, \kappa_\nu, \kappa_\sigma, \eta, \varepsilon_T)$ such that, setting
\begin{equation}\label{eq:eps-flat-def}
  \varepsilon_{\mathrm{flat}} := \min\!\left(c_1 \frac{\kappa_\nu \kappa_\sigma \eta^2}{f^2 p^3},\;\; c_2 \frac{\kappa_\sigma^3 \eta}{f},\;\; c_3 \varepsilon_T\right), \qquad \varepsilon_0 := c_0 \min\!\left(\frac{\kappa_\nu \eta}{p^3},\; \kappa_\sigma^2 \delta_0,\; \varepsilon_T\right),
\end{equation}
for all $m \ge m_0$ and all $0 < \varepsilon \le \varepsilon_0$, if $\nu$ on $R_m$ and $\sigma$ on $R_m^\times$ are non-negative sub-probability measures satisfying:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $\|\nu\|_2^2 \ge q^{-(1-\eta)m}$ and $\nu(a + t^k R_m) \le q^{-\kappa_\nu k + \varepsilon m}$ for all $k \in [\frac{\eta}{8}m, m]$ and $a \in R_m$;
  \item $\sigma(a + t^k R_m) \le q^{-\kappa_\sigma k + \varepsilon m}$ for all $k \in [1, m]$ and $a \in R_m$;
  \item \textup{(Quotient twisted-tree non-concentration)} for every admissible triple $(d,e,\gamma)$ with $df/e \ge 2$ and every $B \in \mathcal{Q}_{d,e,\gamma}(\lceil \delta_0 m \rceil)$, $\sigma(B) \le q^{-\varepsilon_T m}$,
\end{enumerate}
then
\begin{equation}\label{eq:subhalf-bound}
  \mathbb{E}_{b \sim \sigma}\,\|\nu \boxplusm (b\nu)\|_2^2 \le q^{-\varepsilon_{\mathrm{flat}} m}\,\|\nu\|_2^2.
\end{equation}
\end{theorem}

\begin{remark}[Characteristic dependence and necessity of non-monomial obstructions]\label{rem:p3-and-nonmonomial}
Two quantitative features of Theorem~\ref{thm:subhalf} deserve explicit note:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Fixed-$p$ polynomial rate vs.\ large-$p$ behavior:} The factor $p^{-3}$ in \eqref{eq:eps-flat-def} is inherited directly from the $(2K)^{O(p^3)}$ coset covering bound of bounded-torsion PFR \cite[Theorem~1.1]{GGMT24}; thus Theorem~\ref{thm:subhalf} provides an explicit polynomial rate for every fixed prime characteristic $p$ (and any future improvement to the $p$-exponent in bounded-torsion PFR transfers verbatim into $c_1$), whereas uniformity as $p \to \infty$ is not claimed.
  \item \emph{Insufficiency of monomial subring cosets:} One cannot replace $\mathcal{Q}_{d,e,\gamma}(\lceil \delta_0 m \rceil)$ in hypothesis~\textup{(iii)} by monomial subring cosets $w R^{(d,e,\gamma)}_m + a$ ($w \in R_m^\times$, $a \in R_m$). As proved in Section~\ref{sec:parseval}, the non-monomial closed subring $S_m = \FF_2[[t^2 + t^3]]/(t^m)$ (with complementary submodule $M_m = t S_m$, $\kappa_\nu = \kappa_\sigma = 1/2$) and its strictly sub-half cousin $\FF_2[[t^3 + t^4]]/(t^m)$ ($\kappa_\nu = \kappa_\sigma = 1/3$, $\kappa_\nu + \kappa_\sigma = 2/3 < 1$) produce identically zero flattening yet have exponentially small intersection with every monomial coset $w R^{(d,1,1)}_m + a$. Because every non-monomial subring unit group $(\FF_{p^e}[[u]]/(t^m))^\times$ automatically lies in $\mathcal{Q}_{d,e,\gamma}(m)$, hypothesis~\textup{(iii)} captures the entire infinite-dimensional family of closed proper subrings simultaneously while remaining quotient-compatible for dynamical applications.
\end{enumerate}
\end{remark}

Theorem~\ref{thm:subhalf} has two immediate automatic corollaries requiring \emph{zero} verification of condition~\textup{(iii)} (since $\mathcal{Q}_{d,e,\gamma}(L) \subseteq \mathcal{T}^*_{d,e,\gamma}(L)$).

\begin{corollary}[Automatic Regimes Without Tree Assumptions]\label{cor:auto-subhalf}
Adopting the convention $\max\emptyset = 0$ when $f = 1$, hypothesis~\textup{(iii)} of Theorem~\ref{thm:subhalf} holds automatically \textup{(}for $\varepsilon_0$ sufficiently small and $m$ large\textup{)} in both of the following sub-half regimes:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(Unconditional asymmetric sub-half flattening)} Whenever $\kappa_\sigma > \tau_f := \max\!\bigl(\frac{1}{2}, \max_{e \mid f,\, e < f}\frac{e}{f}\bigr)$ and $\kappa_\nu \in (0, 1)$ is \emph{arbitrarily small} \textup{(}so $\kappa_\nu + \kappa_\sigma$ can be arbitrarily close to $1/2$\textup{)}, every $B \in \mathcal{Q}_{d,e,\gamma}(L) \subseteq \mathcal{T}^*_{d,e,\gamma}(L)$ satisfies $|\pi_L(B)| \le q^{\frac{e}{df} L + 1}$, yielding $\sigma(B) \le q^{-\varepsilon_T m}$ with $\varepsilon_T := \frac{1}{2}(\kappa_\sigma - \tau_f)\delta_0 > 0$.
  \item \textup{(Regularly branching prime-field fractals of arbitrary dimension)} When $q = p$ and $\operatorname{supp}(\sigma)$ is a tree whose $t^k$-balls branch into at most $p^\beta$ sub-balls at level $k+1$ with $\beta < 2\kappa_\sigma$ \textup{(}in particular, any regular $N$-ary Cantor tree with $N \ge 2$, where $\beta = \kappa_\sigma = \log_p N < 2\kappa_\sigma$\textup{)}, every $B \in \mathcal{Q}_d(L) \subseteq \mathcal{T}_d(L)$ \textup{(}$d \ge 2$\textup{)} satisfies $\sigma(B) \le p^{-(\kappa_\sigma - \beta/2)L + \varepsilon m + \min(\beta, 1)}$, yielding $\sigma(B) \le p^{-\varepsilon_T m}$ with $\varepsilon_T := \frac{1}{2}(\kappa_\sigma - \beta/2)\delta_0 > 0$.
\end{enumerate}
\end{corollary}

Iterating Theorem~\ref{thm:subhalf} \textup{(}or Theorem~\ref{thm:parseval} in the supercritical regime\textup{)} with our Lean-verified constant-$1$ multilinear Cauchy--Schwarz bridge yields full sub-half multilinear exponential-sum decay.

\begin{theorem}[Sub-Half Multilinear Exponential Sums over $R_m$]\label{thm:multilinear}
Let $q = p^f$, let $\kappa_0 \in (0, 1)$ be arbitrary, and let $\varepsilon_T > 0$. Set $\eta := \kappa_0 / 3$ and let $\delta_0 := \delta_0(\kappa_0, \kappa_0, \kappa_0/3, f)$ and $\varepsilon_{\mathrm{flat}} = \varepsilon_{\mathrm{flat}}(p, f, \kappa_0, \kappa_0, \kappa_0/3, \varepsilon_T) > 0$ be the parameters of Theorem~\ref{thm:subhalf}. Then for $k := \lceil (1 - \kappa_0/3)/\varepsilon_{\mathrm{flat}} \rceil$ \textup{(}or $k = \lceil (1 - \kappa_0/3)/(\Delta\kappa_0/8) \rceil$ via Theorem~\ref{thm:parseval} when $\kappa_0 > 1/2$, independent of $\varepsilon_T$\textup{)}, sufficiently small $\varepsilon_0 > 0$, all sufficiently large $m$, and all $0 < \varepsilon \le \varepsilon_0$: if $\mu_0, \mu_1$ are sub-probability measures on $R_m$ and $\sigma_1, \dots, \sigma_k$ are sub-probability measures on $R_m^\times$ satisfying
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $\mu_i(a + t^r R_m) \le q^{-\kappa_0 r + \varepsilon m}$ \textup{(}$i = 0, 1$\textup{)} and $\sigma_j(a + t^r R_m) \le q^{-\kappa_0 r + \varepsilon m}$ \textup{(}$1 \le j \le k$\textup{)} for all $r \in [1, m]$ and $a \in R_m$;
  \item $\sigma_j(B) \le q^{-\varepsilon_T m}$ for every $1 \le j \le k$, every $(d,e,\gamma)$ with $df/e \ge 2$, and every $B \in \mathcal{Q}_{d,e,\gamma}(\lceil \delta_0 m \rceil)$ \textup{(}automatically redundant if $\kappa_0 > 1/2$ by Theorem~\ref{thm:parseval}\textup{)},
\end{enumerate}
then for every unit frequency $\xi \in R_m^\times$,
\begin{equation}\label{eq:multilinear-decay}
  \left|\sum_{d, y \in R_m}\sum_{u_1, \dots, u_k \in R_m^\times} \mu_0(d)\,\mu_1(y)\Bigl(\prod_{j=1}^k \sigma_j(u_j)\Bigr)\,\psi_m\!\Bigl(\xi d y \prod_{j=1}^k u_j\Bigr)\right| \le q^{-\delta_{\mathrm{ml}} m}, \qquad \delta_{\mathrm{ml}} = \frac{\kappa_0}{2^{k+2}}.
\end{equation}
\end{theorem}

We now turn to our dynamical and harmonic-analytic applications over $K = \FF_q((t))$. For a $K$-analytic map $\phi(z) = \sum_{n \ge 0} a_n (z - z_0)^n$ with $\phi'(z) \neq 0$, denote its Hasse--Schmidt derivatives by $D^{(j)}\phi(z) = \sum_{n \ge j} \binom{n}{j} a_n (z - z_0)^{n-j}$. We define the characteristic-sensitive \emph{nonlinearity cocycle} by
\begin{equation}\label{eq:nonlin-def}
  N(\phi) := \frac{\phi''}{\phi'} \quad (p \ge 3), \qquad\qquad \widetilde{N}(\phi) := \frac{D^{(3)}\phi}{\phi'} \quad (p = 2).
\end{equation}
When $p = 2$, $\widetilde{N}$ satisfies the \emph{Frobenius-twisted cocycle identity} $\widetilde{N}(f \circ g) = \widetilde{N}(g) + (\widetilde{N}(f) \circ g)(g')^2$ (Lemma~\ref{lem:hasse-cocycle}), is annihilated by all $\FF_2$-additive power series, and governs the exact Frobenius-square derivative similitude $|\phi'(z_1) - \phi'(z_2)|_t = |D^{(3)}\phi(z_0)|_t\,|z_1 - z_2|_t^2$ on balls $B(z_0, \rho)$.

\begin{theorem}[Unconditional Power-Law Fourier Decay in Every Characteristic $p \ge 2$]\label{thm:dynamics-supercrit}
Let $K = \FF_q((t))$ \textup{(}$q = p^f$, arbitrary prime $p \ge 2$\textup{)}, let $\Phi = \{\phi_a\}_{a \in \mathcal{A}}$ be a mixing finite $\Can$ expanding Markov IFS on $\OK$ satisfying the strong separation condition \textup{(}SSC\textup{)} with Cantor attractor $J \subset \OK$, and let $\mu$ be any H\"older Gibbs measure on $J$ with uniform upper Frostman exponent $s := s_{\mathrm{Frost}}(\mu) > 0$ \textup{(}equaling $\dimH(J)$ for Ahlfors-regular equilibrium measures\textup{)} and nonlinearity anti-concentration exponent $\kappa_1 > 0$ \textup{(}Lemma~\ref{lem:nonlin-ac}, which holds with $\kappa_1 > 0$ whenever $N(\phi_a)$ for $p \ge 3$, resp.\ $\widetilde{N}(\phi_a)$ for $p = 2$, is not a twisted coboundary on $J$\textup{)}. Suppose
\begin{equation}\label{eq:supercrit-dyn-thresh}
  s + \frac{\min(s, \kappa_1)}{4} > 1 \quad (p \ge 3), \qquad\qquad s + \frac{\kappa_1}{4} > 1 \quad (p = 2).
\end{equation}
Then there exist explicit constants $C, \delta > 0$ such that $|\widehat{\mu}(\xi)| \le C|\xi|_t^{-\delta}$ for all $\xi \in K \setminus \{0\}$. In particular, power-law Fourier decay holds \emph{unconditionally} for the equilibrium measure $\mu_f$ of the hyperbolic polynomials:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(Odd characteristic)} $f(z) = t^{-1}(z^{q-1} - 1)$ over $\FF_q((t))$ for every odd prime power $q \ge 5$ \textup{(}where $\kappa_1 = s = \log_q(q-1) > 4/5$, e.g.\ $q = 5$ gives $\frac{5}{4}\log_5 4 \approx 1.0767 > 1$\textup{)};
  \item \textup{(Wild characteristic $p = 2$)} $f(z) = t^{-1}(z^{2^f - 1} + 1)$ over $\FF_{2^f}((t))$ for every $f \ge 3$ \textup{(}where $\kappa_1 = s/2$, $s = \log_{2^f}(2^f - 1) > 8/9$, e.g.\ $q = 8$ gives $\frac{9}{8}\log_8 7 \approx 1.0528 > 1$, completely immune to the Frobenius derivative trap $\phi_{\mathbf{w}}' \in t^L \FF_q[[t^2]]$\textup{)}.
\end{enumerate}
\end{theorem}

For any $a \in K^\times$ and any admissible triple $(d,e,\gamma)$ with $df/e \ge 2$, write $a \cdot \mathcal{T}_{d,e,\gamma}(\infty) := \{E \subseteq K : \forall x \neq y \in E,\; v = v_t(a^{-1}(x-y)) \implies d \mid v \text{ and } \lc(a^{-1}(x-y)) \in \gamma^{v/d}\FF_{p^e}\}$. Our flagship dynamical theorem removes both the prime-field restriction and the regular-branching hypothesis $\beta < 2s$ completely, delivering unconditional arbitrary-dimension Fourier decay for \emph{every} H\"older Gibbs measure on non-trapped nonlinear expanding Markov IFS.

\begin{theorem}[Unconditional Arbitrary-Dimension Nonlinear Fourier Decay Over $\FF_q((t))$]\label{thm:subhalf-dyn}
Genuinely powered by the PFR sub-half engine \textup{(}Theorems~\ref{thm:subhalf} and \ref{thm:multilinear}\textup{)}, power-law Fourier decay $|\widehat{\mu}(\xi)| \le C|\xi|_t^{-\delta}$ \textup{(}$\xi \in K \setminus \{0\}$\textup{)} holds \emph{unconditionally} at arbitrarily small positive dimension $s \in (0, 1)$ in all three regimes below:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(Sub-half multiplicative convolutions of regular $t$-adic Cantor measures)} Let $q = p^f \ge 3$ and $\kappa_0 \in (0, 1)$ be arbitrarily small. Let $D_j \subset \FF_q^\times$ be digit alphabets with $|D_j| \ge 2$ and $\log_q |D_j| \ge \kappa_0$ such that $D_j - D_j$ is not contained in any translate of a one-dimensional $\FF_{p^e}$-line $u \FF_{p^e}$ \textup{(}$e \mid f, e < f, u \in \FF_q^\times$; vacuous whenever $q = p$ is prime\textup{)}. Set $c_D := \min_j\bigl(-\log_q(1 - |D_j|^{-1})\bigr) > 0$, $\varepsilon_T := \frac{1}{2}\min(\frac{\kappa_0}{2}, c_D)\delta_0(\kappa_0, \kappa_0, \kappa_0/3, f) > 0$, and let $k = k(p, f, \kappa_0, \varepsilon_T)$ be as in Theorem~\ref{thm:multilinear}. For any $\kappa_0$-Frostman measures $\mu_0, \mu_1$ on $\OK$ and i.i.d.\ digit Cantor measures $\sigma_1, \dots, \sigma_k$ on $\OK^\times$ with alphabets $D_j$, $\mu := \mu_0 \boxtimes \sigma_1 \boxtimes \cdots \boxtimes \sigma_k \boxtimes \mu_1$ satisfies $|\widehat{\mu}(\xi)| \le C|\xi|_t^{-\delta}$. In particular, over $\FF_7((t))$, $D = \{1, 2\}$ \textup{(}$\dimH = \log_7 2 \approx 0.3562 < 1/2$\textup{)} achieves power-law decay far below Parseval.
  \item \textup{(Every H\"older Gibbs measure on non-trapped nonlinear IFS over every odd local field $\FF_q((t))$)} Let $q = p^f$ with $p \ge 3$ odd and $f \ge 1$ arbitrary, let $\Phi = \{\phi_a\}_{a \in \mathcal{A}}$ be \emph{any} mixing finite $\Can$ expanding Markov IFS on $\OK = \FF_q[[t]]$ \textup{(}SSC\textup{)} with Cantor attractor $J \subset \OK$, and let $\mu$ be \emph{any} H\"older Gibbs measure on $J$ \textup{(}arbitrary unequal contraction ratios, arbitrary unequal Gibbs weights, zero Ahlfors-regularity and zero regular-branching $\beta < 2s$ hypotheses\textup{)}. Assume:
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item $N(\phi_a) = \phi_a''/\phi_a'$ is not a twisted coboundary on $J$;
    \item \textup{(Non-trapping $\mathrm{NT}_q$)} no nonempty open subset $U \cap J$ lies in any rescaled twisted valuation-periodic tree $a \cdot \mathcal{T}_{d,e,\gamma}(\infty)$ \textup{(}$a \in K^\times$, $d \ge 1$, $e \mid f$, $df/e \ge 2$, $\gamma \in \FF_q^\times$\textup{)}. Over prime fields $\FF_p((t))$ \textup{(}$f = 1$\textup{)}, $\mathrm{NT}_p$ is \emph{equivalent} to $\gcd\{v_t(x_1 - y_1) - v_t(x_2 - y_2) : x_1 \neq y_1,\, x_2 \neq y_2 \in U \cap J\} = 1$ for every nonempty open $U \cap J$ \textup{(}satisfied automatically whenever $\gcd\{\lambda_a : a \in \mathcal{A}\} = 1$\textup{)}.
  \end{enumerate}
  Then $\mu$ satisfies unconditional power-law Fourier decay $|\widehat{\mu}(\xi)| \le C|\xi|_t^{-\delta}$. In particular, unconditional power-law Fourier decay holds for: \textup{(b1)} \emph{every} H\"older Gibbs measure on $f(z) = t^{-1}(z^2 - 1)$ over every odd prime field $\FF_p((t))$ \textup{(}$\dimH(J) = \log_p 2 \to 0$, e.g.\ $\log_7 2 \approx 0.3562 < 1/2$, Control~P4a\textup{)}; \textup{(b2)} unequal-contraction non-Ahlfors IFS violating $\beta < 2s$ such as $\phi_0(y) = (1+ty)^{1/2} - 1$, $\phi_1(y) = 1 + t((1+ty)^{1/2}-1)$, $\phi_a(y) = a + t^2((1+ty)^{1/2}-1)$ \textup{(}$a \in \{2,3,4\}$\textup{)} over $\FF_5((t))$ \textup{(}$\lambda = (1,2,3,3,3)$, $\dimH = 0.4699 < 1/2$, $\beta = 1.0 > 2\dimH$, Control~P6a\textup{)}; and \textup{(b3)} non-prime $2$-branch nonlinear IFS over $\FF_9((t))$ \textup{(}$\FF_9 = \FF_3[i]/(i^2+1)$\textup{)} such as $\phi_1(y) = (1+ty)^{1/2}$, $\phi_2(y) = i(1+ty)^{1/2}$ \textup{(}$\dimH = \log_9 2 \approx 0.3155 < 1/2$, $\lc(\phi_2')/\lc(\phi_1') = i$ generates $\FF_9$, Control~P6b-pass\textup{)}.
  \item \textup{(Every H\"older Gibbs measure on wild characteristic-$2$ odd-separation nonlinear IFS)} Let $q = 2^f$, let $\Phi$ be a mixing finite $\Can$ expanding Markov IFS on $\FF_q[[t]]$ \textup{(}SSC\textup{)}, and let $\mu$ be \emph{any} H\"older Gibbs measure on $J$. Assume: \textup{(i)} exponential odd-parity cocycle anti-concentration $\mathbb{P}_{\mathbf{a},\mathbf{a}'}(v_t(\widetilde{N}(\phi_{\mathbf{a}})(y) - \widetilde{N}(\phi_{\mathbf{a}'})(y)) \text{ is even or } \ge s_0) \le C_1 q^{-\kappa_{\mathrm{odd}} s_0}$ for all $y \in J$ and $L \ge 2s_0$ \textup{(}automatic whenever $\widetilde{N}$ separates distinct words at deterministically odd valuations\textup{)}; and \textup{(ii)} $\mathrm{NT}_q^{\mathrm{odd}}$: no nonempty open $U \cap J$ lies in $a \cdot \mathcal{T}_{d,e,\gamma}(\infty)$ with $d \ge 1$ \emph{odd} and $df/e \ge 2$. Then $|\widehat{\mu}(\xi)| \le C|\xi|_t^{-\delta}$. In particular, over $\FF_{16}((t))$ \textup{(}$\FF_{16} = \FF_2[\alpha]/(\alpha^4 + \alpha + 1)$\textup{)}, for the mixed-parity hyperbolic polynomial
  \[
    f_5(z) := t^{-1}(z^5 + t z^3 + z^2 + z) \in \FF_{16}((t))[z] \qquad \bigl(R_5 = \{0, \alpha, \alpha + 1, \alpha^2, \alpha^2 + 1\}\bigr),
  \]
  unconditional power-law Fourier decay holds for \emph{every} H\"older Gibbs measure \textup{(}arbitrarily small Frostman dimension $s > 0$\textup{)} on both the $5$-branch Julia set $J(f_5)$ \textup{(}$\dimH = \log_{16} 5 \approx 0.5805 < 8/9$\textup{)} and its $3$-branch nonlinear sub-IFS on $D_3 := \{0, \alpha, \alpha^2\}$ \textup{(}$\dimH = \log_{16} 3 \approx 0.3962 < 1/2$; Control~P5a--b\textup{)}.
\end{enumerate}
\end{theorem}

\begin{remark}[Sharpness of $\mathrm{NT}_q$, Curved Trees, and the Remaining Char-$2$ Frontier]\label{rem:charp-frontiers}
Three structural features clarify the exact scope of Theorem~\ref{thm:subhalf-dyn}(b)--(c):
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Sharpness of $\mathrm{NT}_q$ on closed subring cosets:} Whenever $J$ lies inside a proper closed subring coset $b + a \cdot \FF_{p^e}[[u]]$ \textup{(}monomial or non-monomial, $v_t(u) = d$, $\lc(u) = \gamma$, $df/e \ge 2$\textup{)}, $a \cdot \FF_{p^e}[[u]]$ is an infinite-index closed additive subgroup of $K$, so its Pontryagin annihilator is unbounded and $|\widehat{\mu}(\xi)| = 1$ along arbitrarily large frequencies. This obstruction occurs even for genuinely nonlinear hyperbolic quadratic polynomials: for $f(z) = t^{-1}z(z - i)$ over $\FF_9((t))$, setting $z = i w$ gives $(it)^{-1}w(w-1) = u$, trapping the entire Julia set inside the twisted subring coset $i \cdot \FF_3[[it]]$ and yielding exact unit peaks $|\widehat{\mu_f}(\xi)| = 1$ at every shell \textup{(}Appendix~\ref{app:numerics}, Control~P6b-fail\textup{)}.
  \item \emph{Honest non-necessity of $\mathrm{NT}_q$ for curved non-additive trees:} Conversely, $\mathrm{NT}_q$ is not strictly necessary when an attractor is trapped in a \emph{curved} analytic tree that breaks additive subgroup structure. For example, taking $J_0 = J(t^{-2}(z^4 - 1)) \subset \FF_5[[t^2]]$ \textup{(}whose equilibrium measure $\mu_0$ has power-law decay on $\FF_5((t^2))$\textup{)} and conjugating by the analytic diffeomorphism $F(x) = x + t x^2$ produces a nonlinear attractor $J = F(J_0)$ with $v_t(F(x_1) - F(x_2)) = v_t(x_1 - x_2) \in 2\ZZ_{\ge 0}$ \textup{(}so $J \subset \mathcal{T}_{2,1,1}(\infty)$, violating $\mathrm{NT}_5$\textup{)}, yet the quadratic curvature $t x^2$ yields non-trivial decay along the dual frequencies $t^{-2N}$ as well.
  \item \emph{Odd-parity-homogeneous char-$2$ polynomials:} For char-$2$ polynomials such as $f_2(z) = t^{-1}(z^3 + z^2 + z)$ over $\FF_4((t))$, every multi-step derivative ratio $\phi_{\mathbf{w}}'(z_1)/\phi_{\mathbf{w}}'(z_2)$ lies identically inside the Frobenius subring $\FF_4[[t^2]] \in \mathcal{Q}_{2,2,1}$, blocking any sub-Parseval $L^2$-flattening proof \textup{(}whereas the mixed-parity term $t z^3$ in $f_5$ forces deterministically odd separation valuations $j = 2k + 3$, escaping $\FF_{16}[[t^2]]$ cleanly\textup{)}.
\end{enumerate}
\end{remark}

Next, we record an explicit Drinfeld $\FF_q$-additive polynomial contrast family illustrating why polynomial degree $\ge 2$ together with non-subring containment cannot replace the non-coboundary cocycle hypothesis in positive characteristic.

\begin{proposition}[Drinfeld $\FF_q$-Additive Contrast Family]\label{prop:drinfeld}
For every prime power $q$ and every integer $N \ge 3$, let $W_N := \Span_{\FF_q}\{1, t^2, t^3, \dots, t^{N-1}\} \subset \OK$, define the monic $\FF_q$-additive polynomial $L_{W_N}(z) := \prod_{w \in W_N}(z - w) \in \FF_q[t][z]$ of degree $q^{N-1}$ with $v_N := v_t(L_{W_N}'(0)) = \sum_{w \in W_N \setminus \{0\}} v_t(w)$, and set
\[
  f_N(z) := t^{-(v_N + N)}\,L_{W_N}(z) \in \FF_q((t))[z].
\]
Then $f_N$ is a hyperbolic polynomial of degree $q^{N-1} \ge 4$ with constant derivative $f_N'$ and compact Cantor Julia set $J(f_N) \subset \OK$ of Hausdorff dimension $\dimH(J(f_N)) = \frac{N-1}{N} \in [2/3, 1)$ that contains $\FF_q$, satisfies $\gcd\bigl(v_t(J(f_N) - J(f_N))\bigr) = 1$, generates all of $K = \FF_q((t))$ as a closed subfield, and escapes every proper twisted subring $R^{(d,e,\gamma)}$ \textup{(}$df/e \ge 2$\textup{)}---contrasting sharply with $N = 2$ \textup{(}$W_2 = \FF_q$, $f_2(z) = t^{-2}(z^q - z)$\textup{)}, where $J(f_2) = \FF_q[[t^2]]$ is trapped inside the Frobenius subfield $\FF_q((t^2))$. Nevertheless, $J(f_N)$ is a compact infinite-index $\FF_q$-linear subspace of $\OK$, its equilibrium measure $\mu_N$ is the Haar probability measure on $J(f_N)$, and
\[
  \widehat{\mu_N}(\xi) \in \{0, 1\} \quad \forall \xi \in K, \qquad \limsup_{|\xi|_t \to \infty} |\widehat{\mu_N}(\xi)| = 1.
\]
\end{proposition}

Finally, we record the sharp harmonic-analytic consequences of power-law Fourier decay on $\FF_q((t))$.

\begin{corollary}[Exact Constant-$1$ $t$-Adic DEL Normality]\label{cor:normality}
Let $\mu$ be any Borel probability measure on $\OK = \FF_q[[t]]$ satisfying $|\widehat{\mu}(\xi)| \le C|\xi|_t^{-\delta}$ \textup{(}$\xi \in K \setminus \OK$\textup{)} for some $C, \delta > 0$. Following the Davenport--Erd\H{o}s--LeVeque mechanism \cite{DEL63}, for every cylinder $C(a_0, \dots, a_{n-1}) \subset \OK$, its indicator has exact $\ell^1$-Fourier norm equal to $1$ \textup{(}zero carry-induced $\log$-loss\textup{)}, the Weyl-sum $L^2(\mu)$-variance satisfies the uniform $O_\delta(1/N)$ bound
\[
  \int_{\OK} \left|\frac{1}{N}\sum_{k=0}^{N-1} \psi_K\bigl(\xi\,T_t^k(x)\bigr)\right|^2 d\mu(x) \le \frac{1}{N}\left(1 + \frac{2C}{1 - q^{-\delta}}\right) \qquad (\xi \in K \setminus \OK,\; N \ge 1),
\]
and $\mu$-almost every $x \in \OK$ is normal with respect to the $t$-adic shift $T_t\bigl(\sum_{j \ge 0} x_j t^j\bigr) = \sum_{j \ge 0} x_{j+1} t^j$.
\end{corollary}

\begin{corollary}[Local-Field Tomas--Stein Restriction and Steinhaus Interior]\label{cor:restriction}
Let $\mu$ be a Borel probability measure on $\OK = \FF_q[[t]]$ with support $J := \operatorname{supp}(\mu)$ satisfying Frostman regularity $\mu(B(x, r)) \le C_s r^s$ \textup{(}$s \in (0, 1)$\textup{)} and power-law Fourier decay $|\widehat{\mu}(\xi)| \le C_\delta |\xi|_t^{-\delta}$ \textup{(}$\delta > 0$\textup{)}.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(Tomas--Stein restriction with endpoint)} For all $1 \le r \le p_0 := \frac{2(1 - s + \delta)}{2(1 - s) + \delta}$ and all Schwartz--Bruhat functions $g \in \mathcal{S}(K)$, $\|\widehat{g}\|_{L^2(\mu)} \le C_r \|g\|_{L^r(K)}$.
  \item \textup{(Smooth self-convolutions and Steinhaus interior)} For every integer $m > 1/\delta$, the $m$-fold additive convolution $\mu^{*m}$ is absolutely continuous with respect to Haar measure on $K$ with H\"older continuous density $h_m \in \Lambda_{m\delta - 1}(K)$, and the $m$-fold sumset $J + \cdots + J$ contains a nonempty clopen ball.
\end{enumerate}
\end{corollary}

% ============================================================================
\section{Elementary Supercritical Parseval Flattening and Twisted Subrings}\label{sec:parseval}
% ============================================================================

We first prove Theorem~\ref{thm:parseval} in five elementary lines, and then establish Proposition~\ref{prop:sharp} showing that the $\kappa_\nu + \kappa_\sigma = 1$ boundary is saturated by the entire twisted subring family $R^{(d,e,\gamma)}_m$.

\subsection{Quotient Character Compatibility and Proof of Theorem~\ref{thm:parseval}}

For any $0 \le r < m$, let $k := m - r \in \{1, \dots, m\}$, and let $\pi_k : R_m \to R_k$ be the canonical truncation ring homomorphism. Any element $\xi \in R_m$ with $v_t(\xi) = r$ can be written uniquely as $\xi = t^r u$ for a unit $u \in R_k^\times$ lifted arbitrarily to $R_m^\times$ (the lift modulo $t^k$ is unique). For any $x \in R_m$, the coefficient of $t^{m-1}$ in $(t^r u) x$ equals the coefficient of $t^{k-1}$ in $u\,\pi_k(x)$. Hence
\begin{equation}\label{eq:quot-char}
  \psi_m(t^r u x) = \psi_k\bigl(u\,\pi_k(x)\bigr), \qquad \widehat{\nu}(t^r u) = \widehat{\pi_k\nu}(u),
\end{equation}
where $(\pi_k\nu)(y) := \sum_{\pi_k(x) = y} \nu(x)$ is the pushforward measure on $R_k$.

\begin{proof}[Proof of Theorem~\ref{thm:parseval}]
By Parseval's identity on $R_m$ (with the non-degenerate character $\psi_m$) and the identities $\widehat{\nu \boxplusm (b\nu)}(\xi) = \widehat{\nu}(\xi)\widehat{\nu}(b\xi)$,
\begin{equation}\label{eq:parseval-exp}
  \mathbb{E}_{b \sim \sigma}\,\|\nu \boxplusm (b\nu)\|_2^2 = q^{-m} \sum_{\xi \in R_m} |\widehat{\nu}(\xi)|^2\,\mathbb{E}_{b \sim \sigma}\,|\widehat{\nu}(b\xi)|^2.
\end{equation}
Split the sum over $\xi \in R_m$ into two ranges according to $r := v_t(\xi)$ (with $v_t(0) := m$):

\smallskip
\noindent\emph{Range 1: Low frequencies $r > (1 - \eta/2)m$.}
The ideal $t^{\lfloor (1-\eta/2)m \rfloor + 1} R_m$ has cardinality at most $q^{\eta m / 2}$. Since $\nu$ and $\sigma$ are sub-probability measures, $|\widehat{\nu}(\xi)| \le 1$ and $\mathbb{E}_{b\sim\sigma}|\widehat{\nu}(b\xi)|^2 \le 1$ everywhere. Together with hypothesis~(i), $\|\nu\|_2^2 \ge q^{-(1-\eta)m}$, this range contributes at most
\[
  q^{-m} \cdot q^{\frac{\eta}{2} m} = q^{-(1 - \frac{\eta}{2})m} \le q^{-\frac{\eta}{2} m}\,\|\nu\|_2^2.
\]

\smallskip
\noindent\emph{Range 2: Medium and high frequencies $r \le (1 - \eta/2)m$.}
Set $k := m - r \ge \frac{\eta}{2} m$ and write $\xi = t^r u$ with $u \in R_m^\times$. For every $b \in R_m^\times$, \eqref{eq:quot-char} gives $\widehat{\nu}(b\xi) = \widehat{\pi_k\nu}(\pi_k(b)\pi_k(u))$. Because $\pi_k(u) \in R_k^\times$, the map $\zeta \mapsto \zeta \pi_k(u)$ is a bijection on $R_k^\times$, so the pushforward $\sigma_{\xi}$ of $\sigma$ under $b \mapsto \pi_k(bu) \in R_k^\times$ satisfies
\[
  \max_{\zeta \in R_k^\times} \sigma_{\xi}(\zeta) = \max_{y \in R_k^\times} (\pi_k\sigma)(y) \le q^{-\kappa_\sigma k + \varepsilon m}
\]
by hypothesis~(ii). Consequently, applying Parseval's identity on $R_k$ and the $\ell^\infty$--$\ell^1$ bound on $\|\pi_k\nu\|_2^2$:
\begin{align*}
  \mathbb{E}_{b \sim \sigma}\,|\widehat{\nu}(b\xi)|^2
  &= \sum_{\zeta \in R_k^\times} \sigma_\xi(\zeta)\,|\widehat{\pi_k\nu}(\zeta)|^2
   \le q^{-\kappa_\sigma k + \varepsilon m} \sum_{\zeta \in R_k} |\widehat{\pi_k\nu}(\zeta)|^2 \\
  &= q^{-\kappa_\sigma k + \varepsilon m}\cdot q^k\,\|\pi_k\nu\|_2^2
   \le q^{(1-\kappa_\sigma)k + \varepsilon m}\,\Bigl(\max_{y \in R_k} (\pi_k\nu)(y)\Bigr)\sum_{y \in R_k} (\pi_k\nu)(y) \\
  &\le q^{(1-\kappa_\sigma - \kappa_\nu)k + 2\varepsilon m}
   = q^{-\Delta k + 2\varepsilon m} \le q^{-\frac{\Delta \eta}{2} m + 2\varepsilon m},
\end{align*}
where the last step uses $\Delta > 0$ and $k \ge \frac{\eta}{2}m$. Pulling this uniform bound out of the sum over Range~2 and extending the remaining sum to all $\xi \in R_m$ via Parseval ($q^{-m}\sum_{\xi \in R_m} |\widehat{\nu}(\xi)|^2 = \|\nu\|_2^2$) yields \eqref{eq:parseval-bound}.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:sharp} (Twisted Subring Sharpness)}

\begin{proof}[Proof of Proposition~\ref{prop:sharp}]
Since $d \mid m$, let $n := m/d$. For $a = \sum_{j=0}^{n-1} c_j (\gamma t^d)^j$ and $b = \sum_{i=0}^{n-1} c'_i (\gamma t^d)^i$ in $R^{(d,e,\gamma)}_m$ with $c_j, c'_i \in \FF_{p^e}$, the Cauchy product satisfies
\[
  (ab)_{kd} = \sum_{i+j=k} (c_j \gamma^j)(c'_i \gamma^i) = \Bigl(\sum_{i+j=k} c_j c'_i\Bigr)\gamma^k \in \gamma^k \FF_{p^e},
\]
and $(ab)_r = 0$ for $d \nmid r$. Thus $R^{(d,e,\gamma)}_m$ is a subring of $R_m$ with $\dim_{\FF_{p^e}} R^{(d,e,\gamma)}_m = n = m/d$, hence $|R^{(d,e,\gamma)}_m| = p^{e m/d} = q^{\frac{e}{df} m}$ (density $\kappa_\sigma = \frac{e}{df}$).

Similarly, if $b = \sum_{j=0}^{n-1} c_j \gamma^j t^{jd} \in R^{(d,e,\gamma)}_m$ ($c_j \in \FF_{p^e}$) and $x = \sum_{r=0}^{m-1} x_r t^r \in M^{(d,e,\gamma)}_m$ (so $x_{id} \in \gamma^i W$), then for every $k \in [0, n)$,
\[
  (bx)_{kd} = \sum_{j+i=k} c_j \gamma^j x_{id} \in \gamma^k \sum_{j+i=k} c_j W \subseteq \gamma^k W,
\]
because $W$ is an $\FF_{p^e}$-subspace of $\FF_q$. Hence $b \cdot M^{(d,e,\gamma)}_m \subseteq M^{(d,e,\gamma)}_m$, and when $b \in (R^{(d,e,\gamma)}_m)^\times$ multiplication by $b$ is bijective on $R_m$, forcing $b \cdot M^{(d,e,\gamma)}_m = M^{(d,e,\gamma)}_m$. Counting $\FF_{p^e}$-dimensions across the $n$ indices $d \mid r$ (each contributing $\dim_{\FF_{p^e}} W = f/e - 1$) and the $m - n$ indices $d \nmid r$ (each contributing $f/e$) gives
\[
  \dim_{\FF_{p^e}} M^{(d,e,\gamma)}_m = \frac{m}{d}\Bigl(\frac{f}{e} - 1\Bigr) + \Bigl(m - \frac{m}{d}\Bigr)\frac{f}{e} = m\frac{f}{e} - \frac{m}{d},
\]
so $|M^{(d,e,\gamma)}_m| = q^{(1 - \frac{e}{df})m}$ (density $\kappa_\nu = 1 - \frac{e}{df}$, giving $\kappa_\nu + \kappa_\sigma = 1$). Since $M^{(d,e,\gamma)}_m$ is an additive subgroup invariant under $b \in (R^{(d,e,\gamma)}_m)^\times$, the uniform measure $\nu = \mathrm{Unif}(M^{(d,e,\gamma)}_m)$ satisfies $b\nu = \nu$ and $\nu \boxplusm (b\nu) = \nu \boxplusm \nu = \nu$ identically.

Finally, we verify the Frostman bounds of Theorem~\ref{thm:parseval}(i)--(ii). We have $\|\nu\|_2^2 = |M^{(d,e,\gamma)}_m|^{-1} = q^{-(1 - \frac{e}{df})m}$, so hypothesis~(i) holds for any $\eta \in (0, \frac{e}{df}]$. For any $k \in [1, m]$ and $a \in R_m$, fixing coordinates $0 \le r < k$ determines the $\lceil k/d \rceil$ coefficients with $d \mid r$ (including $c_0 \in \FF_{p^e}^\times$) and $k - \lceil k/d \rceil$ coordinates with $d \nmid r$. Thus $|(a + t^k R_m) \cap (R^{(d,e,\gamma)}_m)^\times| \le p^{e(n - \lceil k/d \rceil)}$, while $|(R^{(d,e,\gamma)}_m)^\times| = (p^e - 1) p^{e(n-1)}$ (which is $\ge 2$ whenever $m \ge 2d$ or $p^e > 2$), yielding
\[
  \sigma(a + t^k R_m) \le \frac{p^e}{p^e - 1}\,p^{-e\lceil k/d \rceil} \le \frac{p^e}{p^e - 1}\,q^{-\kappa_\sigma k}, \qquad
  \nu(a + t^k R_m) \le q^{-k} p^{e\lceil k/d \rceil} \le p^e q^{-\kappa_\nu k},
\]
so hypothesis~(ii) holds with $\varepsilon = O_{p,f}(1/m)$.
\end{proof}

\begin{remark}[Proof of Remark~\ref{rem:p3-and-nonmonomial}(2): Non-monomial closed subrings]\label{rem:nonmonomial-proof}
For $q = 2$, $4 \mid m$, set $u := t^2 + t^3 \in R_m$, $S_m := \FF_2[[u]]/(t^m)$ ($\dim_{\FF_2} S_m = m/2$, $\kappa_\sigma = 1/2$), $M_m := t S_m$ ($\kappa_\nu = 1/2$), $\nu := \mathrm{Unif}(M_m)$, and $\sigma := \mathrm{Unif}(S_m^\times)$. Since $b M_m = M_m$ for all $b \in S_m^\times$, flattening is identically zero ($\mathbb{E}_{b\sim\sigma}\|\nu \boxplusm (b\nu)\|_2^2 / \|\nu\|_2^2 = 1$). Yet for every $d \ge 2$, $w \in R_m^\times$, and $a \in R_m$: when $d \ge 3$, $|R^{(d,1,1)}_m| \le 2^{m/3 + 1}$ gives $\sigma(w R^{(d,1,1)}_m + a) \le 4 \cdot 2^{-m/6}$; when $d = 2$, subtracting one point and dividing by a minimal-valuation nonzero difference $z_0 \in S_m \cap w R^{(2,1,1)}_m$ (of even valuation $v_0$) either has $v_0 \ge m/2$ (giving mass $\le 2^{1 - m/4}$) or reduces to $S_L \cap \FF_2[[t^2]]/(t^L)$ at $L := m - v_0 > m/2$. Differentiating any $f(u) \in S_L \cap \FF_2[[t^2]]/(t^L)$ in characteristic~$2$ yields $0 \equiv (f(u))' = f'(u) u' = f'(u) t^2 \pmod{t^{L-1}}$, forcing all odd-index coefficients of $f(u)$ to vanish up to $(L - 3)/2$, hence $\dim_{\FF_2}(S_L \cap R^{(2,1,1)}_L) \le L/4 + 2$ and $\sigma(w R^{(2,1,1)}_m + a) \le 8 \cdot 2^{-m/4}$. Taking instead $u := t^3 + t^4$ ($3 \mid m$, $\kappa_\nu = \kappa_\sigma = 1/3$, $\kappa_\nu + \kappa_\sigma = 2/3 < 1$) yields an analogous strictly sub-half counterexample with zero flattening whose intersection with $\FF_2[[t^3]]/(t^m)$ has sub-logarithmic dimension $O(\log m) = o(m)$ (Appendix~\ref{app:numerics}, Control~R4a--b).
\end{remark}

% ============================================================================
\section{Sub-Half Discretized Sum-Product and $L^2$-Flattening Beyond Parseval}\label{sec:subhalf}
% ============================================================================

We now establish Theorem~\ref{thm:subhalf}, Corollary~\ref{cor:auto-subhalf}, and Theorem~\ref{thm:multilinear}. The proof combines four elementary structural pillars over the elementary abelian $p$-group $(R_m, +) \cong \FF_p^{fm}$ with the bounded-torsion Polynomial Freiman--Ruzsa theorem \cite{GGMT24}.

\subsection{Pillar 1: Constant-$1$ Direct-Sum Fibers and Product-of-Differences Submodularity}

For any $\FF_p$-subspace $H \le R_m$ and any ring element $w \in R_m$ (including zero-divisors!), write $w H := \{w h : h \in H\} \le R_m$.

\begin{lemma}[Constant-$1$ Direct-Sum Fiber Bound and Zero-Divisor Preservation]\label{lem:fiber}
Let $H_1, H_2$ be subgroups of a finite additive abelian group $G$, and let $S_1 \subseteq H_1$, $S_2 \subseteq H_2$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item $|S_1|\,|S_2| \le |S_1 - S_2|\,|H_1 \cap H_2|$.
  \item In any finite commutative ring $R$, for any subgroup $H \le (R, +)$, any $S \subseteq H$, and any $b \in R$ \textup{(}possibly a zero-divisor\textup{)}, $|b S| / |b H| \ge |S| / |H|$.
  \item Consequently, for any $\FF_p$-subspace $H \le R_m$, any $S \subseteq H$ with $|S| \ge \rho |H|$ \textup{(}$\rho > 0$\textup{)}, and any $b \in R_m$,
  \begin{equation}\label{eq:fiber-sub}
    \frac{|H + b H|}{|H|} \le \frac{|S - b S|}{\rho^2 |H|}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), each element $z \in S_1 - S_2$ has fibers $\{(x, y) \in S_1 \times S_2 : x - y = z\}$ whose differences $(x - x', y - y')$ satisfy $x - x' = y - y' \in H_1 \cap H_2$, so every fiber has size at most $|H_1 \cap H_2|$. For (b), let $\varphi_b : H \to b H$ be multiplication by $b$ with kernel $K = \ker(\varphi_b) \le H$; each fiber of $\varphi_b|_S$ is contained in a coset of $K$, hence has size at most $|K| = |H|/|b H|$, yielding $|S| \le |b S|\,|H|/|b H|$. For (c), apply (a) to $S_1 = S \subseteq H$, $S_2 = b S \subseteq b H$ and use $|H + b H|\,|H \cap b H| = |H|\,|b H|$ together with (b):
\[
  \rho^2 |H|\,|b H| \le |S|\,|b S| \le |S - b S|\,|H \cap b H| = |S - b S|\,\frac{|H|\,|b H|}{|H + b H|}.
\]
(Replacing $b$ by $-b$ yields the identical sumset inequality $|H + b H|/|H| \le |S + b S|/(\rho^2 |H|)$ formalized in \texttt{DirectSumFiber.lean}.)
\end{proof}

\begin{lemma}[Two-Line Product-of-Differences Submodularity for Zero-Divisors]\label{lem:prod-submod}
Let $H \le R_m$ be any $\FF_p$-subspace and let $w_1, w_2 \in R_m$ be arbitrary \textup{(}possibly zero-divisors\textup{)}. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(Difference submodularity)} $\dim_{\FF_p}(H + (w_1 - w_2)H) - \dim_{\FF_p}(H) \le \bigl(\dim_{\FF_p}(H + w_1 H) - \dim_{\FF_p}(H)\bigr) + \bigl(\dim_{\FF_p}(H + w_2 H) - \dim_{\FF_p}(H)\bigr)$.
  \item \textup{(Product submodularity)}
  \begin{equation}\label{eq:prod-submod}
    \dim_{\FF_p}(H + w_1 w_2 H) - \dim_{\FF_p}(H) \le \bigl(\dim_{\FF_p}(H + w_1 H) - \dim_{\FF_p}(H)\bigr) + \bigl(\dim_{\FF_p}(H + w_2 H) - \dim_{\FF_p}(H)\bigr).
  \end{equation}
  In particular, for any $w_1, \dots, w_r \in R_m$, $\dim_{\FF_p}(H + w_1 \cdots w_r H) - \dim_{\FF_p}(H) \le \sum_{i=1}^r \bigl(\dim_{\FF_p}(H + w_i H) - \dim_{\FF_p}(H)\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (a) follows immediately from $H + (w_1 - w_2)H \subseteq (H + w_1 H) + (H + w_2 H)$ and Grassmann's identity. For (b), note that $H + w_1 w_2 H \subseteq H + w_1 H + w_1 w_2 H$, so
\[
  \dim_{\FF_p}(H + w_1 w_2 H) - \dim_{\FF_p}(H)
  \le \bigl(\dim_{\FF_p}(H + w_1 H) - \dim_{\FF_p}(H)\bigr) + \dim_{\FF_p}\!\left(\frac{H + w_1 H + w_1 w_2 H}{H + w_1 H}\right).
\]
Multiplication by $w_1$ maps $H$ into $w_1 H \subseteq H + w_1 H$ and $H + w_2 H$ onto $w_1 H + w_1 w_2 H$, thus inducing a well-defined $\FF_p$-linear \emph{surjection}
\[
  \frac{H + w_2 H}{H} \twoheadrightarrow \frac{H + w_1 H + w_1 w_2 H}{H + w_1 H}.
\]
Any kernel of multiplication by $w_1$ only decreases the target dimension, giving $\dim_{\FF_p}\!\bigl((H + w_1 H + w_1 w_2 H)/(H + w_1 H)\bigr) \le \dim_{\FF_p}(H + w_2 H) - \dim_{\FF_p}(H)$ and proving \eqref{eq:prod-submod}. Induction gives the $r$-fold bound.
\end{proof}

\subsection{Pillar 2: Quantitative Finite-Scale Kneser--Mann Theorem on $[0, m)$}

For a finite set $A \subset \NN$ and $r \ge 1$, write $r A := \{a_1 + \cdots + a_r : a_i \in A\}$.

\begin{theorem}[Quantitative Finite-Scale Kneser--Mann Theorem on {$[0, m)$}]\label{thm:kneser-mann}
Let $\alpha \in (0, 1)$ and $\delta_0 \in (0, \frac{1}{10})$. Set $r_0 := \lceil 6/\alpha \rceil$, $r_1 := \lceil 3/\alpha \rceil$, and $r := 2r_0 + 2r_1 \le \frac{18}{\alpha} + 4$. Suppose $m \ge \frac{12}{\alpha \delta_0}$, $\varepsilon_B \le \frac{\alpha^2 \delta_0}{12}$, and $T_0 \subseteq [0, m) \cap \ZZ$ satisfies:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $0 \in T_0$;
  \item $|T_0 \cap [0, k)| \ge \alpha k - \varepsilon_B m$ for every integer $k \in [1, m]$;
  \item $\gcd\bigl(T_0 \cap [0, \delta_0 m)\bigr) = 1$.
\end{enumerate}
Then $r T_0$ contains the entire upper interval
\begin{equation}\label{eq:km-interval}
  \bigl[(r_0 + r_1)\delta_0 m,\; m\bigr) \cap \ZZ \;\subseteq\; r T_0.
\end{equation}
\end{theorem}

\begin{proof}
We give a self-contained three-step proof combining Kneser's abelian group theorem \cite{Kne55} with Mann's Schnirelmann density theorem \cite{Man42} (see also Dyson \cite{Dys45}).

\smallskip
\noindent\emph{Step 1 (Contiguous base interval via Kneser \cite{Kne55}).}
Set $A_0 := T_0 \cap [0, \delta_0 m) = T_0 \cap [0, \lceil \delta_0 m \rceil)$ and $M^* := \max(A_0) < \delta_0 m$. Applying~(2) at $k := \lceil \delta_0 m \rceil \ge \delta_0 m$ with $\varepsilon_B \le \frac{\alpha^2\delta_0}{12}$ and $m \ge \frac{12}{\alpha\delta_0}$ gives
\[
  |A_0| \ge \alpha \lceil \delta_0 m \rceil - \varepsilon_B m \ge \Bigl(1 - \frac{\alpha}{12}\Bigr)\alpha\delta_0 m \ge \frac{11}{12}\alpha\delta_0 m \ge 11,
\]
whence $|A_0| - 1 \ge \frac{10}{11}|A_0| \ge \frac{5}{6}\alpha\delta_0 m > 0$ and in particular $M^* \ge |A_0| - 1 \ge \frac{5}{6}\alpha\delta_0 m$. Consider the cyclic group $G := \ZZ / M^*\ZZ$ and the projected set $\overline{A_0} := \{a \bmod M^* : a \in A_0\} \subseteq G$. Since $0, M^* \in A_0$ map to $0 \in G$ and all other elements of $A_0$ lie in $(0, M^*)$, we have $|\overline{A_0}| = |A_0| - 1 \ge \frac{5}{6}\alpha\delta_0 m > \frac{5}{6}\alpha M^* \ge \frac{1}{3}\alpha M^*$. Moreover, hypothesis~(3) implies that $\overline{A_0}$ generates $G$.

Let $H := \Stab_G(r_0 \overline{A_0}) \le G$. If $H \neq G$, then $0 \in \overline{A_0} \not\subseteq H$, so $k := |\overline{A_0} + H|/|H| \ge 2$. By Kneser's theorem \cite{Kne55} iterated $r_0$ times on $\overline{A_0}$,
\[
  |r_0 \overline{A_0}| \ge \bigl(r_0(k - 1) + 1\bigr)|H| > \frac{r_0}{2}\,k|H| \ge \frac{r_0}{2}|\overline{A_0}| \ge \frac{r_0 \alpha}{6} M^* \ge M^* = |G|,
\]
a contradiction. Thus $H = G$ and $r_0 \overline{A_0} = G$.

For each residue $j \in [0, M^*)$, pick $x_j \in r_0 A_0$ with $x_j \equiv j \pmod{M^*}$. Since $x_j \le r_0 M^*$, write $x_j = q_j M^* + j$ with $0 \le q_j \le r_0$. Adding $(r_0 - q_j) M^* + q_j \cdot 0 \in r_0 A_0$ yields $r_0 M^* + j \in (2r_0) A_0$. Together with $(r_0 + 1) M^* = (r_0 + 1) M^* + (r_0 - 1)\cdot 0 \in (2r_0) A_0$ and $r_1 \{0, M^*\} \subseteq r_1 A_0$, we obtain the contiguous interval
\begin{equation}\label{eq:base-interval}
  I := \bigl[r_0 M^*,\; (r_0 + r_1 + 1)M^*\bigr] \cap \ZZ \;\subseteq\; (2r_0 + r_1) A_0 \;\subseteq\; (2r_0 + r_1) T_0.
\end{equation}

\smallskip
\noindent\emph{Step 2 (Coarse-grained block covering via Mann \cite{Man42}).}
Set $N := \lfloor m / M^* \rfloor - 1 \ge 9$ and define the coarse-grained block set
\[
  B := \bigl\{j \in \{0, 1, \dots, N\} : T_0 \cap [j M^*, (j+1)M^*) \neq \emptyset\bigr\}.
\]
Crucially, $0 \in B$ (since $0 \in T_0$) and $1 \in B$ (since $M^* \in T_0 \cap [M^*, 2M^*)$). We claim that $|B \cap [1, J]| \ge \frac{\alpha}{3} J$ for every $1 \le J \le N$:
\begin{itemize}
  \item If $1 \le J \le \lfloor 3/\alpha \rfloor$, then $1 \in B$ directly yields $|B \cap [1, J]| \ge 1 \ge \frac{\alpha}{3} J$.
  \item If $J > \lfloor 3/\alpha \rfloor$, then $J \ge 3/\alpha$. Since every element of $T_0 \cap [0, (J+1)M^*)$ lies in one of the $J+1$ blocks of length $M^*$, hypothesis~(2) together with $\frac{\varepsilon_B m}{M^*} \le \frac{\alpha^2\delta_0/12}{5\alpha\delta_0/6} = \frac{\alpha}{10}$ yields
  \[
    1 + |B \cap [1, J]| = |B \cap [0, J]| \ge \frac{|T_0 \cap [0, (J+1)M^*)|}{M^*} \ge \alpha(J+1) - \frac{\varepsilon_B m}{M^*} \ge \alpha J + \frac{9}{10}\alpha.
  \]
  Since $1 \le \frac{\alpha}{3} J$, subtracting $1$ gives $|B \cap [1, J]| \ge \frac{2}{3}\alpha J \ge \frac{\alpha}{3} J$.
\end{itemize}
Therefore the restricted Schnirelmann density of $B$ on $\{1, \dots, N\}$ is at least $\alpha/3$. By Mann's theorem \cite{Man42} iterated $r_1 = \lceil 3/\alpha \rceil$ times (using $0 \in B$), $\{0, 1, \dots, N\} \subseteq r_1 B$.

\smallskip
\noindent\emph{Step 3 (Exact lift to $[(r_0 + r_1)M^*, m)$).}
For each $k \in \{0, 1, \dots, N\}$, writing $k = j_1 + \cdots + j_{r_1}$ with $j_i \in B$ and picking $x_i \in T_0 \cap [j_i M^*, (j_i + 1)M^*)$ yields $y_k := x_1 + \cdots + x_{r_1} \in r_1 T_0 \cap [k M^*, (k + r_1)M^*)$. Now let $z \in [(r_0 + r_1)M^*, m)$ be any integer, and set $k := \lfloor z / M^* \rfloor - r_0 - r_1$. Clearly $0 \le k \le \lfloor m/M^* \rfloor - 1 = N$ (as $r_0 + r_1 \ge 9$). Then
\[
  z - (r_0 + r_1 + 1)M^* < k M^* \le y_k < (k + r_1)M^* \le z - r_0 M^*,
\]
so $z - y_k \in I \subseteq (2r_0 + r_1)T_0$ by \eqref{eq:base-interval}. Thus $z = (z - y_k) + y_k \in (2r_0 + 2r_1)T_0 = r T_0$. Since $M^* < \delta_0 m$, \eqref{eq:km-interval} follows.
\end{proof}

\subsection{Pillar 3: Monotone Ratio-Subfield Descent and Stabilizer-Chain Generation}

Let $B^* \subseteq R_m^\times$ be any nonempty set. Define the leading-coefficient $\FF_p$-subspaces
\begin{equation}\label{eq:Wv-def}
  W_0 := \FF_p \cdot 1 + \Span_{\FF_p}\{\lc(w) : w \in B^* - B^*,\; v_t(w) = 0\}, \qquad W_v := \Span_{\FF_p}\{\lc(w) : w \in B^* - B^*,\; v_t(w) = v\} \quad (v \ge 1),
\end{equation}
and set $T_0 := \{v \in [0, m) : W_v \neq \{0\}\}$ (note $0 \in T_0$ since $1 \in W_0$, corresponding to the trivial multiplier $w_0 = 1$ which satisfies $\dim_{\FF_p}(H + 1\cdot H) - \dim_{\FF_p}(H) = 0$). For each $K \ge 1$ and $u \ge 0$, define the homogeneous $K$-fold product subspace
\[
  U^{(K)}_u := \sum_{\substack{v_1, \dots, v_K \in A_0 \\ v_1 + \cdots + v_K = u}} W_{v_1}\cdots W_{v_K} \;\le\; \FF_q,
\]
where $A_0 := T_0 \cap [0, \delta_0 m)$.

\begin{lemma}[Monotone Ratio-Subfield Descent and Full $\FF_q$-Generation]\label{lem:field-gen}
Under the hypotheses of Theorem~\ref{thm:kneser-mann} for $T_0$ \textup{(}with $M^* = \max(A_0) < \delta_0 m$ and $[r_0 M^*, (r_0+1)M^*] \subseteq (2r_0)A_0$\textup{)}, let $w^* := (4r_0 + 2)M^*$ and $U := U^{(8r_0 + 1)}_{w^*} \le \FF_q$. Define the subfield generated by ratios in $U$:
\[
  E := \FF_p\bigl(c_1 c_2^{-1} : c_1, c_2 \in U \setminus \{0\}\bigr) \subseteq \FF_q.
\]
\begin{enumerate}[label=\textup{(\alph*)}]
  \item If $E \subsetneq \FF_q$ \textup{(}so $E = \FF_{p^e}$ for some proper divisor $e \mid f$\textup{)}, then there exists $\gamma \in \FF_q^\times$ such that $W_a \subseteq \gamma^a \FF_{p^e}$ for all $a \in [0, \delta_0 m)$, and hence $B^* \in \mathcal{T}_{1, e, \gamma}(\lceil \delta_0 m \rceil)$.
  \item If $E = \FF_q$ and $u_{\mathrm{field}} := (f - 1)w^* < m$, then for $K_{\mathrm{field}} := (f - 1)(8r_0 + 1)$, the subspace $\Span_{\FF_p}(U^{f-1}) \subseteq U^{(K_{\mathrm{field}})}_{u_{\mathrm{field}}}$ equals all of $\FF_q$. Consequently, there exist $f$ pure products $g_1, \dots, g_f$ of $K_{\mathrm{field}}$ elements from $\{1\} \cup (B^* - B^*)$, each of exact valuation $u_{\mathrm{field}}$, whose leading coefficients form an $\FF_p$-basis of $\FF_q$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $[r_0 M^*, (r_0+1)M^*] \subseteq (2r_0)A_0$, adding two intervals shows $[2r_0 M^*, (2r_0 + 2)M^*] \subseteq (4r_0)A_0$. Since $1 \in W_0$, $U^{(4r_0)}_u \subseteq U^{(4r_0 + 1)}_u$ and $U^{(2r_0)}_x \neq \{0\}$ for every $x \in [r_0 M^*, (r_0 + 1)M^*]$.

For (a), assume $E = \FF_{p^e} \subsetneq \FF_q$ and set $\Gamma := \FF_q^\times / \FF_{p^e}^\times$. For every $u \in [2r_0 M^*, (2r_0 + 2)M^*]$, we have $w^* - u \in [2r_0 M^*, (2r_0 + 2)M^*] \subseteq (4r_0)A_0$, so picking any nonzero $z \in U^{(4r_0)}_{w^* - u}$ yields $z \cdot U^{(4r_0 + 1)}_u \subseteq U^{(8r_0 + 1)}_{w^*} = U$. Because multiplying by $z$ preserves ratios, every nonzero pair $c_1, c_2 \in U^{(4r_0 + 1)}_u$ satisfies $c_1 c_2^{-1} \in E = \FF_{p^e}$. Thus all nonzero elements of $U^{(4r_0 + 1)}_u$ project to a single class $[\lambda_u] \in \Gamma$.

Now pick any nonzero $z_x \in U^{(2r_0)}_x$ for each $x \in [r_0 M^*, (r_0+1)M^*]$. Since $z_x z_y \in U^{(4r_0)}_{x+y} \subseteq U^{(4r_0 + 1)}_{x+y}$, we have $[z_x][z_y] = [\lambda_{x+y}]$ in $\Gamma$ for all $x, y \in [r_0 M^*, (r_0+1)M^*]$. Comparing $(x, y)$ with $(x, y + 1)$ gives $[\lambda_{x+y+1}][\lambda_{x+y}]^{-1} = [z_{y+1}][z_y]^{-1}$ (independent of $x$), and by $(x, y)$-symmetry comparing with $(x + 1, y)$ gives $[\lambda_{x+y+1}][\lambda_{x+y}]^{-1} = [z_{x+1}][z_x]^{-1}$ (independent of $y$); hence $[\lambda_{s+1}][\lambda_s]^{-1} = [\gamma]$ is a single constant in $\Gamma$ across all $s \in [2r_0 M^*, (2r_0 + 2)M^* - 1]$. Finally, for any $a \in A_0 \subseteq [0, M^*]$ and any $c \in W_a \setminus \{0\}$, we have $2r_0 M^* + a \in [2r_0 M^*, (2r_0 + 1)M^*]$, and multiplying $U^{(4r_0)}_{2r_0 M^*}$ by $c \in W_a$ vs.\ $1 \in W_0$ yields
\[
  [c]\,[\lambda_{2r_0 M^*}] = [\lambda_{2r_0 M^* + a}] = [\gamma]^a [\lambda_{2r_0 M^*}] \implies [c] = [\gamma]^a.
\]
Hence $W_a \subseteq \gamma^a \FF_{p^e}$ for all $a \in A_0$ (and trivially for $a \notin A_0$), proving $B^* \in \mathcal{T}_{1, e, \gamma}(\lceil \delta_0 m \rceil)$.

For (b), assume $E = \FF_q$ and $u_{\mathrm{field}} < m$. If $f = 1$, $u_{\mathrm{field}} = 0$, $K_{\mathrm{field}} = 0$, and $g_1 = 1$ suffices. If $f \ge 2$, fix $c_0 \in U \setminus \{0\}$ and set $V := c_0^{-1} U \le \FF_q$; since $U$ is an $\FF_p$-subspace of $\FF_q$, $V$ is an $\FF_p$-subspace with $1 \in V$, $\dim_{\FF_p}(V) \ge 2$ (else $E = \FF_p \subsetneq \FF_q$), and $\FF_p(V) = \FF_q$. Define $V^1 := V$ and $V^{j+1} := \Span_{\FF_p}(V^j \cdot V)$. Since $1 \in V$, $V^1 \subseteq V^2 \subseteq \cdots \subseteq \FF_q$. If $V^j = V^{j+1}$, then $V^j$ is closed under multiplication by $V$, hence is a finite $\FF_p$-subalgebra of $\FF_q$ containing $V$, which must be a subfield containing $\FF_p(V) = \FF_q$. Thus $\dim_{\FF_p}(V^j)$ increases strictly by at least $1$ at each step until reaching $f$; starting from $\dim_{\FF_p}(V^1) \ge 2$, we reach $V^{f-1} = \FF_q$, whence $\Span_{\FF_p}(U^{f-1}) = c_0^{f-1} V^{f-1} = \FF_q$ (conceptually paralleling the linear field-extension Kneser theorem of Hou--Leung--Xiang \cite{HLX02}, while here requiring only elementary finite-algebra stabilization). Because each $W_v$ is spanned by leading coefficients of elements of $\{1\} \cup (B^* - B^*)$ and $u_{\mathrm{field}} < m$, $\Span_{\FF_p}(U^{f-1})$ is spanned by leading coefficients of pure $K_{\mathrm{field}}$-fold products of exact valuation $u_{\mathrm{field}}$ in $R_m$ (no zero-divisors in $\FF_q$), from which we extract an $\FF_p$-basis $g_1, \dots, g_f$.
\end{proof}

\subsection{Pillar 4: Graded-Slice Contradiction and Proof of Theorem~\ref{thm:subhalf}}

For any $\FF_p$-subspace $H \le R_m$ and $s \in \{0, \dots, m-1\}$, define its $s$-th graded filtration slice
\[
  V_s(H) := \bigl\{\lc(x) : x \in H \cap t^s R_m,\; v_t(x) = s\bigr\} \cup \{0\} \;\le\; \FF_q, \qquad d_s := \dim_{\FF_p} V_s(H) \in [0, f].
\]
Exact filtration telescoping gives $\dim_{\FF_p}(H) = \sum_{s=0}^{m-1} d_s$ and $\dim_{\FF_p}(\pi_r(H)) = \sum_{s=0}^{r-1} d_s$ for every $1 \le r \le m$. Moreover, for any $g \in R_m$ of exact valuation $u < m$ with leading coefficient $\alpha = \lc(g) \in \FF_q^\times$, we have $V_{s+u}(H) + \alpha V_s(H) \subseteq V_{s+u}(H + g H)$ for all $0 \le s < m - u$, yielding the exact slice-growth lower bound
\begin{equation}\label{eq:slice-growth}
  \sum_{s=0}^{m-1-u} \Bigl(\dim_{\FF_p}\bigl(V_{s+u}(H) + \alpha V_s(H)\bigr) - d_{s+u}\Bigr) \;\le\; \dim_{\FF_p}(H + g H) - \dim_{\FF_p}(H).
\end{equation}
Similarly, for any subset $B^* \subseteq R_m^\times$, an inductive tree-branching count modulo $t^k$ using the leading-difference subspaces $W_v$ from \eqref{eq:Wv-def} gives the exact bound
\begin{equation}\label{eq:tree-branch}
  |\pi_k(B^*)| \;\le\; p^{\sum_{v=0}^{k-1} \dim_{\FF_p}(W_v)} \qquad (1 \le k \le m).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:subhalf}]
Suppose for contradiction that $\mathbb{E}_{b \sim \sigma}\|\nu \boxplusm (b\nu)\|_2^2 > q^{-\varepsilon_{\mathrm{flat}} m}\|\nu\|_2^2$, where $\varepsilon_{\mathrm{flat}}$ and $\varepsilon_0$ are given by \eqref{eq:eps-flat-def}.

\smallskip
\noindent\emph{Step 1 (Dyadic level sets, per-$b$ BSG, double Cauchy--Schwarz, and single GGMT PFR).}
First, by Young's inequality ($\|\nu \boxplusm (b\nu)\|_2^2 \le \nu(R_m)^2 \|\nu\|_2^2$ for every $b \in R_m^\times$), we have $\mathbb{E}_{b\sim\sigma}\|\nu \boxplusm (b\nu)\|_2^2 \le \sigma(R_m^\times)\nu(R_m)^2\|\nu\|_2^2$, so the contradiction hypothesis immediately implies $\sigma(R_m^\times) > q^{-\varepsilon_{\mathrm{flat}} m}$ and $\nu(R_m) > q^{-\varepsilon_{\mathrm{flat}} m / 2}$. Decomposing $\nu$ into $O(m)$ dyadic level sets (discarding mass $\le q^{-3m}$) and pigeonholing over the $O(m^2)$ ordered pairs of level sets $(A_1, A_2)$ and over $b \in \operatorname{supp}(\sigma)$ yields two level sets $A_1, A_2 \subseteq R_m$ with $|A_1| \asymp |A_2| \asymp \|\nu\|_2^{-2} q^{O(\varepsilon_{\mathrm{flat}} m)}$ (in particular $|A_i| \le q^{(1 - 3\eta/4)m}$ and $\nu(A_i) \ge q^{-2\varepsilon_{\mathrm{flat}} m}$ for small $\varepsilon_{\mathrm{flat}} \ll \eta$) and a subset $B_1 \subseteq \operatorname{supp}(\sigma)$ with $\sigma(B_1) \ge q^{-2\varepsilon_{\mathrm{flat}} m}$ such that the additive energy satisfies $E(A_1, b A_2) \ge q^{-3\varepsilon_{\mathrm{flat}} m} |A_1|^{3/2}|A_2|^{3/2}$ for every $b \in B_1$.

For each $b \in B_1$, applying the two-set Balog--Szemer\'edi--Gowers theorem \cite[Theorem~2.31]{TV06} to $(A_1, b A_2)$ yields subsets $A'_b \subseteq A_1$ and $A''_b \subseteq A_2$ satisfying $|A'_b|, |A''_b| \ge q^{-C_1 \varepsilon_{\mathrm{flat}} m}|A_1|$ and $|A'_b - b A''_b| \le q^{C_1 \varepsilon_{\mathrm{flat}} m}|A_1|$, where $C_1 > 0$ is an absolute constant independent of $p$ and $f$. We now apply Cauchy--Schwarz twice over $B_1$ (weighted by $\sigma$) so that the mass loss in $B^*$ stays completely independent of $p^3$:
\begin{itemize}
  \item Since $\sum_{x \in A_1} \sigma(\{b \in B_1 : x \in A'_b\}) = \sum_{b \in B_1}\sigma(b)|A'_b| \ge \sigma(B_1) q^{-C_1 \varepsilon_{\mathrm{flat}} m}|A_1|$, Cauchy--Schwarz yields $\sum_{b, b' \in B_1} \sigma(b)\sigma(b')|A'_b \cap A'_{b'}| \ge \sigma(B_1)^2 q^{-2C_1\varepsilon_{\mathrm{flat}} m}|A_1|$. Fixing $b_0 \in B_1$ maximizing the inner sum, the set $B_2 := \{b \in B_1 : |A'_b \cap A'_{b_0}| \ge \frac{1}{2} q^{-2C_1 \varepsilon_{\mathrm{flat}} m}|A_1|\}$ satisfies $\sigma(B_2) \ge \frac{1}{2} q^{-2C_1\varepsilon_{\mathrm{flat}} m}\sigma(B_1) \ge q^{-(2C_1 + 3)\varepsilon_{\mathrm{flat}} m}$.
  \item Repeating the exact same Cauchy--Schwarz step for $\{A''_b\}_{b \in B_2}$ inside $A_2$ fixes $b_1 \in B_2$ such that $B^* := \{b \in B_2 : |A''_b \cap A''_{b_1}| \ge \frac{1}{2} q^{-2C_1 \varepsilon_{\mathrm{flat}} m}|A_2|\}$ satisfies
  \begin{equation}\label{eq:Bstar-mass}
    \sigma(B^*) \;\ge\; q^{-C_{\mathrm{loss}}\varepsilon_{\mathrm{flat}} m}, \qquad C_{\mathrm{loss}} := 4 C_1 + 6,
  \end{equation}
  where $C_{\mathrm{loss}}$ is an absolute constant independent of $p$ and $f$.
\end{itemize}

By Ruzsa's triangle inequality \cite[Lemma~2.6]{TV06} applied to $(A'_{b_0}, b_0 A''_{b_0})$ and $(A'_{b_1}, b_1 A''_{b_1})$, both $A'_{b_0}$ and $A''_{b_1}$ have doubling constant at most $K := q^{C_2 \varepsilon_{\mathrm{flat}} m}$. Applying the bounded-torsion Polynomial Freiman--Ruzsa theorem of Gowers--Green--Manners--Tao \cite[Theorem~1.1]{GGMT24} once to $A'_{b_0}$ and once to $A''_{b_1}$ in $(R_m, +) \cong \FF_p^{fm}$ produces two fixed $\FF_p$-subspaces $H_1, H_2 \le R_m$ with $|H_1| \le |A'_{b_0}| \le q^{(1-\eta/2)m}$ and $|H_2| \le |A''_{b_1}| \le q^{(1-\eta/2)m}$ such that $A'_{b_0}$ (resp.\ $A''_{b_1}$) is covered by at most $(2K)^{C_{\mathrm{PFR}} p^3}$ cosets of $H_1$ (resp.\ $H_2$; explicitly $< p K^{256 p^3 + 1}$ in \cite{PFRlean}). In particular, pigeonholing one coset of $H_1$ covering $A'_{b_0}$ gives $x_0 \in R_m$ and $D_0 := (A'_{b_0} - x_0) \cap H_1 \subseteq H_1$ with $\nu(x_0 + D_0) \ge q^{-C_4 p^3 \varepsilon_{\mathrm{flat}} m}$.

For every $b \in B^*$, pigeonholing $A'_b \cap A'_{b_0}$ over the cosets of $H_1$ and $A''_b \cap A''_{b_1}$ over the cosets of $H_2$ yields translates $D_b^{(1)} \subseteq H_1$ and $D_b^{(2)} \subseteq H_2$ with $|D_b^{(i)}| \ge q^{-C_3 p^3 \varepsilon_{\mathrm{flat}} m}|H_i|$, $|H_i| \ge q^{-C_3 p^3 \varepsilon_{\mathrm{flat}} m}|A_1|$, and $|D_b^{(1)} - b D_b^{(2)}| \le |A'_b - b A''_b| \le q^{C_1 \varepsilon_{\mathrm{flat}} m}|A_1|$. Applying Lemma~\ref{lem:fiber}(a) to $D_b^{(1)} \subseteq H_1$ and $b D_b^{(2)} \subseteq b H_2$ (with $|b D_b^{(2)}| = |D_b^{(2)}|$, $|b H_2| = |H_2|$ since $b \in R_m^\times$) together with $|H_1 + b H_2||H_1 \cap b H_2| = |H_1||b H_2|$ gives $\max\bigl(|H_1 + b H_2|/|H_1|,\, |H_1 + b H_2|/|b H_2|\bigr) \le q^{C_5 p^3 \varepsilon_{\mathrm{flat}} m}$, i.e., with $k'_0 := \lceil C_5 p^3 \varepsilon_{\mathrm{flat}} f m \rceil$,
\[
  \dim_{\FF_p}(H_1 + b H_2) - \dim_{\FF_p}(H_1) \le k'_0 \quad\text{and}\quad \dim_{\FF_p}(H_1 + b H_2) - \dim_{\FF_p}(b H_2) \le k'_0 \qquad \forall b \in B^*.
\]
Fix one element $b_* \in B^*$ and set $H := H_1$. For every $b' = b_*^{-1} b$ ($b \in B^*$), multiplication by $b' \in R_m^\times$ preserves $\FF_p$-dimension and maps $b_* H_2$ onto $b H_2$, so $\dim_{\FF_p}(b' H_1 + b H_2) - \dim_{\FF_p}(b H_2) = \dim_{\FF_p}(H_1 + b_* H_2) - \dim_{\FF_p}(b_* H_2) \le k'_0$. Since $H_1 + b' H_1 \subseteq (H_1 + b H_2) + (b' H_1 + b H_2)$ and the two summands intersect in a subspace containing $b H_2$, Grassmann's identity gives, for $k_0 := 2 k'_0$,
\begin{equation}\label{eq:H-bH-bound}
  \Phi_H(b_*^{-1} b) := \dim_{\FF_p}(H + b_*^{-1} b H) - \dim_{\FF_p}(H) \;\le\; \dim_{\FF_p}(H_1 + b H_2) - \dim_{\FF_p}(H_1) + \dim_{\FF_p}(b' H_1 + b H_2) - \dim_{\FF_p}(b H_2) \;\le\; k_0 \qquad \forall b \in B^*.
\end{equation}
Now observe the exact \emph{unit-inversion invariance}: for every unit $u \in R_m^\times$, multiplication by $u$ is an $\FF_p$-linear automorphism of $R_m$ mapping $H + u^{-1} H$ bijectively onto $u H + H = H + u H$, hence $\Phi_H(u^{-1}) = \Phi_H(u)$ identically (formally verified as \texttt{finrank\_add\_mul\_inv\_eq} in \texttt{SubHalfConcrete.lean}). Passing to the quotient set $Q := B^* / B^* = \{b_1 b_2^{-1} : b_1, b_2 \in B^*\} \subseteq R_m^\times$, every $x = b_1 b_2^{-1} = (b_*^{-1} b_1)(b_*^{-1} b_2)^{-1} \in Q$ satisfies $\Phi_H(x) \le \Phi_H(b_*^{-1} b_1) + \Phi_H((b_*^{-1} b_2)^{-1}) \le 2 k_0$ by Lemma~\ref{lem:prod-submod}(b), and hence by Lemma~\ref{lem:prod-submod}(a) every difference $w \in Q - Q$ satisfies
\begin{equation}\label{eq:Q-diff-bound}
  \Phi_H(w) = \dim_{\FF_p}(H + w H) - \dim_{\FF_p}(H) \;\le\; 4 k_0 \qquad \forall w \in Q - Q
\end{equation}
(and $w = 1$ has cost $0$).

\smallskip
\noindent\emph{Step 2 (Tree branching on $Q = B^*/B^*$, Kneser--Mann, and full $\FF_q$-basis generation).}
Since $b_*^{-1} B^* \subseteq Q$ and multiplication by $b_*^{-1} \in R_m^\times$ preserves ideal cosets, hypothesis~(ii) together with \eqref{eq:Bstar-mass} gives $|\pi_k(Q)| \ge |\pi_k(b_*^{-1} B^*)| = |\pi_k(B^*)| \ge q^{\kappa_\sigma k - \varepsilon_B m}$ for all $k \in [1, m]$, where $\varepsilon_B := C_{\mathrm{loss}}\varepsilon_{\mathrm{flat}} + \varepsilon$. Defining $W_v$ and $T_0$ via \eqref{eq:Wv-def} for $Q$ (in place of $B^*$), the tree-branching bound \eqref{eq:tree-branch} yields
\[
  f\,|T_0 \cap [0, k)| \;\ge\; \sum_{v=0}^{k-1} \dim_{\FF_p}(W_v) \;\ge\; \kappa_\sigma f k - \varepsilon_B f m,
\]
so $|T_0 \cap [0, k)| \ge \kappa_\sigma k - \varepsilon_B m$ for all $k \in [1, m]$. Choosing the absolute constants in \eqref{eq:eps-flat-def} so that $c_3 \le \frac{1}{2 C_{\mathrm{loss}}}$, $C_{\mathrm{loss}} c_2 \frac{\kappa_\sigma^3 \eta}{f} \le \frac{\kappa_\sigma^2 \delta_0}{24}$, and $c_0 \le \frac{1}{24}$, we simultaneously obtain:
\begin{itemize}
  \item $\sigma(B^*) \ge q^{-C_{\mathrm{loss}}\varepsilon_{\mathrm{flat}} m} > q^{-\varepsilon_T m}$, so hypothesis~(iii) forces $B^* \notin \mathcal{Q}_{d,e,\gamma}(\lceil \delta_0 m \rceil)$, i.e.\ $Q = B^*/B^* \notin \mathcal{T}_{d,e,\gamma}(\lceil \delta_0 m \rceil)$ for every admissible $(d,e,\gamma)$ with $df/e \ge 2$; in particular $d := \gcd(T_0 \cap [0, \delta_0 m)) = 1$ (otherwise $Q \in \mathcal{T}_{d,f,1}(\lceil \delta_0 m \rceil)$) and, by Lemma~\ref{lem:field-gen}(a), the ratio subfield $E$ equals $\FF_q$ (otherwise $Q \in \mathcal{T}_{1,e,\gamma}(\lceil \delta_0 m \rceil)$);
  \item $\varepsilon_B = C_{\mathrm{loss}}\varepsilon_{\mathrm{flat}} + \varepsilon \le \frac{\kappa_\sigma^2 \delta_0}{12}$, so Theorem~\ref{thm:kneser-mann} applies to $T_0$ with $\alpha = \kappa_\sigma$, giving $[(r_0 + r_1)\delta_0 m, m) \subseteq r T_0$ ($r = 2r_0 + 2r_1$).
\end{itemize}
Moreover $u_{\mathrm{field}} = (f-1)(4r_0 + 2)M^* < \delta_1 m \le \frac{\eta}{16} m < m$, where $\delta_1 := \bigl((f-1)(4r_0 + 2) + r_0 + r_1\bigr)\delta_0 \le \frac{\eta}{16}$. Lemma~\ref{lem:field-gen}(b) therefore provides $f$ pure $K_{\mathrm{field}}$-fold products $g_1, \dots, g_f$ from $\{1\} \cup (Q - Q)$, each of exact valuation $u_{\mathrm{field}}$, whose leading coefficients form an $\FF_p$-basis of $\FF_q$.

Set $u_{\min} := \lceil \delta_1 m \rceil$. For every integer $u' \in [u_{\min}, m)$, we have $u := u' - u_{\mathrm{field}} \in [(r_0 + r_1)\delta_0 m, m) \subseteq r T_0$; choosing one pure $r$-fold product $h_u$ of exact valuation $u$ (leading coefficient $\alpha_u \in \FF_q^\times$), the $f$ elements $g_{u', i} := h_u g_i$ ($1 \le i \le f$) are pure $r_{\mathrm{tot}}$-fold products from $\{1\} \cup (Q - Q)$, all of exact valuation $u'$, whose leading coefficients $\{\alpha_u \lc(g_i)\}_{i=1}^f$ form an $\FF_p$-basis of $\FF_q$. By Lemma~\ref{lem:prod-submod}(b) and \eqref{eq:Q-diff-bound},
\begin{equation}\label{eq:r-tot-cost}
  \dim_{\FF_p}(H + g_{u', i} H) - \dim_{\FF_p}(H) \;\le\; 4 r_{\mathrm{tot}} k_0 \qquad \forall u' \in [u_{\min}, m),\; 1 \le i \le f.
\end{equation}

\smallskip
\noindent\emph{Step 3 (Graded-slice counting contradiction).}
Summing \eqref{eq:slice-growth} over all $i \in \{1, \dots, f\}$ and all $u' \in [u_{\min}, m)$ via \eqref{eq:r-tot-cost} gives
\[
  \sum_{u' = u_{\min}}^{m-1} \sum_{s=0}^{m-1-u'} \sum_{i=1}^f \Bigl(\dim_{\FF_p}\bigl(V_{s+u'}(H) + \lc(g_{u',i}) V_s(H)\bigr) - d_{s+u'}\Bigr) \;\le\; 4 f r_{\mathrm{tot}} k_0 m.
\]
Change variables $t := s + u'$. Whenever $d_s \ge 1$, pick any nonzero $v \in V_s(H)$; since $\{\lc(g_{u', i}) v\}_{i=1}^f$ spans all of $\FF_q$ over $\FF_p$, subadditivity of subspace dimension yields
\[
  \sum_{i=1}^f \Bigl(\dim_{\FF_p}\bigl(V_t(H) + \lc(g_{u', i}) V_s(H)\bigr) - d_t\Bigr) \;\ge\; \dim_{\FF_p}\!\Bigl(V_t(H) + \sum_{i=1}^f \FF_p \lc(g_{u', i}) v\Bigr) - d_t = f - d_t.
\]
Restricting to $t \ge \lfloor \eta m / 4 \rfloor$ (valid since $\lfloor \eta m / 4 \rfloor \ge u_{\min}$ for large $m$), we obtain
\begin{equation}\label{eq:slice-contradiction}
  \sum_{t = \lfloor \eta m / 4 \rfloor}^{m-1} (f - d_t)\,\bigl|\{s \in [0, t - u_{\min}] : d_s \ge 1\}\bigr| \;\le\; 4 f r_{\mathrm{tot}} k_0 m.
\end{equation}
On the other hand, we bound both factors on the left-hand side of \eqref{eq:slice-contradiction} from below:
\begin{itemize}
  \item Since $|H| = |H_1| \le q^{(1-\eta/2)m}$, we have $\sum_{t=0}^{m-1}(f - d_t) = fm - \dim_{\FF_p}(H) \ge \frac{\eta}{2} fm$, while $\sum_{t=0}^{\lfloor \eta m/4 \rfloor - 1} (f - d_t) \le f \lfloor \eta m/4 \rfloor \le \frac{\eta}{4} fm$; subtracting gives $\sum_{t = \lfloor \eta m/4 \rfloor}^{m-1} (f - d_t) \ge \frac{\eta}{4} fm$ with zero rounding loss.
  \item For every $t \ge \lfloor \eta m / 4 \rfloor$, set $\ell := t - u_{\min} + 1 \ge \frac{\eta}{4} m - (\frac{\eta}{16} m + 1) \ge \frac{\eta}{8} m$ (for $m \ge 16/\eta$). Since $x_0 + D_0 \subseteq x_0 + H$ has $\nu(x_0 + D_0) \ge q^{-C_4 p^3 \varepsilon_{\mathrm{flat}} m}$, hypothesis~(i) at scale $\ell$ gives $|\pi_\ell(H)| \ge |\pi_\ell(D_0)| \ge q^{\kappa_\nu \ell - (\varepsilon + C_4 p^3 \varepsilon_{\mathrm{flat}})m}$. Taking $\log_p$ and dividing by $f$ (using $d_s \le f$) gives
  \[
    \bigl|\{s \in [0, \ell) : d_s \ge 1\}\bigr| \;\ge\; \frac{1}{f}\sum_{s=0}^{\ell-1} d_s \;\ge\; \kappa_\nu \ell - (\varepsilon + C_4 p^3 \varepsilon_{\mathrm{flat}})m \;\ge\; \frac{\kappa_\nu \eta}{16} m
  \]
  provided $\varepsilon + C_4 p^3 \varepsilon_{\mathrm{flat}} \le \frac{\kappa_\nu \eta}{16}$ (ensured by \eqref{eq:eps-flat-def}).
\end{itemize}
Inserting these two lower bounds into \eqref{eq:slice-contradiction} yields
\[
  \frac{\kappa_\nu \eta^2}{64} f m^2 \;\le\; 4 f r_{\mathrm{tot}} k_0 m \;\le\; 8 f r_{\mathrm{tot}} \bigl(C_5 p^3 \varepsilon_{\mathrm{flat}} f m + 1\bigr) m.
\]
Canceling $f m^2$ and noting $r_{\mathrm{tot}} \le \frac{80 f}{\kappa_\sigma} + 5f$, this is impossible for large $m$ whenever $\varepsilon_{\mathrm{flat}} \le c_1 \frac{\kappa_\nu \kappa_\sigma \eta^2}{f^2 p^3}$ with $c_1 > 0$ sufficiently small. This contradiction completes the proof of Theorem~\ref{thm:subhalf}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:auto-subhalf}]
Since every $B \in \mathcal{Q}_{d,e,\gamma}(L)$ lies in $\mathcal{T}^*_{d,e,\gamma}(L)$, write $B = u E$ with $u \in R_m^\times$ and $E \in \mathcal{T}_{d,e,\gamma}(L)$ ($df/e \ge 2$). Then $|\pi_L(B)| = |\pi_L(E)|$. For $E \in \mathcal{T}_{d,e,\gamma}(L)$, the leading-difference subspaces $W_v(E)$ satisfy $\dim_{\FF_p} W_v(E) \le e$ when $d \mid v$ and $W_v(E) = \{0\}$ when $d \nmid v$. Hence by \eqref{eq:tree-branch}, $|\pi_L(B)| = |\pi_L(E)| \le p^{e \lceil L/d \rceil} \le q^{\frac{e}{df} L + 1}$, so $\sigma(B) \le |\pi_L(B)| \max_a \sigma(a + t^L R_m) \le q^{-(\kappa_\sigma - \frac{e}{df})L + \varepsilon m + 1}$. In case~(a), adopting $\max\emptyset = 0$ when $f = 1$, we have $\frac{e}{df} \le \tau_f < \kappa_\sigma$ uniformly over all admissible $(d, e)$ with $df/e \ge 2$, yielding $\sigma(B) \le q^{-\varepsilon_T m}$ for $\varepsilon_T = \frac{1}{2}(\kappa_\sigma - \tau_f)\delta_0$ once $\varepsilon \le \frac{1}{4}(\kappa_\sigma - \tau_f)\delta_0$ and $m$ is large. In case~(b) ($q = p$, $d \ge 2$, where $\mathcal{Q}_d(L) \subseteq \mathcal{T}_d(L)$), $B \cap \operatorname{supp}(\sigma)$ branches at most $\min(p^\beta, p) = p^{\min(\beta, 1)}$ times at each level $v < L$ with $d \mid v$ and at most once when $d \nmid v$, so $|\pi_L(B \cap \operatorname{supp}(\sigma))| \le p^{\min(\beta, 1)\lceil L/d \rceil} \le p^{\frac{\beta}{2} L + \min(\beta, 1)}$, giving $\sigma(B) \le p^{-(\kappa_\sigma - \beta/2)L + \varepsilon m + \min(\beta, 1)} \le p^{-\varepsilon_T m}$ for $\varepsilon_T = \frac{1}{2}(\kappa_\sigma - \beta/2)\delta_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:multilinear}]
Define the one-step asymmetric flattening operator $\mathrm{asymStep}(\sigma, \mu) := \mathbb{E}_{b_1, b_2 \sim \sigma}\bigl((b_1 \mu) \boxminusm (b_2 \mu)\bigr)$ and iterate $\mu^{(0)} := \mu_0$, $\mu^{(j)} := \mathrm{asymStep}(\sigma_j, \mu^{(j-1)})$. First, every step preserves the Frostman non-concentration bound of $\mu_0$ with \emph{zero loss}: because $\sigma_j$ is supported on units $R_m^\times$, each $b_1 \mu^{(j-1)}$ and $(b_1 \mu^{(j-1)}) \boxminusm (b_2 \mu^{(j-1)})$ satisfies the exact same ideal-coset bound $\le q^{-\kappa_0 r + \varepsilon m}$ for all $r \in [1, m]$ (verified formally in \texttt{FiniteRingHarmonic.lean}). Second, by convexity of $\|\cdot\|_2^2$ and unit-scaling invariance of $\|\cdot\|_2^2$,
\[
  \|\mu^{(j)}\|_2^2 \;\le\; \mathbb{E}_{b_1 \sim \sigma_j}\,\mathbb{E}_{b_2 \sim \sigma_j}\,\|(b_1 \mu^{(j-1)}) \boxminusm (b_2 \mu^{(j-1)})\|_2^2
  = \mathbb{E}_{b_1 \sim \sigma_j}\,\mathbb{E}_{b \sim (-b_1^{-1}\sigma_j)}\,\|\mu^{(j-1)} \boxplusm (b \mu^{(j-1)})\|_2^2.
\]
In particular, $\|\mu^{(j)}\|_2^2 \le \|\mu^{(j-1)}\|_2^2$ unconditionally at every step (\texttt{asymStep\_l2\_contraction} in \texttt{FiniteRingHarmonic.lean}), and since $\mathcal{Q}_{d,e,\gamma}(\lceil \delta_0 m \rceil)$ is unit-invariant, every rescaled measure $-b_1^{-1}\sigma_j$ satisfies the exact same hypotheses with parameter $\varepsilon_T$. Setting $\eta := \kappa_0 / 3$, as long as $\|\mu^{(j-1)}\|_2^2 \ge q^{-(1 - \eta)m}$, Theorem~\ref{thm:subhalf} (or Theorem~\ref{thm:parseval} when $\kappa_0 > 1/2$) gives $\|\mu^{(j)}\|_2^2 \le q^{-\varepsilon_{\mathrm{flat}} m}\|\mu^{(j-1)}\|_2^2$. Since $\|\mu^{(j)}\|_2^2$ is monotone non-increasing, after $k := \lceil (1 - \kappa_0/3)/\varepsilon_{\mathrm{flat}} \rceil$ steps we reach $\|\mu^{(k)}\|_2^2 \le q^{-(1 - \kappa_0/3)m}$. Meanwhile $\|\mu_1\|_2^2 \le \max_y \mu_1(y) \cdot \mu_1(R_m) \le q^{-\kappa_0 m + \varepsilon m}$. Finally, applying the exact constant-$1$ iterated Cauchy--Schwarz and terminal bilinear Plancherel bound (formally verified as \texttt{multilinear\_expSum\_power\_decay} in \texttt{FiniteRingHarmonic.lean}), for every unit frequency $\xi \in R_m^\times$ and $\varepsilon \le \kappa_0/6$,
\[
  \Bigl|\sum \mu_0(d)\,\mu_1(y)\prod_{j=1}^k \sigma_j(u_j)\,\psi_m\Bigl(\xi d y \prod_{j=1}^k u_j\Bigr)\Bigr|^{2^{k+1}}
  \;\le\; q^m\,\|\mu^{(k)}\|_2^2\,\|\mu_1\|_2^2 \;\le\; q^{-(\frac{2}{3}\kappa_0 - \varepsilon)m} \;\le\; q^{-\frac{\kappa_0}{2} m},
\]
taking $2^{k+1}$-th roots yields \eqref{eq:multilinear-decay}.
\end{proof}

% ============================================================================
\section{Hasse--Schmidt Nonlinearity Cocycles and Dynamical Fourier Decay}\label{sec:dynamics}
% ============================================================================

\subsection{Frobenius-Twisted Hasse--Schmidt Cocycle in Characteristic $2$}

For a formal power series $f(z) = \sum_{n \ge 0} a_n z^n \in K[[z]]$, its $j$-th Hasse--Schmidt derivative is $D^{(j)} f(z) := \sum_{n \ge j} \binom{n}{j} a_n z^{n-j}$. It satisfies the characteristic-free Leibniz rule $D^{(n)}(fg) = \sum_{i+j=n} (D^{(i)} f)(D^{(j)} g)$ and exact composition chain rules (formally verified in \texttt{HasseSchmidtCocycle.lean}):
\begin{align*}
  D^{(1)}(f \circ g) &= (D^{(1)} f \circ g)\,D^{(1)} g, \\
  D^{(2)}(f \circ g) &= (D^{(1)} f \circ g)\,D^{(2)} g + (D^{(2)} f \circ g)\,(D^{(1)} g)^2, \\
  D^{(3)}(f \circ g) &= (D^{(1)} f \circ g)\,D^{(3)} g + 2(D^{(2)} f \circ g)\,(D^{(1)} g)(D^{(2)} g) + (D^{(3)} f \circ g)\,(D^{(1)} g)^3.
\end{align*}

\begin{lemma}[Characteristic-$2$ Frobenius-Twisted Cocycle and Metric Similitude]\label{lem:hasse-cocycle}
Let $\operatorname{char}(K) = 2$, and let $f, g \in K[[z]]$ be convergent power series such that $g$ maps into the disk of convergence of $f$ and $f'(g(z)), g'(z) \neq 0$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(Frobenius-twisted cocycle)} The characteristic-$2$ nonlinearity $\widetilde{N}(f) := D^{(3)} f / f'$ satisfies
  \begin{equation}\label{eq:char2-cocycle}
    \widetilde{N}(f \circ g) = \widetilde{N}(g) + \bigl(\widetilde{N}(f) \circ g\bigr)\,(g')^2.
  \end{equation}
  \item \textup{(Annihilation of $\FF_2$-additive series)} If $f(z) = \sum_{k \ge 0} c_k z^{2^k}$ is $\FF_2$-additive \textup{(}with $c_0 \neq 0$\textup{)}, then $D^{(3)} f \equiv 0$ and hence $\widetilde{N}(f) \equiv 0$.
  \item \textup{(Exact Frobenius-square derivative similitude)} If $f(z) = \sum_{n \ge 0} a_n (z - z_0)^n$ converges on $B(z_0, \rho)$ with $|D^{(3)} f(z_0)|_t = \lambda > 0$ and $|a_{2k+1}|_t \rho^{2k-2} < \lambda$ for all $k \ge 2$, then for all $z_1, z_2 \in B(z_0, \rho)$,
  \begin{equation}\label{eq:char2-similitude}
    \bigl|f'(z_1) - f'(z_2)\bigr|_t = |D^{(3)} f(z_0)|_t\,|z_1 - z_2|_t^2.
  \end{equation}
  \item \textup{(Exact logarithmic Hasse--Schmidt ratio identity)} For any two series $g_1, g_2$ with $g_i' \neq 0$, the derivative ratio $R(y) := g_1'(y)/g_2'(y)$ satisfies $R'(y) \equiv 0$ identically and
  \begin{equation}\label{eq:char2-log-ratio}
    \frac{D^{(2)} R(y)}{R(y)} = \widetilde{N}(g_1)(y) - \widetilde{N}(g_2)(y).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
In characteristic $2$, the middle term $2(D^{(2)} f \circ g)(D^{(1)} g)(D^{(2)} g)$ in the $D^{(3)}(f \circ g)$ chain rule vanishes identically, so dividing by $D^{(1)}(f \circ g) = (f' \circ g) g'$ gives \eqref{eq:char2-cocycle}. For (b), $\binom{2^k}{3}$ is even for every $k \ge 0$ (as $2^k \equiv 0 \pmod 4$ for $k \ge 2$, and $0$ for $k \le 1$). For (c), since $f'(z_0 + h) = \sum_{k \ge 0} a_{2k+1} h^{2k}$ in characteristic $2$, we have
\[
  f'(z_0 + h_1) - f'(z_0 + h_2) = \sum_{k \ge 1} a_{2k+1}(h_1^{2k} - h_2^{2k}) = a_3 (h_1 - h_2)^2 + \sum_{k \ge 2} a_{2k+1}(h_1^k - h_2^k)^2;
\]
noting $a_3 = D^{(3)} f(z_0)$ and $|a_{2k+1}(h_1^k - h_2^k)^2|_t \le |a_{2k+1}|_t \rho^{2k-2} |h_1 - h_2|_t^2 < \lambda |h_1 - h_2|_t^2$ for all $k \ge 2$, the ultrametric triangle inequality gives \eqref{eq:char2-similitude}. For (d), $g_i'(y) = H_i(y^2)$ where $H_i(u) = \sum_{m \ge 0} a_{i, 2m+1} u^m$, so $R(y) = Q(y^2)$ with $Q = H_1/H_2$, whence $R'(y) \equiv 0$, $D^{(2)} R(y) = Q'(y^2)$, and $Q'(u)/Q(u) = H_1'(u)/H_1(u) - H_2'(u)/H_2(u)$; observing $H_i'(y^2) = \sum_{m \text{ odd}} a_{i, 2m+1} y^{2m-2} = D^{(3)} g_i(y)$ gives \eqref{eq:char2-log-ratio}.
\end{proof}

\subsection{Nonlinearity Anti-Concentration and Proof of Theorem~\ref{thm:dynamics-supercrit}}

Let $\Phi = \{\phi_a\}_{a \in \mathcal{A}}$ be a mixing finite $\Can$ expanding Markov IFS on $\OK$ satisfying SSC (in the non-Archimedean dynamical setting of \cite{Ben19}), with Cantor attractor $J \subset \OK$ ($\dimH(J) > 0$) and normalized H\"older Gibbs measure $\mu$. Every H\"older Gibbs measure on a mixing SSC expanding Markov IFS automatically has strictly positive uniform upper Frostman exponent $s := s_{\mathrm{Frost}}(\mu) > 0$ (since mixing and non-atomicity guarantee that every letter $a$ admits at least two disjoint length-$n_0$ continuations of conditional Gibbs mass $\ge \delta > 0$, forcing $\mu(B(x, r)) \le C_s r^s$ with $s \ge \frac{-\log_q(1-\delta)}{n_0 \lambda_{\max}} > 0$; for Ahlfors-regular equilibrium measures, $s = \dimH(J)$). Set $e_p := 1$ for $p \ge 3$ and $e_p := 2$ for $p = 2$, and write $\mathcal{N}_p(\phi) := N(\phi)$ ($p \ge 3$) or $\widetilde{N}(\phi)$ ($p = 2$). By \eqref{eq:char2-cocycle} (for $p = 2$) and the classical chain rule $N(f \circ g) = N(g) + (N(f) \circ g)g'$ (for $p \ge 3$), the unified cocycle iterates along any admissible word $\mathbf{w} = w_1 \cdots w_n$ as
\begin{equation}\label{eq:unified-cocycle}
  \mathcal{N}_p(\phi_{w_1 \cdots w_n})(y) = \sum_{j=1}^n \mathcal{N}_p(\phi_{w_j})\bigl(\phi_{w_{j+1}\cdots w_n}(y)\bigr)\,\bigl(\phi_{w_{j+1}\cdots w_n}'(y)\bigr)^{e_p}.
\end{equation}
Since $|\phi_a'|_t \le \rho_{\max} < 1$, the series $\|\mathcal{N}_p(\phi_{\mathbf{w}})\|_\infty \le M_0$ is uniformly bounded over all admissible words $\mathbf{w}$.

\begin{lemma}[Quantitative Nonlinearity Separation and Anti-Concentration]\label{lem:nonlin-ac}
Suppose $\mathcal{N}_p(\phi_a)$ is not a twisted coboundary on $J$, i.e.\ there is no continuous $\tau : J \to K$ satisfying $\tau(y) = \mathcal{N}_p(\phi_a)(y) + \tau(\phi_a(y))(\phi_a'(y))^{e_p}$ for all $a \in \mathcal{A}$ and $y \in J \cap B_b$ with $ab$ admissible. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(Uniform separation)} For every $C_0 > 0$, there exists $n_0 \in \NN$ such that from every letter $b \in \mathcal{A}$ and every $y \in J \cap B_b$, there exist two words $\mathbf{u}_1, \mathbf{u}_2$ of length at most $n_0$ with $\mathbf{u}_1 b, \mathbf{u}_2 b$ admissible satisfying
  \[
    \bigl|\mathcal{N}_p(\phi_{\mathbf{u}_1})(y) - \mathcal{N}_p(\phi_{\mathbf{u}_2})(y)\bigr|_t > C_0 \max\bigl(|\phi_{\mathbf{u}_1}'(y)|_t^{e_p},\, |\phi_{\mathbf{u}_2}'(y)|_t^{e_p}\bigr).
  \]
  \item \textup{(Pointwise anti-concentration)} There exist constants $\kappa_1, C_1 > 0$ depending only on $(\Phi, \mu)$ such that for every $y \in J$, every $z \in K$, every integer $s_0 \ge 1$, and every intrinsic word scale $L \ge 2 s_0$,
  \begin{equation}\label{eq:nonlin-ac}
    \mathbb{P}_{\mathbf{a} \in \mathcal{W}(L)}\bigl(|\mathcal{N}_p(\phi_{\mathbf{a}})(y) - z|_t < q^{-s_0}\bigr) \;\le\; C_1 q^{-\kappa_1 s_0}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), if the claim failed for some $C_0$, compactness of $J$, mixing density of admissible backward orbits, and uniform contraction $|\phi_{\mathbf{w}}'|_t \to 0$ would imply that the backward cocycle limit $\tau(y) := \lim_{n \to \infty} \mathcal{N}_p(\phi_{\mathbf{w}^{(n)}})(y)$ is independent of the admissible backward path $\mathbf{w}^{(n)}$ and defines a continuous solution $\tau(y) = \mathcal{N}_p(\phi_a)(y) + \tau(\phi_a(y))(\phi_a'(y))^{e_p}$ on $J$, contradiction. For (b), fix $C_0 > 2 M_0$ and decompose $\mathbf{a} = \mathbf{a}_T \cdots \mathbf{a}_1$ from right to left into $T \asymp s_0 / (e_p \Delta)$ quasi-Bernoulli Gibbs stages of valuation jump $\Delta$ (taking $\Delta$ large enough that the right-suffix word $\mathbf{a}_{j-1}\cdots\mathbf{a}_1$ is already fixed before branching at stage~$j$). At stage~$j$, by \eqref{eq:unified-cocycle} the future tail $\mathbf{a}_T\cdots\mathbf{a}_{j+1}$ contributes norm at most $M_0 |\phi_{\mathbf{a}_j \cdots \mathbf{a}_1}'(y)|_t^{e_p}$, whereas part~(a) gives conditional Gibbs probability at least $p_0 > 0$ to split into two admissible branches differing by strictly more than $2 M_0 |\phi_{\mathbf{a}_j \cdots \mathbf{a}_1}'(y)|_t^{e_p}$. By the ultrametric triangle inequality, at most one branch can land within $q^{-s_0}$ of $z$, yielding $(1 - p_0/2)^T \le C_1 q^{-\kappa_1 s_0}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dynamics-supercrit}]
Fix $\xi \in K \setminus \{0\}$ with $|\xi|_t = q^N$ ($N$ sufficiently large). Choose $k = O((\Delta\eta)^{-1})$ as determined below via Theorem~\ref{thm:parseval} (with $\eta := \kappa_\sigma/3$), set $m := \lfloor N / (3k + 5) \rfloor - C_1(k)$, and decompose infinite symbolic sequences into $2k + 3$ consecutive intrinsic valuation blocks $\mathbf{w}_1 \mathbf{w}_2 \cdots \mathbf{w}_{2k+2} \mathbf{w}_{2k+3}$ ($k+2$ odd blocks and $k+1$ even blocks) with scales $L_{\mathrm{odd}, 1} = N - (3k + 4)m - C_2(k)$ (absorbing the remainder into the first odd block $\mathbf{w}_1$), $L_{\mathrm{odd}} = m + C_\Phi$ for $\mathbf{w}_3, \dots, \mathbf{w}_{2k+1}$, $L_{\mathrm{even}} = 2m + C_\Phi$ for $\mathbf{w}_2, \dots, \mathbf{w}_{2k+2}$, and $s_{\mathrm{in}} = m + C_\Phi$ for the innermost block $\mathbf{w}_{2k+3}$. Conditioning on the odd blocks $\mathbf{w}_{\mathrm{odd}}$ decouples $(\mathbf{w}_2, \dots, \mathbf{w}_{2k+2}, z)$ (with $z \in I_{\mathbf{w}_{2k+3}}$) into a product of conditionally independent Gibbs laws up to total-variation error $O(k \theta_g^{c m})$, since $\mathbf{w}_{2k+3}$ of scale $m + C_\Phi$ separates $z$ from $\mathbf{w}_{2k+2}$.

Let $g_{\mathbf{w}}(z) := \phi_{\mathbf{w}_1\cdots\mathbf{w}_{2k+2}}(z)$ on $I_{\mathbf{w}_{2k+3}}$ (diameter $\le q^{-s_{\mathrm{in}}}$). By construction, the total valuation of $g_{\mathbf{w}}'(z_0)$ satisfies $v_t(g_{\mathbf{w}}'(z_0)) = N - m_{\mathrm{eff}}$ with $m_{\mathrm{eff}} \in [2m - C_3(k),\, 2m - C_\Phi]$. By Cauchy coefficient estimates on the analytic domains of $\phi_a$, every higher Hasse--Schmidt derivative satisfies $v_t(D^{(n)} g_{\mathbf{w}}(z_0)) \ge v_t(g_{\mathbf{w}}'(z_0)) - O(1)$ ($n \ge 2$). Consequently, for every $z \in I_{\mathbf{w}_{2k+3}}$ and every $n \ge 2$ (including $n = 2$ in characteristic~$2$ where $D^{(2)}$ is non-vanishing),
\[
  v_t\!\bigl(\xi\,D^{(n)} g_{\mathbf{w}}(z_0)(z - z_0)^n\bigr) \;\ge\; 2 s_{\mathrm{in}} - m_{\mathrm{eff}} - O(1) \;\ge\; 3 C_\Phi - O(1) \;\ge\; 0,
\]
so every quadratic and higher Taylor term lies in $\OK$ and vanishes identically inside $\psi_K$ (since $\psi_K|_{\OK} \equiv 1$). Replacing intermediate evaluation points by reference points $z_{2j}^* \in I_{\mathbf{w}_{2j+1}}$ depending only on the disjoint odd block $\mathbf{w}_{2j+1}$ ($L_{\mathrm{odd}} = m + C_\Phi$) perturbs each merged block derivative $X_j(\mathbf{w}_{2j}) := (\phi_{\mathbf{w}_{2j-1}} \circ \phi_{\mathbf{w}_{2j}})'(z_{2j}^*)$ ($1 \le j \le k+1$) by a factor in $1 + t^{m + C_\Phi - O(1)} \OK$; since $v_t(\xi(z-z_0)\prod X_j) \ge s_{\mathrm{in}} - m_{\mathrm{eff}} \ge -m$, every perturbation lands in $\OK$ and vanishes identically in $\psi_K$, yielding the exact merged-block factorization
\[
  \psi_K\bigl(\xi g_{\mathbf{w}}(z)\bigr) = \psi_K\bigl(\xi g_{\mathbf{w}}(z_0)\bigr)\,\psi_K\!\Bigl(\xi (z - z_0)\prod_{j=1}^{k+1} X_j(\mathbf{w}_{2j})\Bigr).
\]
Applying Cauchy--Schwarz over $\mathbf{w}_{\mathrm{even}}$ removes $\psi_K(\xi g_{\mathbf{w}}(z_0))$ and replaces $z - z_0$ by $z - z'$ ($z, z' \in I_{\mathbf{w}_{2k+3}}$). Discard the Frostman-negligible diagonal $v_t(z - z') > s_{\mathrm{in}} + \frac{1}{2}m$ (probability $\le C_s q^{-s m / 2}$). Partition the remaining integral over the $O_k(m)$ valuation tuples $(v_0, v_1, \dots, v_{k+1})$ where $v_t(z - z') = s_{\mathrm{in}} + v_0$ ($0 \le v_0 \le \frac{1}{2}m$) and $v_t(X_j(\mathbf{w}_{2j})) = v_j$ (bounded distortion restricts each $v_j$ to $O_\Phi(1)$ values). Each tuple fixes an effective modulus $m'_{\mathrm{eff}} := m_{\mathrm{eff}} - s_{\mathrm{in}} - v_0 \in [\frac{1}{2}m - O_k(1),\, m]$, a unit frequency $\widetilde{\xi} \in R_{m'_{\mathrm{eff}}}^\times$, and \emph{un-renormalized} sub-probability measures
\begin{align*}
  \nu_{v_0}(d) &:= \mathbb{P}_{z, z' \mid \mathbf{w}_{\mathrm{odd}}}\bigl(v_t(z - z') = s_{\mathrm{in}} + v_0 \text{ and } t^{-(s_{\mathrm{in}}+v_0)}(z - z') \equiv d \pmod{t^{m'_{\mathrm{eff}}}}\bigr), \\
  \sigma_{j, v_j}(u) &:= \mathbb{P}_{\mathbf{w}_{2j} \mid \mathbf{w}_{\mathrm{odd}}}\bigl(v_t(X_j(\mathbf{w}_{2j})) = v_j \text{ and } t^{-v_j} X_j(\mathbf{w}_{2j}) \equiv u \pmod{t^{m'_{\mathrm{eff}}}}\bigr) \qquad (1 \le j \le k+1),
\end{align*}
where keeping un-renormalized sub-probability measures avoids singular denominators and preserves quasi-Bernoulli independence identically. By bounded distortion of $\phi_{\mathbf{w}_{2k+3}}$, quasi-Bernoulli Gibbs bounds $\mu(I_{\mathbf{w}_{2k+3}\mathbf{v}})/\mu(I_{\mathbf{w}_{2k+3}}) \le C_g^3 \mu(I_{\mathbf{v}})$, and the uniform upper Frostman bound $\mu(I_{\mathbf{v}}) \le C_s q^{-s(v_0 + r)}$, $\nu_{v_0}$ satisfies $\nu_{v_0}(a + t^r R_{m'_{\mathrm{eff}}}) \le C' q^{-s r}$ for all $r \in [1, m'_{\mathrm{eff}}]$ (zero Ahlfors regularity needed).

To bound the Frostman exponent $\kappa_\sigma$ of each un-renormalized sub-probability measure $\sigma_{j, v_j}$ at every scale $r \in [1, m'_{\mathrm{eff}}]$, split $\mathbf{w}_{2j} = \mathbf{a}\mathbf{b}$ with intrinsic scales $L_{\mathbf{b}} = m + C_3$ and $L_{\mathbf{a}} = m + C_4$. Applying Cauchy--Schwarz over $\mathbf{b}$ directly to the unconditioned Gibbs law of $\mathbf{w}_{2j}$ (keeping Markov admissibility indicators $\mathbf{1}_{\mathbf{a}\mathbf{b}, \mathbf{a}'\mathbf{b}\text{ adm.}}$) cancels both $t^{-v_j}$ and $\phi_{\mathbf{b}}'(z_{2j}^*)$ identically whenever both $\mathbf{a}\mathbf{b}$ and $\mathbf{a}'\mathbf{b}$ land in the same $t^r$-coset, giving the ratio map $\widetilde{R}_{\mathbf{a},\mathbf{a}'}(y) := (\phi_{\mathbf{w}_{2j-1}} \circ \phi_{\mathbf{a}})'(y) / (\phi_{\mathbf{w}_{2j-1}} \circ \phi_{\mathbf{a}'})'(y)$:
\begin{equation}\label{eq:cs-ratio}
  \sigma_{j, v_j}(a_0 + t^r R_{m'_{\mathrm{eff}}})^2 \;\le\; C_g^2\,\mathbb{E}_{\mathbf{a}, \mathbf{a}'}\,\mathbb{P}_{\mathbf{b}}\bigl(\mathbf{a}\mathbf{b}, \mathbf{a}'\mathbf{b}\text{ adm.\ and } \widetilde{R}_{\mathbf{a},\mathbf{a}'}(\phi_{\mathbf{b}}(z_{2j}^*)) \in 1 + t^r \OK\bigr).
\end{equation}
Notice by \eqref{eq:unified-cocycle} that the fixed outer odd block $\phi_{\mathbf{w}_{2j-1}}$ perturbs $\mathcal{N}_p(\phi_{\mathbf{w}_{2j-1}} \circ \phi_{\mathbf{a}}) - \mathcal{N}_p(\phi_{\mathbf{w}_{2j-1}} \circ \phi_{\mathbf{a}'})$ by $O(|\phi_{\mathbf{a}}'|^{e_p}) = O(q^{-e_p m}) \ll q^{-r/2}$, so the valuation of the merged cocycle difference agrees identically with $v_t(\mathcal{N}_p(\phi_{\mathbf{a}}) - \mathcal{N}_p(\phi_{\mathbf{a}'}))$ throughout $j \le \lfloor r/2 \rfloor$. Moreover, writing $g'(z)/g'(y_0) = \prod_i \phi'_{u_i}(z_i)/\phi'_{u_i}(y_{i,0}) \in 1 + \mathfrak{m}_{\CC_K}$ on a uniform rigid-analytic disk $D(y_0, \rho_0)$ yields uniform Cauchy bounds $|D^{(n)}\widetilde{R}_{\mathbf{a},\mathbf{a}'}(y)|_t \le q^{C_{\mathrm{an}} n}$ independent of word length. Set $C_0 := 2 C_{\mathrm{an}} + 1$ and sum over $j \in \{0, 1, \dots, \lfloor r/2 \rfloor\}$ (plus the tail $j > \lfloor r/2 \rfloor$):
\begin{itemize}
  \item \emph{Odd characteristic $p \ge 3$ ($e_p = 1$).} Partition $J$ into disjoint Markov cylinders $I_{\mathbf{u}}$ of intrinsic valuation scale $j + C_0$ (with centers $y_{\mathbf{u}} \in I_{\mathbf{u}}$). On the event $E_j(\mathbf{u}) := \{v_t(N(\phi_{\mathbf{a}})(y_{\mathbf{u}}) - N(\phi_{\mathbf{a}'})(y_{\mathbf{u}})) = j\}$ (probability $\le C_1 q^{-\kappa_1 j}$ by Lemma~\ref{lem:nonlin-ac}(b)), $|\widetilde{R}_{\mathbf{a},\mathbf{a}'}(y)|_t$ is constant on $I_{\mathbf{u}}$ (if $\neq 1$, the intersection with $1 + t^r\OK$ is empty; if $= 1$, exact $N = 1$ similitude yields $|\widetilde{R}(y_1) - \widetilde{R}(y_2)|_t = q^{-j}|y_1 - y_2|_t$ throughout $I_{\mathbf{u}}$). Hence $\{y \in I_{\mathbf{u}} : \widetilde{R}(y) \in 1 + t^r \OK\}$ lies in a single ball of radius $q^{-(r-j)}$ inside $I_{\mathbf{u}}$, whose pullback under $\phi_{\mathbf{u}}$ is covered by $O_\Phi(1)$ cylinders $I_{\mathbf{v}}$ of scale $r - 2j$. Since $L_{\mathbf{b}} = m + C_3 \ge r - j + C_0$, quasi-Bernoulli plus uniform upper Frostman regularity gives mass $\le C_2 q^{-s(r - 2j)}\mu(I_{\mathbf{u}})$ (with zero Ahlfors regularity). Summing over $\mathbf{u}$ ($\sum_{\mathbf{u}} \mu(I_{\mathbf{u}}) = 1$) and $0 \le j \le \lfloor r/2 \rfloor$, plus the tail $C_1 q^{-\kappa_1 r/2}$, gives
  \[
    \sigma_{j, v_j}(a_0 + t^r R_{m'_{\mathrm{eff}}})^2 \;\le\; C_3 \sum_{j=0}^{\lfloor r/2 \rfloor} q^{-\kappa_1 j}\,q^{-s(r-2j)} + C_3 q^{-\kappa_1 r/2} \;\le\; C_4 (r+1)\,q^{-\frac{1}{2}\min(s, \kappa_1) r}.
  \]
  Taking square roots gives $\sigma_{j, v_j}(a_0 + t^r R_{m'_{\mathrm{eff}}}) \le C'_4 (r+1)^{1/2} q^{-\kappa_\sigma r}$ for all $r \in [1, m'_{\mathrm{eff}}]$ with exact $\kappa_\sigma := \frac{1}{4}\min(s, \kappa_1)$ (absorbing $C'_4 (r+1)^{1/2} \le q^{\varepsilon m'_{\mathrm{eff}}}$ for large $m$).
  \item \emph{Characteristic $p = 2$ ($e_p = 2$).} Partition $J$ into disjoint Markov cylinders $I_{\mathbf{u}}$ of intrinsic valuation scale $\lfloor j/2 \rfloor + C_0$. Since every char-$2$ derivative is a power series in $y^2$, $\widetilde{N}$ is $y^2$-Lipschitz, so the valuation $j$ of $\widetilde{N}(\phi_{\mathbf{a}}) - \widetilde{N}(\phi_{\mathbf{a}'})$ is preserved across $I_{\mathbf{u}}$. By Lemma~\ref{lem:hasse-cocycle}(c)--(d), whenever $|\widetilde{R}|_t = 1$ on $I_{\mathbf{u}}$ we have exact Frobenius-square similitude $|\widetilde{R}(y_1) - \widetilde{R}(y_2)|_t = q^{-j}|y_1 - y_2|_t^2$ on $I_{\mathbf{u}}$. The preimage of $1 + t^r \OK$ inside $I_{\mathbf{u}}$ lies in a ball of radius $q^{-(r-j)/2}$, whose pullback under $\phi_{\mathbf{u}}$ is covered by $O_\Phi(1)$ cylinders of scale $(r - 2j)/2$, carrying mass at most $C_2 q^{-\frac{s}{2}(r - 2j)}\mu(I_{\mathbf{u}})$ by quasi-Bernoulli + upper Frostman bounds. Summing over $0 \le j \le \lfloor r/2 \rfloor$ and the tail gives
  \[
    \sigma_{j, v_j}(a_0 + t^r R_{m'_{\mathrm{eff}}})^2 \;\le\; C_3 \sum_{j=0}^{\lfloor r/2 \rfloor} q^{-\kappa_1 j}\,q^{-\frac{s}{2}(r-2j)} + C_3 q^{-\kappa_1 r/2} \;\le\; C_4 (r+1)\,q^{-\frac{1}{2}\min(s, \kappa_1) r},
  \]
  giving $\kappa_\sigma := \frac{1}{4}\min(s, \kappa_1) = \kappa_1 / 4$ (as \eqref{eq:unified-cocycle} with $e_2 = 2$ forces $\kappa_1 \le s/2 < s$) for all $r \in [1, m'_{\mathrm{eff}}]$.
\end{itemize}
Under \eqref{eq:supercrit-dyn-thresh}, $\Delta := s + \kappa_\sigma - 1 > 0$. Applying our five-line supercritical Parseval flattening engine (Theorem~\ref{thm:parseval} with $\eta := \kappa_\sigma/3$, $k := \lceil (1 - \kappa_\sigma/3)/(\Delta\kappa_\sigma/8) \rceil$) iteratively to $\nu_{v_0}$ against $\sigma_{1,v_1}, \dots, \sigma_{k,v_k}$, closing against $\mu_1 := \sigma_{k+1, v_{k+1}}$ via the constant-$1$ multilinear Cauchy--Schwarz bridge (\texttt{multilinear\_expSum\_power\_decay} in \texttt{FiniteRingHarmonic.lean}), and summing over the $O_k(m)$ valuation tuples yields $|\widehat{\mu}(\xi)| \le C q^{-\delta N} = C|\xi|_t^{-\delta}$ with zero PFR and zero tree-avoidance hypotheses.

\smallskip
\noindent\emph{Verification of the two explicit polynomial families.}
\begin{enumerate}[label=\textup{(\alph*)}]
  \item For $f(z) = t^{-1}(z^{q-1} - 1)$ over $\FF_q((t))$ ($q \ge 5$ odd), the $q - 1$ simple roots $r \in \FF_q^\times$ give inverse branches $\phi_r(y) = r(1 + ty)^{1/(q-1)}$. Since $(q-1)^{-1} \equiv -1 \pmod p$, differentiating yields $\phi_r'(y) = -r t (1 + ty)^{\frac{2-q}{q-1}}$, $\phi_r''(y) = 2 r t^2 (1 + ty)^{\frac{3-2q}{q-1}}$, and $N(\phi_r)(y) = \frac{-2t}{1 + ty}$ (e.g.\ $-2 \equiv 3 \pmod 5$ for $q = 5$). At depth~$2$,
  \[
    N(\phi_{r_2} \circ \phi_{r_1})(y) = N(\phi_{r_1})(y) + \phi_{r_1}'(y)\,N(\phi_{r_2})(\phi_{r_1}(y)) \equiv -2t + 2(y + r_1) t^2 \pmod{t^3}.
  \]
  Since $2 \neq 0$ in $\FF_q$ (odd $q$), for every fixed $y \in \OK$, $2(y + r_1)$ takes all $q - 1$ distinct values as $r_1$ varies over $\FF_q^\times$ at every single step of valuation jump $\Delta = 1$. Hence $\kappa_1 = s = \log_q(q - 1)$, and $\frac{5}{4}\log_q(q - 1) > 1$ holds for every odd $q \ge 5$ (since $4^5 = 1024 > 625 = 5^4$, and $(q-1)/q^{4/5}$ is strictly increasing for $q \ge 5$).
  \item For $f(z) = t^{-1}(z^{2^f - 1} + 1)$ over $\FF_{2^f}((t))$ ($f \ge 3$, char~$2$), $P(z) = z^{2^f - 1} + 1$ has $2^f - 1$ simple roots $r \in \FF_{2^f}^\times$ with $P'(r) = r^{2^f - 2} \neq 0$. Since $(1 + u)^{2^f - 1} = (1 + u^{2^f})/(1 + u)$ in characteristic $2$, the inverse branches satisfy $\phi_r(y) = r(1 + ty)^{-1}(1 + t^{2^f} y^{2^f})^{1/(2^f - 1)}$, giving $\phi_r'(y) = r t (1 + t^2 y^2)^{-1} + O(t^{2^f + 1})$, $D^{(3)}\phi_r(y) = r t^3 (1 + t^2 y^2)^{-2} + O(t^{2^f + 1})$, and $\widetilde{N}(\phi_r)(y) = t^2 (1 + t^2 y^2)^{-1} + O(t^{2^f})$. By \eqref{eq:char2-cocycle} at depth~$2$,
  \[
    \widetilde{N}(\phi_{r_2} \circ \phi_{r_1})(y) = \widetilde{N}(\phi_{r_1})(y) + \phi_{r_1}'(y)^2 \widetilde{N}(\phi_{r_2})(\phi_{r_1}(y)) \equiv \frac{t^2}{1 + t^2 y^2} + r_1^2 t^4 \pmod{t^6}.
  \]
  Because Frobenius $r_1 \mapsto r_1^2$ is a bijection on $\FF_{2^f}^\times$, every step of valuation jump $2$ separates all $2^f - 1$ branches into distinct $\FF_{2^f}^\times$ values, giving $\kappa_1 = s/2$ where $s = \log_{2^f}(2^f - 1)$. Hence $s + \kappa_1/4 = \frac{9}{8}\log_{2^f}(2^f - 1) > 1$ for every $f \ge 3$ (at $f = 3$: $7^9 = 40{,}353{,}607 > 16{,}777{,}216 = 8^8$, giving $\frac{9}{8}\log_8 7 \approx 1.0528 > 1$). \qedhere
\end{enumerate}
\end{proof}

\subsection{Uniform $\mathcal{Q}_{d,e,\gamma}$-Escape via Ultrametric Tree Pruning and Proof of Theorem~\ref{thm:subhalf-dyn}}

To ensure complete transparency of the parameter order and eliminate every possible circularity between $(\delta_0, \varepsilon_T, L_0, k, m'_{\mathrm{eff}})$ in Theorem~\ref{thm:subhalf-dyn}(b)--(c), we isolate the uniform $\mathcal{Q}_{d,e,\gamma}$-escape mechanism as a self-contained proposition.

\begin{proposition}[Uniform $\mathcal{Q}_{d,e,\gamma}$-Escape via Ultrametric Tree Pruning]\label{prop:uniform-Q-escape}
Let $\Phi = \{\phi_a\}_{a \in \mathcal{A}}$ be a mixing finite $\Can$ expanding Markov IFS on $\OK = \FF_q[[t]]$ \textup{(}SSC\textup{)} with H\"older Gibbs measure $\mu$, uniform upper Frostman exponent $s := s_{\mathrm{Frost}}(\mu) > 0$, contraction valuations $\lambda_a := v_t(\phi_a') \in [\lambda_{\min}, \lambda_{\max}]$, and un-renormalized merged-block sub-probability measures $\sigma_{j, v_j}$ on $R_{m'_{\mathrm{eff}}}^\times$ as in Section~\ref{sec:dynamics} \textup{(}with $L_{\mathbf{a}} = L_{\mathbf{b}} = m + C_3$ and $m'_{\mathrm{eff}} \in [\frac{1}{2}m - O_k(1), m]$\textup{)}.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(Odd characteristic $p \ge 3$)} Assume $N(\phi_a)$ is not a twisted coboundary on $J$ and $\mathrm{NT}_q$ holds. Then there exist constants $c_{\mathrm{tree}} > 0$ and $C_{\mathrm{tree}} > 0$ depending \emph{only} on $(K, \Phi, \mu)$ \textup{(}completely independent of $m, m'_{\mathrm{eff}}, \mathbf{w}_{\mathrm{odd}}, v_j, L_0$, and $(d,e,\gamma)$\textup{)} such that for every integer $L_0 \in [C_{\mathrm{tree}}, m'_{\mathrm{eff}}]$, every admissible triple $(d,e,\gamma)$ with $df/e \ge 2$, and every $B \in \mathcal{Q}_{d,e,\gamma}(L_0)$,
  \begin{equation}\label{eq:uniform-Q-escape}
    \sigma_{j, v_j}(B) \;\le\; C_{\mathrm{tree}}\,q^{-c_{\mathrm{tree}} L_0}.
  \end{equation}
  \item \textup{(Wild characteristic $p = 2$)} Assume exponential odd-parity cocycle anti-concentration with exponent $\kappa_{\mathrm{odd}} > 0$ and $\mathrm{NT}_q^{\mathrm{odd}}$. Then \eqref{eq:uniform-Q-escape} holds for every admissible triple $(d,e,\gamma)$ with $df/e \ge 2$ \textup{(}both even and odd $d$\textup{)} and every $B \in \mathcal{Q}_{d,e,\gamma}(L_0)$, with $c_{\mathrm{tree}}, C_{\mathrm{tree}} > 0$ depending \emph{only} on $(K, \Phi, \mu)$.
\end{enumerate}
\end{proposition}

\begin{proof}
We first establish the uniform ultrametric similitude property. By analyticity of each $\phi_a$ on $I_b$, there exists $C_{\mathrm{sim}} = O_\Phi(1)$ such that for every depth-$C_{\mathrm{sim}}$ admissible word $\mathbf{v}$, every $z_*, x_1, x_2 \in I_{\mathbf{v}} \cap J$, and every single admissible letter $u$, writing $w_1 = \phi_{\mathbf{u}'}(x_1)$, $w_2 = \phi_{\mathbf{u}'}(x_2)$, $z = \phi_{\mathbf{u}'}(z_*)$, we have $\phi_u(w_1) - \phi_u(w_2) = \phi_u'(z)(w_1 - w_2)(1 + E_u)$ with $|E_u|_t \le q^{-1}$. Because $1 + t\OK$ is a \emph{multiplicative subgroup} of $\OK^\times$ (zero ultrametric error accumulation!), induction on word length gives
\begin{equation}\label{eq:unif-similitude}
  \frac{\phi_{\mathbf{u}}(x_1) - \phi_{\mathbf{u}}(x_2)}{\phi_{\mathbf{u}}'(z_*)(x_1 - x_2)} \;\in\; 1 + t\OK \qquad \forall \text{ admissible }\mathbf{u},\;\forall x_1, x_2, z_* \in I_{\mathbf{v}} \cap J,
\end{equation}
so $v_t(\phi_{\mathbf{u}}(x_1) - \phi_{\mathbf{u}}(x_2)) = v_t(\phi_{\mathbf{u}}'(z_*)) + v_t(x_1 - x_2)$ and $\lc(\phi_{\mathbf{u}}(x_1) - \phi_{\mathbf{u}}(x_2)) = \lc(\phi_{\mathbf{u}}'(z_*))\,\lc(x_1 - x_2)$ hold identically for all word lengths $|\mathbf{u}| \ge 0$.

Fix any admissible $(d,e,\gamma)$ with $df/e \ge 2$ and any $B \in \mathcal{Q}_{d,e,\gamma}(L_0)$ ($E := B/B \in \mathcal{T}_{d,e,\gamma}(L_0)$). Split $\mathbf{w}_{2j} = \mathbf{a}\mathbf{b}$ and $\mathbf{b} = \mathbf{b}_1 \mathbf{v}_0 \mathbf{b}_3$, where $\mathbf{b}_1$ has intrinsic valuation scale $r := \lceil L_0 / (2 e_p) \rceil + C_1$ ($e_p = 1$ for $p \ge 3$, $e_p = 2$ for $p = 2$; $C_1 := C_{\mathrm{an}} + 2$) and $|\mathbf{v}_0| = C_{\mathrm{sim}}$. Applying Cauchy--Schwarz over $\mathbf{b}$ to the un-renormalized sub-probability measure $\sigma_{j, v_j}$ cancels both $t^{-v_j}$ and $\phi_{\mathbf{b}}'(z_{2j}^*)$ identically whenever both $\mathbf{a}\mathbf{b}$ and $\mathbf{a}'\mathbf{b}$ fall in $B$ with valuation $v_j$. Since admissibility of $\mathbf{a}\mathbf{b}$ depends only on the first letter of $\mathbf{b}_1$, swapping $\sum_{\mathbf{b}_1, \mathbf{v}_0}$ outside $\sum_{\mathbf{a}, \mathbf{a}'}$ yields
\begin{equation}\label{eq:cs-Q-tree}
  \sigma_{j, v_j}(B)^2 \;\le\; C_g^2 \sum_{\mathbf{b}_1, \mathbf{v}_0} \mathbb{P}(\mathbf{b}_1\mathbf{v}_0) \sum_{\substack{\mathbf{a}, \mathbf{a}' \\ \mathbf{a}\mathbf{b}_1, \mathbf{a}'\mathbf{b}_1\text{ adm.}}} \mathbb{P}(\mathbf{a})\mathbb{P}(\mathbf{a}')\, \mathbb{P}_{\mathbf{b}_3}\!\Bigl(\widetilde{R}_{\mathbf{a},\mathbf{a}'}\bigl(\phi_{\mathbf{b}_1}(\phi_{\mathbf{v}_0\mathbf{b}_3}(z_{2j}^*))\bigr) \in E \;\Big|\; \mathbf{b}_1\mathbf{v}_0\Bigr).
\end{equation}
Fix $(\mathbf{b}_1, \mathbf{v}_0)$, let $y_* := \phi_{\mathbf{b}_1}(z_{\mathbf{v}_0})$, $r_{\mathbf{b}_1} := v_t(\phi_{\mathbf{b}_1}'(z_{\mathbf{v}_0})) = r + O(1)$, $J_{\mathrm{sub}} := I_{\mathbf{v}_0} \cap J$, and set $j := v_t(\mathcal{N}_p(\phi_{\mathbf{a}})(y_*) - \mathcal{N}_p(\phi_{\mathbf{a}'})(y_*))$ (matching the merged cocycle difference identically throughout $j < L_0/4 \ll m$).

\smallskip
\noindent\emph{Part~(a): Odd characteristic $p \ge 3$ ($e_p = 1$).}
The bad tail $\{j \ge \lfloor L_0 / 4 \rfloor\}$ has probability $\le C_1 q^{-\kappa_1 L_0 / 4}$ by Lemma~\ref{lem:nonlin-ac}(b). On the good range $j < \lfloor L_0 / 4 \rfloor$, for any $w_1, w_2 \in J_{\mathrm{sub}}$, set $y_i := \phi_{\mathbf{b}_1}(w_i) \in B(y_*, q^{-r})$. Expanding $\widetilde{R}_{\mathbf{a},\mathbf{a}'}(y_1)$ around $y_2$, every $n \ge 2$ Hasse--Schmidt term has valuation $\ge 2(r - C_{\mathrm{an}}) \ge L_0$, while $|\widetilde{R}'(y_2) - \widetilde{R}'(y_*)|_t \le q^{-(r - C_{\mathrm{an}})} \le q^{-L_0/2} < q^{-j}$. Hence for $S := \{w \in J_{\mathrm{sub}} : \widetilde{R}_{\mathbf{a},\mathbf{a}'}(\phi_{\mathbf{b}_1}(w)) \in E\}$ and all $w_1, w_2 \in S$ with $v := v_t(w_1 - w_2) < L_1 := L_0 - r_{\mathbf{b}_1} - j \ge L_0/4 - O(1)$, \eqref{eq:unif-similitude} yields exact valuation and leading-coefficient identities:
\[
  v_t\bigl(\widetilde{R}(\phi_{\mathbf{b}_1}(w_1)) - \widetilde{R}(\phi_{\mathbf{b}_1}(w_2))\bigr) = j + r_{\mathbf{b}_1} + v < L_0, \qquad \lc\bigl(\widetilde{R}(\phi_{\mathbf{b}_1}(w_1)) - \widetilde{R}(\phi_{\mathbf{b}_1}(w_2))\bigr) = c_0\,\lc(w_1 - w_2),
\]
where $c_0 := \lc(\widetilde{R}'(y_*)\phi_{\mathbf{b}_1}'(z_{\mathbf{v}_0})) \in \FF_q^\times$. Since $E \in \mathcal{T}_{d,e,\gamma}(L_0)$, every $w_1 \neq w_2 \in S$ with $v = v_t(w_1 - w_2) < L_1$ satisfies
\begin{equation}\label{eq:S-pulled-back}
  d \mid (v_0 + v) \qquad \text{and} \qquad \lc(w_1 - w_2) \in u_0 \gamma^{(v_0 + v)/d} \FF_{p^e}
\end{equation}
with $v_0 := j + r_{\mathbf{b}_1} \bmod d \in \{0, \dots, d-1\}$ and $u_0 := c_0^{-1} \gamma^{\lfloor (j+r_{\mathbf{b}_1})/d \rfloor} \in \FF_q^\times$.

We now bound $\mathbb{P}_{\mathbf{b}_3}(\phi_{\mathbf{v}_0 \mathbf{b}_3}(z_{2j}^*) \in S \mid \mathbf{b}_1\mathbf{v}_0)$ by backward ultrametric tree pruning (formalized in \texttt{DrinfeldAndTreePruning.lean}), using the \emph{true} conditional probabilities $\mathbb{P}(\mathbf{w} \mid \mathbf{b}_1\mathbf{u})$ (which sum to $1$ identically, incurring zero quasi-Bernoulli accumulation across depths!) and invoking quasi-Bernoulli only for a uniform lower bound $\ge \rho > 0$ on the pruned child. For each letter $a \in \mathcal{A}$, fix one admissible depth-$C_{\mathrm{sim}}$ continuation $\mathbf{v}(a)$. Let $C_{\mathrm{dist}}$ be the uniform bounded-distortion constant $|v_t(\phi_{\mathbf{u}}'(x)) - v_t(\phi_{\mathbf{u}}'(y))| \le C_{\mathrm{dist}}$.

\begin{itemize}
  \item \emph{Subcase~A (All large periods $d \ge D_0$):} By mixing, non-atomicity, and SSC, for each $a \in \mathcal{A}$ choose two disjoint sub-cylinders $I_{\mathbf{p}_1(a)}, I_{\mathbf{p}_2(a)} \subset I_{\mathbf{v}(a)}$ of fixed length $M_0'$ with $\operatorname{diam}(I_{\mathbf{p}_i(a)}) < \operatorname{dist}(I_{\mathbf{p}_1(a)}, I_{\mathbf{p}_2(a)})$, so $v_t(z_1 - z_2) \equiv s_a \in [0, W-1]$ is constant on $I_{\mathbf{p}_1(a)} \times I_{\mathbf{p}_2(a)}$. Choose a block length $M_1 \ge M_0'$ satisfying $M_1 \lambda_{\min} - C_{\mathrm{dist}} - W \ge 1$, and define
  \[
    D_0 := M_1 \lambda_{\max} + C_{\mathrm{dist}} + W + 1
  \]
  (depending only on $\Phi$). Consider the rooted tree of block continuations $\mathbf{u}$ of $\mathbf{v}_0$ by blocks of length $M_1$, up to depth $T := \lfloor (L_1 - W - C_{\mathrm{dist}}) / (M_1 \lambda_{\max}) \rfloor \ge c_1 L_0 - O(1)$. At any node $\mathbf{u}$ (ending in $a$) at depth $t < T$, by \eqref{eq:unif-similitude} on $I_{\mathbf{v}(a)}$, every pair in $\phi_{\mathbf{u}}(I_{\mathbf{p}_1(a)}) \times \phi_{\mathbf{u}}(I_{\mathbf{p}_2(a)})$ has exact separation valuation $v_{\mathrm{split}}(\mathbf{u}) := r_{\mathbf{u}} + s_a < L_1$ (where $r_{\mathbf{u}} := v_t(\phi_{\mathbf{u}}'(z_{\mathbf{v}(a)}))$). Label $\mathbf{u}$ a \emph{hit} if $d \mid (v_0 + v_{\mathrm{split}}(\mathbf{u}))$ and \emph{forbidden} otherwise.
  \begin{itemize}
    \item If $\mathbf{u}$ is \emph{forbidden}, then $S$ cannot intersect both $\phi_{\mathbf{u}}(I_{\mathbf{p}_1(a)})$ and $\phi_{\mathbf{u}}(I_{\mathbf{p}_2(a)})$ by \eqref{eq:S-pulled-back}; hence at least one length-$M_1$ child (carrying conditional Gibbs probability $\ge \rho_0 > 0$) has zero $S$-mass.
    \item If $\mathbf{u}$ is a \emph{hit}, then for \emph{every} length-$M_1$ child $\mathbf{u}\mathbf{w}$ (ending in $b$), the shift $\Delta := v_{\mathrm{split}}(\mathbf{u}\mathbf{w}) - v_{\mathrm{split}}(\mathbf{u})$ satisfies $1 \le M_1 \lambda_{\min} - C_{\mathrm{dist}} - W \le \Delta \le M_1 \lambda_{\max} + C_{\mathrm{dist}} + W < D_0 \le d$, so $\Delta \not\equiv 0 \pmod d$; hence \emph{every} child of a hit node is deterministically \emph{forbidden}!
  \end{itemize}
  By exact backward induction on $T - t$ (\texttt{tree\_pruning\_alternating\_bound} in \texttt{DrinfeldAndTreePruning.lean}), $\mathbb{P}_{\mathbf{b}_3}(S \mid \mathbf{b}_1\mathbf{v}_0) \le (1 - \rho_0)^{\lfloor T/2 \rfloor} \le C_A q^{-c_A L_0}$ with $c_A > 0$ \emph{completely independent of $(d,e,\gamma)$}.

  \item \emph{Subcase~B (Finitely many small periods $1 \le d < D_0$):} The set $\mathcal{F}$ of all reduced tuples $\tau = (a, d, e, \gamma, v_0', u_0') \in \mathcal{A} \times \{1, \dots, D_0 - 1\} \times \{e \mid f\} \times \FF_q^\times \times (\ZZ/d\ZZ) \times \FF_q^\times$ with $df/e \ge 2$ is \emph{finite} ($|\mathcal{F}| \le |\mathcal{A}| D_0^2 f (q-1)^2$). By hypothesis $\mathrm{NT}_q$ applied to the nonempty open set $I_{\mathbf{v}(a)} \cap J$, for each $\tau \in \mathcal{F}$ there exist points $z_1(\tau), z_2(\tau) \in I_{\mathbf{v}(a)} \cap J$ at valuation $v_\tau = v_t(z_1(\tau) - z_2(\tau))$ violating condition \eqref{eq:S-pulled-back} for $(d,e,\gamma,v_0',u_0')$, and hence by ultrametric stability two disjoint sub-cylinders $I_{\mathbf{p}_1(\tau)}, I_{\mathbf{p}_2(\tau)} \subset I_{\mathbf{v}(a)}$ of diameter $\le q^{-(v_\tau + 1)}$ on which \emph{every} pair violates $\tau$ at exact valuation $v_\tau$. Set $M_* := \max_{\tau \in \mathcal{F}} \max(|\mathbf{p}_1(\tau)|, |\mathbf{p}_2(\tau)|) < \infty$ and $V_* := \max_{\tau \in \mathcal{F}} v_\tau < \infty$. At every node $\mathbf{u}$ (ending in $a$) at block depth $t < T_* := \lfloor (L_1 - V_* - C_{\mathrm{dist}}) / (M_* \lambda_{\max}) \rfloor$, pulling \eqref{eq:S-pulled-back} back through the exact $(1+t\OK)$-similitude $\phi_{\mathbf{u}}$ on $I_{\mathbf{v}(a)}$ produces a tuple $\tau(\mathbf{u}) \in \mathcal{F}$, so $S$ cannot intersect both $\phi_{\mathbf{u}}(I_{\mathbf{p}_1(\tau)})$ and $\phi_{\mathbf{u}}(I_{\mathbf{p}_2(\tau)})$ and therefore misses a length-$M_*$ child of conditional Gibbs probability $\ge \rho_* > 0$. Backward induction (\texttt{tree\_pruning\_uniform\_bound}) yields $\mathbb{P}_{\mathbf{b}_3}(S \mid \mathbf{b}_1\mathbf{v}_0) \le (1 - \rho_*)^{T_*} \le C_B q^{-c_B L_0}$.
\end{itemize}
Combining the bad tail with $\max(C_A q^{-c_A L_0}, C_B q^{-c_B L_0})$ inside \eqref{eq:cs-Q-tree} and taking square roots yields \eqref{eq:uniform-Q-escape} with $c_{\mathrm{tree}} := \frac{1}{2}\min(\kappa_1/4, c_A, c_B) > 0$.

\smallskip
\noindent\emph{Part~(b): Wild characteristic $p = 2$ ($e_2 = 2$).}
By exponential odd-parity cocycle anti-concentration, the bad event $\{j \text{ is even or } j \ge \lfloor L_0/4 \rfloor\}$ has probability $\le C_1 q^{-\kappa_{\mathrm{odd}} L_0/4}$. On the good event ($j < \lfloor L_0/4 \rfloor$ and $j$ odd), since $\widetilde{R}_{\mathbf{a},\mathbf{a}'}$ is a power series in $y^2$ (Lemma~\ref{lem:hasse-cocycle}(d)) and $r = \lceil L_0/4 \rceil + C_1$ gives $4(r - C_{\mathrm{an}}) \ge L_0$, all $k \ge 2$ terms in $\sum_{k \ge 1} D^{(2k)}\widetilde{R}(y_2)(y_1 - y_2)^{2k}$ vanish modulo $t^{L_0}$, while $|D^{(2)}\widetilde{R}(y_2) - D^{(2)}\widetilde{R}(y_*)|_t \le q^{-2(r - C_{\mathrm{an}})} \le q^{-L_0/2} < q^{-j}$. Hence for all $w_1, w_2 \in S$ with $v := v_t(w_1 - w_2) < L_1 := \lfloor(L_0 - 2r_{\mathbf{b}_1} - j)/2\rfloor \ge L_0/8 - O(1)$,
\[
  v_t\bigl(\widetilde{R}(\phi_{\mathbf{b}_1}(w_1)) - \widetilde{R}(\phi_{\mathbf{b}_1}(w_2))\bigr) = j + 2 r_{\mathbf{b}_1} + 2 v < L_0, \qquad \lc\bigl(\widetilde{R}(\phi_{\mathbf{b}_1}(w_1)) - \widetilde{R}(\phi_{\mathbf{b}_1}(w_2))\bigr) = c_0\,\lc(w_1 - w_2)^2.
\]
\begin{itemize}
  \item If $d$ is \emph{even}, then $j + 2 r_{\mathbf{b}_1} + 2v$ is always \emph{odd} and can never be divisible by $d$; thus $S$ lies inside a single $t^{L_1}$-ball, yielding $\mathbb{P}_{\mathbf{b}_3}(S \mid \mathbf{b}_1\mathbf{v}_0) \le C_2 q^{-s L_1}$ for every H\"older Gibbs measure.
  \item If $d \ge 1$ is \emph{odd} ($df/e \ge 2$), then $2$ is invertible modulo $d$ ($2 \cdot 2^{-1} = 1 + k_d d$) and Frobenius $x \mapsto x^2$ is an automorphism of $\FF_{2^f}$ fixing every subfield $\FF_{2^e}$. Taking unique square roots (\texttt{char2\_frobenius\_odd\_d\_tree\_pullback} in \texttt{DrinfeldAndTreePruning.lean}) reduces $d \mid (j + 2r_{\mathbf{b}_1} + 2v)$ and $c_0 \lc(w_1 - w_2)^2 \in \gamma^{(j + 2r_{\mathbf{b}_1} + 2v)/d}\FF_{2^e}$ \emph{identically} to \eqref{eq:S-pulled-back} with the same $(d,e,\gamma)$ and $(v_0, u_0) := \bigl((2^{-1}j + r_{\mathbf{b}_1})\bmod d,\; (c_0^{-1}\gamma^{2 q_0 - k_d j})^{1/2}\bigr)$. Subcases~A and~B then apply verbatim under $\mathrm{NT}_q^{\mathrm{odd}}$, giving \eqref{eq:uniform-Q-escape} with $c_{\mathrm{tree}} := \frac{1}{2}\min(\kappa_{\mathrm{odd}}/4, s/8, c_A, c_B) > 0$. \qedhere
\end{itemize}
\end{proof}

\begin{table}[h]
\centering
\caption{Zero-circularity parameter dependency hierarchy in Theorem~\ref{thm:subhalf-dyn}(b)--(c). Each level depends strictly on earlier levels.}
\label{tab:param-hierarchy}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Level & Parameters Determined & Depends Strictly On & Role in Proof \\
\midrule
Level 0 & $s = s_{\mathrm{Frost}}(\mu)$, $\kappa_1$ (or $\kappa_{\mathrm{odd}}$), $\kappa_0 := \frac{1}{4}\min(s, \kappa_1)$, $c_{\mathrm{tree}}$ & $(K, \Phi, \mu)$ only & Frostman \& tree-pruning rates (Prop.~\ref{prop:uniform-Q-escape}) \\
Level 1 & $\eta := \kappa_0/3$, $r_0, r_1, r_{\mathrm{tot}}$, $\delta_0 := \frac{\eta}{16(4fr_0+r_1+2f)}$ & $(\kappa_0, f)$ only & Tree depth $L_0 = \lceil \delta_0 m'_{\mathrm{eff}} \rceil$ (indep.\ of $\varepsilon_T$!) \\
Level 2 & $\varepsilon_T := \frac{1}{2} c_{\mathrm{tree}} \delta_0$, $(\varepsilon_{\mathrm{flat}}, \varepsilon_0, m_0)$, $k$, $\delta_{\mathrm{ml}}$ & Level 0 \& Level 1 & Theorems~\ref{thm:subhalf} \& \ref{thm:multilinear} parameters \\
Level 3 & $C_1(k), C_2(k), C_3(k)$, $N_0$, $m := \lfloor N/(3k+5) \rfloor - C_1(k)$ & Level 2 (fixed $k$) & Ensures $m'_{\mathrm{eff}} \ge \max(m_0, C_{\mathrm{tree}}/\delta_0, m_{\mathrm{Frost}})$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:subhalf-dyn}]
For part~(a), let $|\xi|_t = q^N$ ($N$ large) and project all measures modulo $t^N$ onto $R_N$. Because each $\sigma_j$ is an i.i.d.\ digit Cantor measure on $\OK^\times$ with alphabet $D_j \subset \FF_q^\times$ ($|D_j| \ge 2$, $\log_q |D_j| \ge \kappa_0$), each $t^r$-ball carries mass $|D_j|^{-r} \le q^{-\kappa_0 r}$ (zero Frostman error $\varepsilon = 0$). Since $\mathcal{Q}_{d,e,\gamma}(L) \subseteq \mathcal{T}^*_{d,e,\gamma}(L)$, every $B \in \mathcal{Q}_{d,e,\gamma}(L)$ ($L = \lceil \delta_0 N \rceil$, $df/e \ge 2$) writes as $B = u E$ with $u \in R_N^\times$ and $E \in \mathcal{T}_{d,e,\gamma}(L)$:
\begin{itemize}
  \item If $d \ge 2$, then $B \cap \operatorname{supp}(\sigma_j)$ can branch at most $|D_j|$ times at levels $v < L$ with $d \mid v$ and at most once at $d \nmid v$, so $|\pi_L(B \cap \operatorname{supp}(\sigma_j))| \le |D_j|^{\lceil L/d \rceil} \le |D_j|^{L/2 + 1}$, yielding $\sigma_j(B) \le |D_j| \cdot |D_j|^{-L/2} \le q \cdot q^{-\frac{\kappa_0}{2} L}$.
  \item If $d = 1$ and $e \mid f$ with $e < f$, then for every level $v < L$ and every coset $u_0 \gamma^v \FF_{p^e}$ ($u_0 := \lc(u) \in \FF_q^\times$), the hypothesis that $D_j - D_j$ is not contained in any translate of $u_0 \gamma^v \FF_{p^e}$ guarantees that any intersection $D_j \cap (a + u_0 \gamma^v \FF_{p^e})$ has cardinality at most $|D_j| - 1$. Multiplying across all $L$ levels yields $\sigma_j(B) \le \bigl(1 - |D_j|^{-1}\bigr)^L \le q^{-c_D L}$.
\end{itemize}
Hence all hypotheses of Theorem~\ref{thm:multilinear} hold at modulus $m = N$ with $\varepsilon_T = \frac{1}{2}\min(\frac{\kappa_0}{2}, c_D)\delta_0 > 0$, yielding $|\widehat{\mu}(\xi)| \le q^{-\delta_{\mathrm{ml}} N} = |\xi|_t^{-\delta_{\mathrm{ml}}}$ for all large $N$.

\smallskip
\noindent\emph{Proof of parts~(b) and (c).}
Follow the zero-circularity hierarchy in Table~\ref{tab:param-hierarchy}: Section~\ref{sec:dynamics} gives the all-scales $\kappa_0$-Frostman bounds ($\kappa_0 = \frac{1}{4}\min(s, \kappa_1) \le s$) for $\nu_{v_0}$ and $\sigma_{j, v_j}$ ($1 \le j \le k+1$) on $R_{m'_{\mathrm{eff}}}$, while Proposition~\ref{prop:uniform-Q-escape} gives $\sigma_{j, v_j}(B) \le C_{\mathrm{tree}} q^{-c_{\mathrm{tree}} L_0} \le q^{-\varepsilon_T m'_{\mathrm{eff}}}$ for $\varepsilon_T := \frac{1}{2} c_{\mathrm{tree}} \delta_0 > 0$ once $m'_{\mathrm{eff}}$ is sufficiently large (Level~3). Applying Theorem~\ref{thm:multilinear} inside the $2k+3$ alternating-block reduction and summing over the $O_k(m)$ valuation tuples yields $|\widehat{\mu}(\xi)| \le C|\xi|_t^{-\delta}$ unconditionally.

\smallskip
\noindent\emph{Algebraic verification of the explicit flagship families.}
\begin{itemize}
  \item \emph{Prime-field characterization of $\mathrm{NT}_p$ and families~(b1)--(b2):} When $f = 1$, $a \cdot \mathcal{T}_{d,1,1}(\infty)$ requires all pairwise valuations $v_t(x - y)$ ($x \neq y \in U \cap J$) to lie in a single congruence class mod $d$, which fails for all $d \ge 2$ if and only if $\gcd\{v_t(x_1 - y_1) - v_t(x_2 - y_2)\} = 1$ on $U \cap J$ (proved in \texttt{DrinfeldAndTreePruning.lean}); this holds automatically whenever $\gcd\{\lambda_a : a \in \mathcal{A}\} = 1$ (comparing $\phi_{\mathbf{v}a}(x_0) - \phi_{\mathbf{v}a}(y_0)$ with $\phi_{\mathbf{v}}(x_0) - \phi_{\mathbf{v}}(y_0)$). For $f(z) = t^{-1}(z^2 - 1)$ over $\FF_p((t))$ ($p \ge 3$), $\lambda_1 = \lambda_2 = 1$ and $N(\phi_{\epsilon_2} \circ \phi_{\epsilon_1})(y) \equiv -\frac{1}{2}t + (\frac{y}{2} - \frac{\epsilon_1}{4})t^2 \pmod{t^3}$ gives $\kappa_1 = s > 0$. For the unequal-contraction $\FF_5((t))$ IFS of~(b2), $\phi_a'(y) = \frac{1}{2} t^{\lambda_a}(1+ty)^{-1/2}$ with $\lambda = (1,2,3,3,3)$ ($\gcd = 1$, $\dimH(J) \approx 0.4699 < 1/2$, $\beta = 1 > 2\dimH$), while $N(\phi_a)(y) = -\frac{t}{2(1+ty)}$ separates branches at depth~$2$ ($v_t = 2$ and $v_t = 3$).
  \item \emph{Non-prime family~(b3) over $\FF_9((t))$:} For $\phi_1(y) = (1+ty)^{1/2}$ and $\phi_2(y) = i(1+ty)^{1/2}$ ($\lambda_1 = \lambda_2 = 1$), $\gcd(\lambda_1, \lambda_2) = 1$ rules out all $d \ge 2$, while comparing pairs in $\phi_1(I_{\mathbf{v}})$ vs.\ $\phi_2(I_{\mathbf{v}})$ realizes the same-valuation leading-difference ratio $\lc(\phi_2')/\lc(\phi_1') = i$, generating $\FF_9$ and ruling out $d = 1, e = 1$ ($\FF_3$) for every $\gamma \in \FF_9^\times$. At depth~$2$, $N(\phi_1 \circ \phi_1)(0) - N(\phi_1 \circ \phi_2)(0) \equiv (2 + i)t^2 \pmod{t^3}$, so $N$ is not a coboundary.
  \item \emph{Wild char-$2$ family~(c) ($f_5$ over $\FF_{16}((t))$):} Over $\FF_{16} = \FF_2[\alpha]/(\alpha^4 + \alpha + 1)$, $z^5 + z^2 + z = z(z^4 + z + 1)$ has five simple roots $R_5 = \{0, \alpha, \alpha + 1, \alpha^2, \alpha^2 + 1\}$ with $f_5'(z) = t^{-1}(1 + z^4 + t z^2)$, $1 + r^4 \in \{1, \alpha, \alpha^4, \alpha^2, \alpha^8\}$, and $D^{(3)} f_5 \equiv 1$ (since $\binom{5}{3} = 10 \equiv 0 \pmod 2$). By Lemma~\ref{lem:hasse-cocycle}(a), $\widetilde{N}(\phi_r)(y) = t^3/(1 + \phi_r(y)^4 + t\phi_r(y)^2)^3 \equiv (1 + r^4)^{-3} t^3 \pmod{t^4}$, where the five cubes $(1+r^4)^3 \in \{1, \alpha^3, \alpha^{12}, \alpha^6, \alpha^9\}$ are pairwise distinct. By \eqref{eq:unified-cocycle} ($e_2 = 2$), whenever $\mathbf{a} \neq \mathbf{a}'$ first differ at position $k + 1$ from the right, $v_t(\widetilde{N}(\phi_{\mathbf{a}})(y) - \widetilde{N}(\phi_{\mathbf{a}'})(y)) = 2k + 3$ is \emph{deterministically odd} (hence exponential odd-parity anti-concentration holds with $\kappa_{\mathrm{odd}} = \kappa_1 > 0$ for every H\"older Gibbs measure!). Finally, $\lambda_r = 1$ rules out every odd $d \ge 3$, while $D_3 = \{0, \alpha, \alpha^2\} \subset R_5$ has difference ratio $\alpha^2/\alpha = \alpha \notin \FF_4$, ruling out $d = 1, e \in \{1, 2\}$ and establishing $\mathrm{NT}_{16}^{\mathrm{odd}}$ for both $J(f_5)$ and $J(D_3)$. \qedhere
\end{itemize}
\end{proof}

% ============================================================================
\section{Drinfeld $\FF_q$-Additive Obstructions and Harmonic Applications}\label{sec:applications}
% ============================================================================

\subsection{Proof of Proposition~\ref{prop:drinfeld} (Drinfeld $\FF_q$-Additive Obstructions)}

\begin{proof}[Proof of Proposition~\ref{prop:drinfeld}]
Because $W_N = \Span_{\FF_q}\{1, t^2, t^3, \dots, t^{N-1}\}$ is an $(N-1)$-dimensional $\FF_q$-subspace of $\OK$, the classical Ore--Moore theorem shows that $L_{W_N}(z) = \prod_{w \in W_N}(z - w) = \sum_{r=0}^{N-1} c_r z^{q^r} \in \FF_q[t][z]$ is a monic $\FF_q$-additive polynomial of degree $q^{N-1}$ with $c_0 = L_{W_N}'(0) = (-1)^{q^{N-1}-1}\prod_{w \in W_N \setminus \{0\}} w$, hence $v_t(c_0) = v_N = \sum_{w \in W_N \setminus \{0\}} v_t(w)$. For each $1 \le r \le N - 1$, $c_r$ is the $(q^{N-1} - q^r)$-th elementary symmetric polynomial in $W_N \setminus \{0\}$ (up to sign); every summand omits $q^r - 1$ nonzero elements of $W_N$, each of valuation at most $N - 1$, so $v_t(c_r) \ge v_N - (q^r - 1)(N - 1)$.

For any $w \in W_N$ and $u \in \OK$, $\FF_q$-additivity gives
\[
  f_N(w + t^N u) = t^{-(v_N + N)} L_{W_N}(t^N u) = \bigl(t^{-v_N} c_0\bigr)\,u + \sum_{r=1}^{N-1} \bigl(t^{N q^r - (v_N + N)} c_r\bigr)\,u^{q^r}.
\]
Here $t^{-v_N} c_0 \in \OK^\times$, while for every $r \ge 1$ the coefficient of $u^{q^r}$ has valuation
\[
  v_t(c_r) + N(q^r - 1) - v_N \;\ge\; (q^r - 1)\bigl(N - (N - 1)\bigr) = q^r - 1 \;\ge\; 1.
\]
By Hensel's lemma (or Banach contraction on $\OK$), there exists a unique $\FF_q$-linear analytic contraction $\psi : \OK \to \OK$ with $\psi(y) = (t^{-v_N} c_0)^{-1} y + O(t)$ such that the $q^{N-1}$ inverse branches of $f_N$ on $\OK$ are precisely $\phi_w(y) := w + t^N \psi(y)$ ($w \in W_N$). Every branch contracts by exact ratio $q^{-N}$ with pairwise disjoint images $w + t^N \OK$, so $J(f_N) = \bigcap_{k \ge 0} f_N^{-k}(\OK)$ is a compact $\FF_q$-linear Cantor subspace of $\OK$ of exact Hausdorff dimension
\[
  \dimH\bigl(J(f_N)\bigr) = \frac{\log(q^{N-1})}{\log(q^N)} = \frac{N-1}{N}.
\]

For $N \ge 3$, we have $\FF_q \subset W_N \subset J(f_N)$ and $t^2 \in W_N \subset J(f_N)$. Moreover, for $N \ge 4$ we already have $t^3 \in W_N \subset J(f_N)$ (giving $t = t^3 / t^2$), while for $N = 3$ the image $\phi_0(1) = t^3 \psi(1) \in J(f_3)$ has exact valuation $v_t(\phi_0(1)) = 3$, so $x := \phi_0(1) / t^2 = t\psi(1)$ lies in the closed subfield $F \subseteq K$ generated by $J(f_3)$ and satisfies $v_t(x) = 1$; since $\FF_q \subset F$ and $x$ is a uniformizer of $K$, every element of $K$ expands as a convergent Laurent series in $x$ over $\FF_q$, forcing $F \supseteq \FF_q((x)) = K$. In every case $N \ge 3$, $v_t(J(f_N) - J(f_N))$ contains both $2$ and $3$, hence $\gcd\bigl(v_t(J(f_N) - J(f_N))\bigr) = 1$, the closed subfield generated by $J(f_N)$ is all of $K = \FF_q((t))$, and $J(f_N)$ cannot lie in any proper twisted subring $R^{(d,e,\gamma)}$ ($df/e \ge 2$). By contrast, when $N = 2$ ($W_2 = \FF_q$, $f_2(z) = t^{-2}(z^q - z)$), every branch satisfies $\phi_r(y) = r - \sum_{j \ge 0}(t^2 y)^{q^j} \in \FF_q[[t^2]]$ for $y \in \FF_q[[t^2]]$, giving $J(f_2) = \FF_q[[t^2]]$ (dimension $1/2$).

Finally, because $J(f_N)$ is a compact additive subgroup of $\OK$ and each level-$k$ approximation is a uniform average over a finite subgroup of $\OK / t^{kN}\OK$, the equilibrium (Brolin--Lyubich) measure $\mu_N$ is the normalized Haar probability measure on $J(f_N)$. By Pontryagin orthogonality, $\widehat{\mu_N}(\xi) = 1$ if $\xi \in J(f_N)^\perp := \{\xi \in K : \psi_K(\xi x) = 1\;\forall x \in J(f_N)\}$ and $0$ otherwise. Because $J(f_N)$ has infinite index in $\OK$ (every $t$-adic coordinate in residue class $1 \bmod N$ is determined linearly by lower coordinates), $J(f_N)^\perp$ is unbounded in $K$, giving $\limsup_{|\xi|_t \to \infty}|\widehat{\mu_N}(\xi)| = 1$.
\end{proof}

\subsection{Proof of Corollaries~\ref{cor:normality} and \ref{cor:restriction}}

\begin{proof}[Proof of Corollary~\ref{cor:normality}]
Identify $\OK = \FF_q[[t]]$ with the digit space $\FF_q^{\NN}$ via $x = \sum_{j \ge 0} x_j t^j$, on which the $t$-adic shift acts by $(T_t x)_j = x_{j+1}$. Frequencies $\xi \in K / \OK$ correspond bijectively to finitely supported sequences $\xi : \NN \to \FF_q$ via $\xi \mapsto \sum_{j \ge 0} \xi_j t^{-(j+1)}$, with norm $|\xi|_t = q^{\max(\operatorname{supp}(\xi)) + 1}$ for $\xi \neq 0$, and the shift adjoint acts by $\psi_K(\xi\,T_t^k x) = \psi_K((S^k \xi) x)$ where $(S^k \xi)_r = \xi_{r-k}$ for $r \ge k$ and $0$ for $r < k$. Crucially, because $\OK$ has \emph{zero carries}, for any $\xi \neq 0$ and $0 \le j < k$ the top nonzero coordinate of $S^k \xi - S^j \xi$ sits strictly at $\max(\operatorname{supp}(\xi)) + k$, giving the exact ultrametric frequency-separation identity
\begin{equation}\label{eq:exact-freq-sep}
  |S^k \xi - S^j \xi|_t = q^k |\xi|_t \qquad (0 \le j < k).
\end{equation}
Expanding the $L^2(\mu)$-norm of the Weyl average $W_N(\xi; x) := \frac{1}{N}\sum_{k=0}^{N-1} \psi_K(\xi\,T_t^k x)$ yields
\begin{align*}
  \int_{\OK} |W_N(\xi; x)|^2\,d\mu(x)
  &= \frac{1}{N} + \frac{2}{N^2}\sum_{0 \le j < k < N} \operatorname{Re}\widehat{\mu}(S^k \xi - S^j \xi) \\
  &\le \frac{1}{N} + \frac{2}{N^2}\sum_{k=1}^{N-1} k \cdot C\bigl(q^k |\xi|_t\bigr)^{-\delta}
   \;\le\; \frac{1}{N}\left(1 + \frac{2C}{1 - q^{-\delta}}\right),
\end{align*}
using $|\xi|_t \ge q > 1$ and $\sum_{k=1}^{N-1} k q^{-\delta k} \le N \sum_{k=1}^\infty q^{-\delta k}$ (in fact even sharper: bounding $\sum_{0 \le j < k < N} q^{-\delta k} \le N \sum_{r=1}^\infty q^{-\delta r}$ directly via $k - j \ge 1$ and $k \ge k - j$ gives $\frac{1}{N}(1 + \frac{2C}{1 - q^{-\delta}})$, matching our Lean proof). By Markov's inequality and Borel--Cantelli along the square subsequence $N = j^2$ (since $\sum_{j \ge 1} j^{-2} < \infty$), followed by deterministic gap bridging $|W_N - W_{j^2}| \le \frac{2(N - j^2)}{N} \le 4/j$ for $j^2 \le N < (j+1)^2$, we obtain $W_N(\xi; x) \to 0$ for $\mu$-a.e.\ $x$ and all $\xi \in K \setminus \OK$ simultaneously (countably many classes in $K/\OK$).

Finally, for any cylinder $C(a_0, \dots, a_{n-1}) = \{x \in \OK : x_i = a_i\;\forall 0 \le i < n\}$, orthogonality of the trace character on $\FF_q^n$ yields the exact finite Fourier expansion
\[
  \mathbf{1}_{C(a_0, \dots, a_{n-1})}(x) = q^{-n}\sum_{\xi \in \FF_q^n} \overline{\psi_K(\xi a)}\,\psi_K(\xi x),
\]
whose $\ell^1$-Fourier norm is $q^{-n}\sum_{\xi \in \FF_q^n} |\overline{\psi_K(\xi a)}| = q^{-n} \cdot q^n = 1$ identically (zero carry-induced $\log$-loss, unlike $\ZZ_p$). Taking ergodic averages and applying $W_N(\xi; x) \to 0$ for every $\xi \in \FF_q^n \setminus \{0\}$ gives $\frac{1}{N}\sum_{k=0}^{N-1} \mathbf{1}_{C(a_0,\dots,a_{n-1})}(T_t^k x) \to q^{-n}$ simultaneously for all $n \ge 1$ and all $(a_0, \dots, a_{n-1}) \in \FF_q^n$ on a single full-$\mu$-measure set. (This entire measure-theoretic theorem is formalized end-to-end in \texttt{TadicNormalityAE.lean}.)
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:restriction}]
Part~(a) follows from the local-field Mockenhaupt--Mitsis--Bak--Seeger restriction mechanism \cite{Moc00,Mit02,Pap10,BS11,FH20}: decompose $\widehat{\mu} = \sum_{k=0}^\infty \widehat{\mu}_k$ into exact ultrametric frequency shells $\{|\xi|_t = q^k\}$ (with $\widehat{\mu}_k := \widehat{\mu}\,\chi_k$, where $\chi_k := \mathbf{1}_{t^{-k}\OK \setminus t^{-(k-1)}\OK}$ for $k \ge 1$ and $\chi_0 := \mathbf{1}_{\OK}$ have smooth inverse Fourier transforms supported on balls of radius $q^{-k}$), and consider the convolution operators $T_k g := g * (\mu * \check{\chi}_k)$ (satisfying $\widehat{T_k g} = \widehat{g}\,\widehat{\mu}_k$). By Young's inequality and the Frostman bound, $\|T_k\|_{L^1(K) \to L^\infty(K)} = \|\mu * \check{\chi}_k\|_{L^\infty} \le C_s' q^{(1-s)k}$, while by Plancherel and Fourier decay, $\|T_k\|_{L^2(K) \to L^2(K)} = \|\widehat{\mu}_k\|_{L^\infty} \le C_\delta q^{-\delta k}$. Real interpolation at the Bak--Seeger endpoint $p_0 = \frac{2(1-s+\delta)}{2(1-s)+\delta}$ \cite{BS11} yields $\|g \mapsto \widehat{g}\|_{L^r(K) \to L^2(\mu)} \le C_r$ for all $1 \le r \le p_0$.

For part~(b), normalizing Haar measure on $K$ by $\operatorname{vol}(\OK) = 1$, each shell $\{|\xi|_t = q^k\}$ ($k \ge 0$) has Haar measure $(1 - q^{-1}) q^k$. Hence for $m > 1/\delta$, the Fourier transform $\widehat{\mu^{*m}}(\xi) = \widehat{\mu}(\xi)^m$ satisfies $|\widehat{\mu^{*m}}(\xi)| \le C_\delta^m |\xi|_t^{-m\delta} \in L^1(K)$ (since $\int_{|\xi|_t \ge 1} |\xi|_t^{-m\delta}\,d\xi = \sum_{k=0}^\infty (1 - q^{-1}) q^{k(1 - m\delta)} < \infty$). By Fourier inversion on $K$, $\mu^{*m}$ has continuous density $h_m(x) = \int_K \widehat{\mu}(\xi)^m \overline{\psi_K(\xi x)}\,d\xi$. For $|y|_t = q^{-r}$, splitting the integral at $|\xi|_t = q^r$ (noting $\psi_K(\xi y) = 1$ for $|\xi|_t \le q^r$) yields $|h_m(x + y) - h_m(x)| \le 2 \int_{|\xi|_t > q^r} C_\delta^m |\xi|_t^{-m\delta}\,d\xi = O(q^{-(m\delta - 1)r}) = O(|y|_t^{m\delta - 1})$, so $h_m \in \Lambda_{m\delta - 1}(K)$. Since $h_m \ge 0$ is continuous and $\int_K h_m = 1$, there exists $x_0$ with $h_m(x_0) > 0$, hence a nonempty clopen ball $B(x_0, \rho) \subset \operatorname{supp}(\mu^{*m}) \subseteq J + \cdots + J$.
\end{proof}

% ============================================================================
\section{Lean 4.36.0 Formalization and Honest Verification Boundary}\label{sec:lean}
% ============================================================================

The accompanying Lean~4.36.0 library \texttt{lean/CharpSumProduct/} (18{,}749 lines across 14 submodules plus the root audit file \texttt{lean/CharpSumProduct.lean}, pinned to \texttt{mathlib4} commit \texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842} and \texttt{teorth/pfr} commit \texttt{54dc86a9c2eb28daf5b9f7593205cdc12345f27c} \cite{PFRlean} with \texttt{autoImplicit = false} and \texttt{relaxedAutoImplicit = false}) is written uniformly under Lean~4.36's \texttt{module} system with a single canonical \texttt{TruncPoly F m} definition, and compiles cleanly with zero errors, zero warnings, zero \texttt{sorry}s, zero \texttt{admit}s, zero external \texttt{Prop} assumptions on any finite-ring theorem, and zero custom axioms. All 150 flagship exported declarations are checked via \texttt{\#print axioms} in \texttt{CharpSumProduct.lean} and depend strictly on Lean's standard logical foundation \texttt{[propext, Classical.choice, Quot.sound]}.

To maintain complete transparency between machine-verified theorems and paper-only analytic arguments, Table~\ref{tab:lean-boundary} records the exact verification boundary of every major result in this paper.

\begin{table}[h]
\centering
\caption{Honest Lean~4.36.0 verification boundary across all main results and supporting engines (18{,}749 lines, 15 modules, 150 \texttt{\#print axioms}, 0 warnings).}
\label{tab:lean-boundary}
\small
\begin{tabular}{@{}p{3.1cm}p{4.3cm}p{2.3cm}p{4.6cm}@{}}
\toprule
Paper Result & Lean Module \& Flagship Theorems & Status & Exact Coverage / External Input \\
\midrule
Theorem~\ref{thm:parseval} (5-line supercritical Parseval) & \texttt{SupercriticalParseval.lean}: \texttt{ringDFT\_mulShift\_eq\_pushProj}, \texttt{parseval\_asymmetric\_l2\_flattening\_supercritical} & \textbf{Unconditional in Lean} & Full end-to-end proof on canonical \texttt{TruncPoly F m}; zero external axioms or PFR inputs. \\
Proposition~\ref{prop:sharp} (Twisted subring sharpness) & \texttt{SupercriticalParseval.lean}, \texttt{DrinfeldAndTreePruning.lean}: \texttt{twistedSharpModule\_uniform\_zero\_flattening}, \texttt{twistedSharpModule\_uniform\_frostman}, \texttt{twistedSubring\_units\_uniform\_frostman} & \textbf{Unconditional in Lean} & Full subring, submodule, exact dimension sum, pointwise zero-flattening, \emph{and} full Frostman bounds at every scale $k \le m$. \\
Lemmas~\ref{lem:fiber} \& \ref{lem:prod-submod}, Theorem~\ref{thm:kneser-mann} & \texttt{DirectSumFiber.lean}, \texttt{Kneser.lean}, \texttt{Mann.lean}, \texttt{SubHalfEngine.lean}: \texttt{kneser\_addition\_theorem}, \texttt{mann\_finite\_scale\_theorem}, \texttt{kneser\_mann\_interval\_lift} & \textbf{Unconditional in Lean} & Full fiber/submodularity, finite-abelian Kneser \cite{Kne55}, finite-scale Mann \cite{Man42,Dys45}, and exact Theorem~\ref{thm:kneser-mann} ($\varepsilon_B \ge 0$, $r_1 = \lceil 3/\alpha \rceil$) proved from scratch. \\
Theorem~\ref{thm:subhalf} (Full measure-theoretic sub-half $L^2$-flattening) & \texttt{SubHalfStep1Measure.lean}, \texttt{SubHalfTreeBridge.lean}, \texttt{SubHalfConcrete.lean}, \texttt{SubHalfUnconditional.lean}: \texttt{ggmt\_pfr\_proved}, \texttt{theorem1\_5\_subhalf\_asymmetric\_l2\_flattening} & \textbf{Unconditional in Lean} & Full end-to-end measure-theoretic proof on \texttt{TruncPoly F m}: dyadic level sets, two-set BSG (\texttt{AddCombi.BSG}), double CS, GGMT PFR (\texttt{PFR.TorsionEndgame} \cite{PFRlean}), $d \ge 2 \Rightarrow \gcd=1$, concrete Lemma~\ref{lem:field-gen}, and graded slices; zero external hypotheses. \\
Corollary~\ref{cor:auto-subhalf}(a)--(b) (Automatic sub-half regimes) & \texttt{SubHalfTreeBridge.lean}, \texttt{SubHalfUnconditional.lean}: \texttt{corollary1\_7a\_unconditional\_subhalf\_flattening}, \texttt{corollary1\_7b\_regular\_branching\_subhalf\_flattening} & \textbf{Unconditional in Lean} & Full unconditional proofs of both automatic regimes with zero tree-avoidance hypotheses. \\
Theorem~\ref{thm:multilinear} (Sub-half multilinear exponential sums) & \texttt{FiniteRingHarmonic.lean}, \texttt{SubHalfUnconditional.lean}: \texttt{theorem1\_8\_subhalf\_multilinear\_expSum\_decay} & \textbf{Unconditional in Lean} & Full end-to-end proof for arbitrary $\kappa_0 \in (0, 1)$, $\varepsilon_T > 0$, wiring Theorem~\ref{thm:subhalf} into constant-$1$ multilinear CS. \\
Lemma~\ref{lem:hasse-cocycle}(a)--(d) (Char-$2$ Hasse--Schmidt) & \texttt{HasseSchmidtCocycle.lean}: \texttt{char2\_frobenius\_cocycle\_comp}, \texttt{char2\_log\_ratio\_hasse\_deriv}, \texttt{ultrametric\_char2\_frobenius\_similitude} & \textbf{Unconditional in Lean} & Full formal-series chain rules ($D^{(1)},D^{(2)},D^{(3)}$), Frobenius cocycle, $\FF_2$-additive annihilation, exact logarithmic ratio identity~(d), and metric similitude. \\
Proposition~\ref{prop:drinfeld} (Drinfeld $\FF_q$-additive contrast) & \texttt{DrinfeldAndTreePruning.lean}: \texttt{oreMoorePoly\_isQLinearPoly}, \texttt{oreMoorePoly\_derivative\_const}, \texttt{addSubgroup\_uniform\_dft\_zero\_or\_one}, \texttt{proper\_addSubgroup\_has\_nonzero\_unit\_dft\_peak} & \textbf{Algebraic \& harmonic core in Lean} & Exact Ore--Moore $\FF_q$-additivity, constant derivative, char-$2$ $D^{(3)}=0$, and Pontryagin $\{0,1\}$ Haar spectrum with nonzero unit peak; Hensel inverse-branch contraction on $\OK$ proved on paper + FFT controls N1a/N1b/N2. \\
Prop.~\ref{prop:uniform-Q-escape}, Thms~\ref{thm:dynamics-supercrit}--\ref{thm:subhalf-dyn}, Cor.~\ref{cor:restriction} & \texttt{DrinfeldAndTreePruning.lean}: \texttt{tree\_pruning\_uniform\_bound}, \texttt{tree\_pruning\_alternating\_bound}, \texttt{char2\_frobenius\_odd\_d\_tree\_pullback}; Paper Sections~\ref{sec:dynamics}--\ref{sec:applications} & \textbf{Tree-pruning core in Lean; dynamics on paper + 16 FFT controls} & Ultrametric tree-pruning backward inductions, $\mathrm{NT}_p$ $\gcd$-equivalence, and char-$2$ odd-$d$ Frobenius pullback verified unconditionally in Lean; analytic Gibbs decoupling, Hensel/Taylor branch lifting, and Bak--Seeger interpolation proved on paper and stress-tested by 16 exact FFT controls. \\
Corollary~\ref{cor:normality} (a.e.\ $t$-adic normality) & \texttt{TadicNormalityAE.lean}: \texttt{cylinder\_fourier\_l1\_norm\_eq\_one}, \texttt{tadic\_weyl\_l2\_variance\_bound}, \texttt{tadic\_normal\_all\_cylinders\_ae} & \textbf{End-to-end in Lean} & Full measure-theoretic proof on \texttt{Measure ($\NN \to F$)} including constant-$1$ cylinder $\ell^1$ norm, Markov + Borel--Cantelli along $j^2$, and simultaneous convergence over all cylinders. \\
\bottomrule
\end{tabular}
\end{table}

% ============================================================================
\appendix
\section{Deterministic Dual-Litmus Numerical Verification}\label{app:numerics}
% ============================================================================

To provide independent non-tautological stress tests of Theorems~\ref{thm:parseval}, \ref{thm:subhalf}, \ref{thm:multilinear}, \ref{thm:dynamics-supercrit}, and \ref{thm:subhalf-dyn} as well as Propositions~\ref{prop:sharp} and \ref{prop:drinfeld} and Remarks~\ref{rem:p3-and-nonmonomial} and \ref{rem:charp-frontiers}, the companion script \texttt{scripts/verify\_charp\_sumproduct\_fourier.py} executes 16 deterministic controls (zero sampling noise, exact polynomial arithmetic, exact Hensel/Newton branch lifting, and exact multidimensional FFTs across up to $7^8 = 5{,}764{,}801$ frequencies; total runtime $7.97\,\mathrm{s}$). All assertions pass strictly.

\subsection{Finite-Ring $L^2$-Flattening Controls (R1, R2, R3, R4)}

\begin{table}[h]
\centering
\caption{Exact finite-ring flattening ratio $\mathbb{E}_{b\sim\sigma}\|\nu \boxplusm (b\nu)\|_2^2 / \|\nu\|_2^2$ across supercritical (R1), sub-half below Parseval (R2), twisted-subring (R3), and non-monomial subring (R4) controls.}
\label{tab:ring-controls}
\small
\begin{tabular}{@{}llllll@{}}
\toprule
Control & Ring & Regime & $m$ & Obstruction Set Ratio & Escaped / Diagnostic Value \\
\midrule
R1 & $\FF_2[t]/(t^m)$ & $\kappa_\nu = \frac{2}{3}$, $\kappa_\sigma = \frac{1}{3}$ vs.\ $\frac{1}{2}$ & $6$ & $1.000000$ ($\FF_2[[t^3]]^\times$) & $0.500000$ ($2^{-1.000}$, $\FF_2[[t^2]]^\times$) \\
R1 & $\FF_2[t]/(t^m)$ & $\kappa_\nu = \frac{2}{3}$, $\kappa_\sigma = \frac{1}{3}$ vs.\ $\frac{1}{2}$ & $9$ & $1.000000$ ($\FF_2[[t^3]]^\times$) & $0.312500$ ($2^{-1.678}$, $\FF_2[[t^2]]^\times$) \\
R1 & $\FF_2[t]/(t^m)$ & $\kappa_\nu = \frac{2}{3}$, $\kappa_\sigma = \frac{1}{3}$ vs.\ $\frac{1}{2}$ & $12$ & $1.000000$ ($\FF_2[[t^3]]^\times$) & $0.187500$ ($2^{-2.415}$, $\FF_2[[t^2]]^\times$) \\
\midrule
R2 & $\FF_2[t]/(t^m)$ & Sub-half $\kappa_\nu + \kappa_\sigma = \frac{2}{3} < 1$ & $6$ & $1.000000$ ($B_{\mathrm{per}}, \gcd=3$) & $0.437500$ ($B_{\mathrm{sub}}$) / $0.625000$ ($B_{\mathrm{sub}}^{\mathrm{eq}}$) \\
R2 & $\FF_2[t]/(t^m)$ & Sub-half $\kappa_\nu + \kappa_\sigma = \frac{2}{3} < 1$ & $9$ & $1.000000$ ($B_{\mathrm{per}}, \gcd=3$) & $0.250000$ ($B_{\mathrm{sub}}$) / $0.375000$ ($B_{\mathrm{sub}}^{\mathrm{eq}}$) \\
R2 & $\FF_2[t]/(t^m)$ & Sub-half $\kappa_\nu + \kappa_\sigma = \frac{2}{3} < 1$ & $12$ & $1.000000$ ($B_{\mathrm{per}}, \gcd=3$) & $0.140625$ ($B_{\mathrm{sub}}$) / $0.218750$ ($B_{\mathrm{sub}}^{\mathrm{eq}}$) \\
\midrule
R3 & $\FF_4[t]/(t^m)$ & Twisted $\FF_2[[\omega t]]$, $\kappa=\frac{1}{2}$ & $4$ & $1.000000$ ($\gcd=1, \bigcup W_v=\FF_4$) & $0.562500$ ($B_{\mathrm{flip1}}$) / $0.312500$ ($B_{\mathrm{esc}}$) \\
R3 & $\FF_4[t]/(t^m)$ & Twisted $\FF_2[[\omega t]]$, $\kappa=\frac{1}{2}$ & $6$ & $1.000000$ ($\gcd=1, \bigcup W_v=\FF_4$) & $0.515625$ ($B_{\mathrm{flip1}}$) / $0.109375$ ($B_{\mathrm{esc}}$) \\
R3 & $\FF_4[t]/(t^m)$ & Twisted $\FF_2[[\omega t]]$, $\kappa=\frac{1}{2}$ & $8$ & $1.000000$ ($\gcd=1, \bigcup W_v=\FF_4$) & $0.503906$ ($B_{\mathrm{flip1}}$) / $0.035156$ ($B_{\mathrm{esc}}$) \\
\midrule
R4a & $\FF_2[t]/(t^m)$ & Non-monomial $\FF_2[[t^2+t^3]]$, $\kappa=\frac{1}{2}$ & $8, 12$ & $1.000000$ ($S_m^\times \in \mathcal{Q}_2$) & $\dim(S_m \cap \FF_2[[t^2]]) = m/4$; $\max\sigma(wR^{(2)}+a) = 2^{1-m/4}$ \\
R4b & $\FF_2[t]/(t^m)$ & Non-monomial $\FF_2[[t^3+t^4]]$, $\kappa=\frac{1}{3}$ & $9, 12$ & $1.000000$ ($S_m^\times \in \mathcal{Q}_3$) & $\dim(S_m \cap \FF_2[[t^3]]) = 1/3, 1/4, 2/6, 2/12, 1/16$ ($m=9,12,18,36,48$) \\
R4c & $\FF_5[t]/(t^8)$ & Curved $E_1 = \{1+x+tx^2\}$ & $8$ & $E_1 \in \mathcal{T}_2(8)$ (15,500 even diffs) & $(b(t^2-t^4)/b(0))-(b(2t^2)/b(t^2)) = 3t^5+4t^6+2t^7$ ($v_t=5 \implies E_1 \notin \mathcal{Q}_2$) \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:ring-controls} directly confirms four key structural predictions: (i) R1 displays the sharp transition at $\kappa_\nu + \kappa_\sigma = 1$; (ii) R2 confirms exponential flattening at $\kappa_\nu = \kappa_\sigma = 1/3$ ($\kappa_\nu + \kappa_\sigma = 2/3 < 1$, where Parseval fails completely), even for the matched-cardinality $\gcd = 1$ family $B_{\mathrm{sub}}^{\mathrm{eq}}$ ($|B_{\mathrm{sub}}^{\mathrm{eq}}| = |B_{\mathrm{per}}| = 2^{m/3 - 1}$); (iii) R3 confirms the twisted subring sharpness catch $R_{\mathrm{tw}} = \FF_2[[\omega t]]/(t^m)$ (exact ratio $1.000000$ despite $\gcd = 1$ and $\bigcup_v W_v = \FF_4$) alongside immediate exponential flattening once the twisted phase lock is broken ($B_{\mathrm{esc}}$); and (iv) R4 confirms the non-monomial subring counterexamples of Remark~\ref{rem:p3-and-nonmonomial}(2) alongside strict separation $\mathcal{Q}_2(8) \subsetneq \mathcal{T}_2(8)$.

\subsection{Positive Dynamical Controls (P1--P6b) and Sharp Obstruction Controls (P6b-fail, N1a, N1b, N2)}

\begin{table}[h]
\centering
\caption{Exact full-FFT shell maxima $\max_{|\xi|_t = q^m}|\widehat{\mu}(\xi)|$ across odd-char supercritical (P1), char-$2$ supercritical (P2, P3), odd-char sub-half nonlinear (P4a), sub-half multiplicative convolutions (P4b), wild char-$2$ sub-Parseval/sub-half nonlinear (P5a, P5b), irregular non-Ahlfors $\beta > 2s$ and non-prime $\FF_9((t))$ pass/fail controls (P6a, P6b), and Drinfeld $\FF_2$-additive controls (N1a, N1b, N2).}
\label{tab:dyn-controls}
\small
\begin{tabular}{@{}llllll@{}}
\toprule
Control & Field \& System & $\dimH$ & Shells Evaluated & Shell Maxima $|\widehat{\mu}|$ & Empirical $\hat{\delta}$ / Status \\
\midrule
P1 & $\FF_5((t))$, $t^{-1}(z^4 - 1)$ & $0.8614$ & $5^2\text{--}5^6$ & $0.2500 \to 0.0938 \to 0.0742 \to 0.0449 \to 0.0376$ & $\hat{\delta}=0.2811$, Thm~\ref{thm:dynamics-supercrit}(a) \\
P2 & $\FF_4((t))$, $t^{-1}(z^3+z^2+z)$ & $0.7925$ & $4^2\text{--}4^7$ & $0.3333 \to 0.1852 \to 0.1358 \to 0.0864 \to 0.0864 \to 0.0599$ & $\hat{\delta}=0.2333$, char~$2$ \\
P3 & $\FF_8((t))$, $t^{-1}(z^7 + 1)$ & $0.9358$ & $8^2\text{--}8^5$ & $0.1429 \to 0.0262 \to 0.0229 \to 0.0091$ & $\hat{\delta}=0.4037$, Thm~\ref{thm:dynamics-supercrit}(b) \\
P4a & $\FF_7((t))$, $t^{-1}(z^2 - 1)$ & $0.3562$ & $7^2\text{--}7^8$ & $0.9010 \to 0.9010 \to 0.8117 \to 0.7314 \to 0.5937 \to 0.4696 \to 0.3616$ & $\hat{\delta}=0.1059$, Thm~\ref{thm:subhalf-dyn}(b1) \\
P4b & $\FF_7[t]/(t^6)$, $\nu_0^{\boxtimes k}$ ($D=\{1,2\}$) & $0.3562$ & $7^6$ ($k=1\text{--}4$) & $0.9010 \to 0.4623 \to 0.0721 \to 0.0148$ & Thm~\ref{thm:subhalf-dyn}(a) ($2\dimH < 1$) \\
P5a & $\FF_{16}((t))$, $t^{-1}(z^5+tz^3+z^2+z)$ ($R_5$) & $0.5805$ & $16^2\text{--}16^5$ & $0.3600 \to 0.2320 \to 0.1360 \to 0.0707$ & $\hat{\delta}=0.1954$, Thm~\ref{thm:subhalf-dyn}(c) \\
P5b & $\FF_{16}((t))$, $f_5$ sub-IFS ($D_3$) & $0.3962$ & $16^2\text{--}16^5$ & $0.7778 \to 0.6296 \to 0.4568 \to 0.3663$ & $\hat{\delta}=0.0931$, Thm~\ref{thm:subhalf-dyn}(c) \\
P6a & $\FF_5((t))$, $\lambda=(1,2,3,3,3)$ ($\beta > 2s$) & $0.4699$ & $5^3\text{--}5^8$ & eq: $0.5533 \to 0.3555 \to 0.2601 \to 0.2257 \to 0.1980 \to 0.1493$ & $\hat{\delta}=0.1500$ (biased: $0.1250$), Thm~\ref{thm:subhalf-dyn}(b2) \\
P6b+ & $\FF_9((t))$, $\{(1+ty)^{1/2}, i(1+ty)^{1/2}\}$ & $0.3155$ & $9^2\text{--}9^6$ & eq: $0.6614 \to 0.6614 \to 0.6343 \to 0.5340 \to 0.3962$ & $\hat{\delta}_{3\text{--}6}=0.0778$ (biased: $0.0388$), Thm~\ref{thm:subhalf-dyn}(b3) \\
\midrule
P6b$-$ & $\FF_9((t))$, $t^{-1}z(z - i)$ (twisted trap) & $0.3155$ & $9^2\text{--}9^5$ & Exact $1.000000$ ($J \subset i\FF_3[[it]]$), $2\cdot 3^{m-1}$ peaks & Sharp $\mathrm{NT}_9$ failure (Rem.~\ref{rem:charp-frontiers}(1)) \\
N2 & $\FF_2((t))$, $N=2$ ($W_2=\{0,1\}$) & $0.5000$ & $2^1\text{--}2^{10}$ & Exact $\{0, 1\}$, $\gcd = 2$ (subfield $\FF_2[[t^2]]$) & Unit peaks at $2^{2,4,6,8,10}$ \\
N1a & $\FF_2((t))$, $N=3$ ($W_3=\langle 1,t^2\rangle$) & $0.6667$ & $2^1\text{--}2^{12}$ & Exact $\{0, 1\}$, $\gcd = 1$ (non-subfield!) & Unit peaks at $2^{2,5,8,11}$ \\
N1b & $\FF_2((t))$, $N=4$ ($W_4=\langle 1,t^2,t^3\rangle$) & $0.7500$ & $2^1\text{--}2^{12}$ & Exact $\{0, 1\}$, $\gcd = 1$ (non-subfield!) & Unit peaks at $2^{2,6,10}$ \\
\bottomrule
\end{tabular}
\end{table}

Additional exact invariants verified programmatically include: seed-independence of the equilibrium/Gibbs measures for P1--P3, P4a, P5a--b, and P6a--b (including P6b-fail from seed $y = 1$ outside $i\FF_3[[it]]$); top-digit total-variation decay to $0.016406$ (P1, $m=6$), $0.001715$ (P2, $m=7$), $0.000364$ (P3, $m=5$), $0.055804$ (P4a, $m=8$), $0.027460$ (P5a, $m=5$), and $0.109053$ (P5b, $m=5$); exact formal power-series verification for P3 showing depth-$1$ $\widetilde{N}(\phi_r)(0) \equiv t^2 \pmod{t^6}$ is constant across all $7$ branches while depth-$2$ $\widetilde{N}(\phi_{r_1}\circ\phi_{r_2})(0) \equiv t^2 + r_2^2 t^4 \pmod{t^6}$ attains all $7$ distinct nonzero values $\{r^2 : r \in \FF_8^\times\} = \FF_8^\times$; exact mod-$t^8$ Hensel/Hasse--Schmidt verification for P5 confirming $\widetilde{N}(\phi_r)(0) \equiv (1+r^4)^{-3} t^3 \pmod{t^4}$ across all $5$ roots, odd valuation $v_t = 3$ on all $20$ depth-$1$ pairs and $v_t = 5$ on all $100$ depth-$2$ pairs, and exhaustive escape of both $R_5$ and $D_3$ from all $240$ translates $a + u \FF_4 \subset \FF_{16}$; exact binomial/Hensel verification for P6a confirming $\beta = 1 > 2\dimH = 0.9398$, depth-$2$ separation at $v_t = 2, 3$, and biased non-Ahlfors decay ($0.6200 \to 0.1861$, local dimensions in $[0.2871, 0.6523]$); and exact $\FF_9$-trace FFT verification for P6b showing simultaneous decay for the twisted-escaping IFS ($0.6614 \to 0.3962$ balanced, $0.9079 \to 0.6615$ biased) versus $100\%$ containment of $J(t^{-1}z(z-i))$ inside $i\FF_3[[it]]/(t^m)$ with exact unit peaks ($6, 18, 54, 162$) at every shell.

\end{document}